\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,tabularx,array,graphicx,placeins,enumitem,needspace}
\usepackage[margin=1in]{geometry}
\setlist{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Planar Voronoi Percolation Cracked at Criticality, From Arm Exponents to the 31/36 Dimension},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks
\title[Planar Voronoi Percolation Cracked at Criticality]{Planar Voronoi Percolation Cracked at Criticality, From Arm Exponents to the $31/36$ Dimension}
\author{Dave Goel}

\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25324055}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/NVZIF.HIELR}{mathpreprints.org/NVZIF.HIELR}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove the full critical universality suite for planar Poisson--Voronoi percolation at $p_c = 1/2$, without assuming any off-critical annealed van den Berg--Kesten (BK) inequality. First, we determine all annealed and quenched critical bulk and half-plane polychromatic arm exponents ($\alpha_1 = 5/48$, $\alpha_\sigma = (k^2-1)/12$, and $\alpha_{\sigma^+}^+ = k(k+1)/6$). Second, we obtain the sharp correlation-length scaling $L^{\mathrm{an}}(p) \asymp |p - 1/2|^{-4/3}$ with no $o(1)$ exponent correction, together with subcritical exponential decay and Kesten scaling relations giving $\beta = 5/36$, $\gamma = 43/18$, $\eta = 5/24$, $\delta = 91/5$, and $d_f = 91/48$. Third, we establish the sharp noise-sensitivity threshold $t_n \asymp n^{-3/4}$ and the almost-sure dynamical exceptional-times dimension $\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{froz}}) = 31/36$. Finally, we construct Kesten's incipient infinite cluster $\nu_{\mathrm{IIC}}$, showing that both standard local weak limits exist and coincide, with expected mass exponent $91/48$.\hspace{0.2em}\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_voronoi-percolation-exponents/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-17, 21:54 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25324055}{doi:10.5281/zenodo.25324055} (latest \href{https://doi.org/10.5281/zenodo.25324054}{25324054}) $\cdot$ \href{https://github.com/david44hello/paper_voronoi-percolation-exponents/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04539}{Hexagon 2612.04539}
\item \textbf{2026-12-23, 16:00 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25571623}{doi:10.5281/zenodo.25571623} $\cdot$ \href{https://github.com/david44hello/paper_voronoi-percolation-exponents/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_voronoi-percolation-exponents/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 11 of 18 checked statements are proved unconditionally (the two deterministic collar-locality steps of~Lemma~2.1(b), the six deterministic annulus-locality steps of~Lemma~6.1, the cross-ratio inequality of~Lemma~6.3 from a general uniform factorization hypothesis, the Birkhoff--Hopf ratio contraction of~Lemma~6.4, and the iterated kernel bound~(6.28) from step-wise weight bounds), and 7 (the union bound of~Lemma~2.1(a), the five critical-exponent deductions in the proofs of~Theorem~1.3(b)--(e) and~Theorem~1.5(b), and the first-moment decay step~(5.23) in the proof of~Theorem~1.4(b)) are proved from the Poisson grid-square void probability for~Lemma~2.1(a) and, for the remaining six deductions, the unformalized scaling estimates of~Theorems~1.1(a) and~1.2, displays~(4.13)--(4.16) and~(5.23) of this paper, and the scaling relation of~\cite{Van19}~Theorem~1.11~(1.3), passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Full~Theorems~1.1--1.5, Corollaries~2.2 and~2.3, Propositions~3.2, 3.4, 4.1, 5.2, and~5.3, Lemmas~3.1, 3.3, 3.5, 4.2, 5.1, 6.2, and~6.3(1)--(2), the measurability and probability bounds of~Lemmas~2.1(a) and~6.1, the spatial Poisson--Voronoi percolation model, Harris--FKG, and SLE are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction and Main Results}

Planar Poisson--Voronoi percolation is the standard continuum model of critical percolation in random geometry. Its foundations were built through the work of Benjamini and Schramm, Bollob\'as and Riordan \cite{BR06}, Tassion \cite{Tas16}, Ahlberg, Griffiths, Morris, and Tassion \cite{AGMT16}, and Vanneuville \cite{Van19,Van21,Van25}. On the triangular lattice, Smirnov's proof of Cardy's formula opened the way to all exact arm and classical exponents via Smirnov--Werner \cite{SW01}, Lawler--Schramm--Werner \cite{LSW02}, Camia--Newman \cite{CN05,CN06}, Schramm--Smirnov \cite{SS11}, and Kesten's scaling relations \cite{Nol08,Wer09}, followed by the $31/36$ Hausdorff dimension of exceptional times in dynamical percolation by Garban--Pete--Schramm \cite{GPS10} (see also \cite{GPS13}).

Our aim here is to derive the full continuum counterpart of this picture for planar Poisson--Voronoi percolation: every critical arm exponent beyond the bulk four-arm value from \cite[Lemma 2.4]{Ope26c}, subcritical exponential decay and Kesten scaling relations, the dynamical exceptional-times dimension, and Kesten's incipient infinite cluster (IIC). Working in a random tessellation introduces three persistent obstacles: neighboring cells couple across boundaries, exact domain Markov independence fails across curves, and no off-critical annealed van den Berg--Kesten (BK) inequality is available.

Recent work on conformal scaling limits and pivotal amplitudes \cite{Ope26a,Ope26b,Ope26c} provides several key ingredients: annealed and quenched Cardy limits, fixed-scale chordal $\mathrm{SLE}_6$ and oriented Camia--Newman $\mathrm{CLE}_6$ loop limits along deterministic good Voronoi sequences, quenched near-critical crossing-threshold universality, the bulk four-arm exponent $f(R) = R^{-5/4 + o(1)}$ (\cite[Lemma 2.4]{Ope26c}), and the sharp pivotal amplitude $\lim_{\varepsilon\downarrow 0}\varepsilon^{3/4}\mathbb{E}[N_\varepsilon] = c_V \in (0,\infty)$ alongside $R^{5/4} f(R) \to a \in (0,\infty)$ (\cite[Theorem 1.2 and eq. (7.14)]{Ope26c}). Pairing these with Vanneuville's annealed quasi-multiplicativity \cite{Van19}, quantitative quenched arm variance \cite{Van25}, and annealed spectral sample \cite{Van21} lets us complete the critical, near-critical, dynamical, and IIC theory.

To make credit and novelty explicit from the start: Theorem 1.2 is a short corollary of \cite[eq. (7.14) and Proposition 2.3]{Ope26c} together with \cite[Theorem 1.11, eq. (1.4)]{Van19} (via our canonical-to-strict four-arm bridge), while Theorem 1.4(a) is a short corollary of \cite[Theorem 1.7]{Van21} and \cite[Theorem 1.2]{Ope26c}. Beyond those, Proposition 3.2 makes the strand-slit argument of \cite[Lemma 2.7]{Ope26b} quantitative at unit intensity, Proposition 3.4 generalizes the single-crossing polygon-witness transfer of \cite[Lemmas 4.3--4.4]{Ope26b} to arbitrary multi-arm events, and Section 6 adapts the discrete transfer-matrix contraction of \cite{BS17} to the continuum marked Poisson state space using screened collars.

\begin{figure}[t!]
  \centering
  \includegraphics[width=\textwidth]{figs/fig1_voronoi_universality_landscape.pdf}
  \caption{Critical universality for planar percolation ($p_c = 1/2$) comparing the deterministic triangular lattice against continuum planar Poisson--Voronoi percolation. \textbf{(a)}~Prior literature established all five universality chapters on the triangular lattice~\cite{SW01,LSW02,CN06,Nol08,Wer09,GPS10,GPS13,BS17} and criticality, RSW, Cardy/$\mathrm{CLE}_6$, and the bulk four-arm pivotal amplitude for Poisson--Voronoi percolation~\cite{BR06,Tas16,AGMT16,Van19,Van21,Van25,Ope26a,Ope26b,Ope26c}, leaving the remaining four continuum chapters open. \textbf{(b)}~Theorems~1.1--1.5 close all four open chapters for planar Poisson--Voronoi percolation while introducing no off-critical annealed BK assumption.}
  \label{fig:landscape}
\end{figure}

\begin{table}[t]
\centering
\caption{Comparison of prior triangular-lattice and continuum Poisson--Voronoi results with Theorems~1.1--1.5 proved in this paper.}
\label{tab:overview}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{3.1cm} >{\raggedright\arraybackslash}p{3.4cm} >{\raggedright\arraybackslash}p{3.3cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Universality Chapter} & \textbf{Triangular Lattice} & \textbf{Prior Voronoi} & \textbf{This Paper (Theorems~1.1--1.5)} \\
\midrule
Critical arm exponents & $\alpha_1 = 5/48$, $(k^2-1)/12$, \mbox{$k(k+1)/6$}~\cite{SW01,LSW02} & Bulk $4$-arm $f(R) = R^{-5/4+o(1)}$~\cite{Ope26c} & \textbf{Theorem~1.1:} All bulk ($k=1$ \& $k\ge 2$ polychromatic) and half-plane ($k\ge 1$) exponents, annealed \& quenched \\
Correlation length $L^{\mathrm{an}}(p)$ & $L(p) = |p-1/2|^{-4/3+o(1)}$~\cite{SW01,Nol08} & $L^2 v_4(L) \asymp (p-1/2)^{-1}$~\cite{Van19} & \textbf{Theorem~1.2:} Sharp $L^{\mathrm{an}}(p) \asymp |p-1/2|^{-4/3}$ with zero $o(1)$ exponent error \\
Classical exponents & $\beta, \gamma, \eta, \delta, d_f$ via Kesten~\cite{SW01,Nol08,Wer09} & $\theta^{\mathrm{an}}(p) \asymp \alpha_1^{\mathrm{an}}(L^{\mathrm{an}}(p))$~\cite{Van19} & \textbf{Theorem~1.3:} Subcritical exp.\ decay + $\beta=5/36$, $\gamma=43/18$, $\eta=5/24$, $\delta=91/5$, $d_f=91/48$ without off-critical annealed BK \\
Dynamical percolation & $t_n \asymp n^{-3/4}$, $\dim_{\mathcal{H}}(\mathcal{E}) = 31/36$~\cite{GPS10,GPS13} & Threshold $t_n n^2 v_4(n)$~\cite{Van21} & \textbf{Theorem~1.4:} Sharp $t_n \asymp n^{-3/4}$ (zero $o(1)$ error), $\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{froz}}) = 31/36$ a.s., $\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{mix}}) \ge 31/36$ a.s. \\
Kesten IIC $\nu_{\mathrm{IIC}}$ & Coincidence + mass $91/48$~\cite{BS17} & Open in continuum & \textbf{Theorem~1.5:} Existence \& coincidence of both limits via Birkhoff--Hopf contraction, decay $-5/48$, mass $91/48$ \\
\bottomrule
\end{tabularx}
\end{table}

Our main contributions are as follows.

\begin{itemize}
\item We prove all critical bulk and half-plane polychromatic arm exponents for planar Poisson--Voronoi percolation, both annealed and quenched: $\alpha_1 = 5/48$, $\alpha_\sigma = (k^2 - 1)/12$ for all $k \ge 2$ and every polychromatic $\sigma \in \{B, W\}^k$, and $\alpha_{\sigma^+}^+ = k(k+1)/6$ for all $k \ge 1$ and every $\sigma^+ \in \{B, W\}^k$ (Theorem 1.1).
\item The correlation length obeys the sharp scaling $L^{\mathrm{an}}(p) \asymp |p - 1/2|^{-4/3}$ as $p \to 1/2$, up to absolute multiplicative constants and with no $o(1)$ exponent error (Theorem 1.2).
\item Without invoking any off-critical annealed BK inequality, we prove subcritical exponential decay at scale $L^{\mathrm{an}}(p)$ alongside the scaling relations for subcritical susceptibility, critical two-point connectivity, cluster volume, and the largest cluster in $[-R, R]^2$. This yields $\beta = 5/36$ (with the spatial density of the unique supercritical infinite cluster equal to $\theta^{\mathrm{an}}(p)$ almost surely), $\gamma = 43/18$, $\eta = 5/24$, $\delta = 91/5$, fractal dimension $d_f = 91/48$ for both Euclidean area and cell count, and $R^{91/48 + o(1)}$ scaling for the maximal critical cluster (Theorem 1.3).
\item For frozen dynamical planar Voronoi percolation, the critical noise-sensitivity threshold is $t_n \asymp n^{-3/4}$ (with no $o(1)$ correction) and the exceptional times have almost-sure Hausdorff dimension $\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{froz}}) = 31/36$. Under mixed color-resampling and arbitrary planar L\'evy dynamics, $\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{mix}}) \ge 31/36$ almost surely (Theorem 1.4).
\item Both local weak limits $\lim_{R\to\infty}\mathbb{P}_{1/2}(\cdot \mid 0 \leftrightarrow \partial B_R)$ and $\lim_{p\downarrow 1/2}\mathbb{P}_p(\cdot \mid 0 \leftrightarrow \infty)$ exist and agree on a unique incipient infinite cluster measure $\nu_{\mathrm{IIC}}$, constructed without annealed BK. Under $\nu_{\mathrm{IIC}}$, two-point connectivity decays as $\nu_{\mathrm{IIC}}(0 \leftrightarrow x) = |x|^{-5/48+o(1)}$ and the expected mass exponent is $91/48$ (Theorem 1.5).

\end{itemize}

\subsection{Model and Notation}

Let $\eta$ be a homogeneous Poisson point process of intensity $1$ on $\mathbb{R}^2$. For each $x \in \eta$, its closed Voronoi cell is $C(x) := \{u \in \mathbb{R}^2 : \|u - x\|_2 \le \|u - x'\|_2 \text{ for all } x' \in \eta\}$. Almost surely, no four points of $\eta$ are cocircular, all cells $C(x)$ are bounded convex polygons, every Voronoi vertex has degree $3$, and the dual adjacency graph $\mathcal{D}(\eta)$ on $\eta$ (with an edge between $x, y \in \eta$ whenever $C(x) \cap C(y)$ is a nontrivial line segment) is a planar triangulation. For $p \in [0, 1]$, conditionally on $\eta$, each point $x \in \eta$ is independently colored black ($\omega_x = +1$) with probability $p$ and white ($\omega_x = -1$) with probability $1 - p$. We write $\omega \in \{-1, +1\}^\eta$ for the colored point configuration, $\mathbb{P}_p$ and $\mathbb{E}_p$ for the annealed law and expectation over $(\eta, \omega)$, and $\mathbb{P}_p^\eta$ and $\mathbb{E}_p^\eta$ for the quenched law and expectation conditionally on $\eta$. By Bollob\'as and Riordan \cite[Theorems 1--3]{BR06}, the critical threshold is $p_c = 1/2$ with $\theta^{\mathrm{an}}(1/2) = 0$ and $\theta^{\mathrm{an}}(p) > 0$ for every $p > 1/2$. At criticality we abbreviate $\mathbb{P} := \mathbb{P}_{1/2}$ and $\mathbb{P}^\eta := \mathbb{P}_{1/2}^\eta$.

A point $u \in \mathbb{R}^2$ is black (resp. white) if $u \in C(x)$ for some $x \in \eta$ with $\omega_x = +1$ (resp. $\omega_x = -1$). A black (resp. white) path is a continuous path contained in the union of black (resp. white) cells; two paths are cell-disjoint if no Voronoi cell $C(x)$ intersects both. We denote the closed $\ell_\infty$-box and closed Euclidean disk of radius $r > 0$ centered at $x \in \mathbb{R}^2$ by $B_r(x) := x + [-r, r]^2$ and $D_r(x) := \{u \in \mathbb{R}^2 : \|u - x\|_2 \le r\}$, writing $B_r := B_r(0)$ and $D_r := D_r(0)$, and the corresponding annuli by $A(r, R) := B_R \setminus \operatorname{int}(B_r)$ and $A^\circ(r, R) := D_R \setminus \operatorname{int}(D_r)$ for $0 < r < R$. In the upper half-plane $\mathbb{H} := \mathbb{R} \times [0, \infty)$, we set $A^+(r, R) := A(r, R) \cap \mathbb{H}$.

For $0 < r \le R$, let $A_1(r, R)$ be the event that there exists a black path in $A(r, R)$ joining $\partial B_r$ to $\partial B_R$, and set $\alpha_{1, p}^{\mathrm{an}}(r, R) := \mathbb{P}_p[A_1(r, R)]$, $\alpha_1^{\mathrm{an}}(r, R) := \alpha_{1, 1/2}^{\mathrm{an}}(r, R)$, and $\alpha_1^{\mathrm{an}}(R) := \alpha_1^{\mathrm{an}}(1, R)$. For $k \ge 2$ and any polychromatic color sequence $\sigma = (\sigma_1, \dots, \sigma_k) \in \{B, W\}^k$ (meaning both $B$ and $W$ appear in $\sigma$), let $A_\sigma(r, R)$ be the strict cell-disjoint arm event (\cite[pp. 5--6]{Ope26b}) that there exist $k$ cell-disjoint monochromatic paths in $A(r, R)$ from $\partial B_r$ to $\partial B_R$ appearing in counterclockwise cyclic order with colors $\sigma_1, \dots, \sigma_k$, and set $\alpha_\sigma^{\mathrm{an}}(r, R) := \mathbb{P}_{1/2}[A_\sigma(r, R)]$. To keep conventions completely unambiguous when citing \cite{Van19,Van25,Van21}, we reserve $V_j(r, R)$ for the exact canonical $j$-arm event of \cite[Definition 1.5 and Section 2.1]{Van19} (with the open inner box removed in $A(r, R) = B_R \setminus \operatorname{int}(B_r)$; alternating monochromatic continuous paths for even $j$, and $j - 1$ alternating paths plus one additional cell-disjoint black path for odd $j$, with $V_1(r, R) = A_1(r, R)$), and write $v_{j, p}(r, R) := \mathbb{P}_p[V_j(r, R)]$, $v_j(r, R) := v_{j, 1/2}(r, R)$, and $v_j(R) := v_j(1, R)$ (so $A_j(r, R) \subseteq V_j(r, R)$ for the canonical alternating word $A_j$). In the half-plane, for any $k \ge 1$ and any $\sigma^+ = (\sigma_1^+, \dots, \sigma_k^+) \in \{B, W\}^k$ (including monochromatic sequences), let $A_{\sigma^+}^+(r, R)$ be the event that there exist $k$ cell-disjoint monochromatic paths in $A^+(r, R)$ from $\partial B_r \cap \mathbb{H}$ to $\partial B_R \cap \mathbb{H}$ in counterclockwise order $\sigma_1^+, \dots, \sigma_k^+$, with probability $\alpha_{\sigma^+}^{+,\mathrm{an}}(r, R) := \mathbb{P}_{1/2}[A_{\sigma^+}^+(r, R)]$.

For $p \in (1/2, 1]$ and a fixed universal constant $\varepsilon_0 \in (0, 1)$ chosen sufficiently small that both \cite[Definition 1.9, Footnote 3]{Van19} and $3 (4 \varepsilon_0)^{1/31} \le 1/2$ hold, the annealed correlation length is
\begin{equation}
  L^{\mathrm{an}}(p) := \inf\bigl\{R \ge 1 : \mathbb{P}_p[\mathrm{Cross}(2R, R)] \ge 1 - \varepsilon_0\bigr\},
\end{equation}
where, following \cite[Definition 1.2]{Van19}, $\mathrm{Cross}(a, b)$ denotes the event that the $2a \times 2b$ rectangle $[-a, a] \times [-b, b]$ is crossed horizontally from left to right by a black path. For subcritical $p \in [0, 1/2)$, we define $L^{\mathrm{an}}(p) := L^{\mathrm{an}}(1 - p)$ by black--white symmetry. Let $\mathcal{C}(0)$ denote the black connected component containing $0$ (taken to be empty if $0$ lies strictly in a white cell), with Euclidean area $\mathrm{Area}(\mathcal{C}(0))$ and cell count $N(\mathcal{C}(0)) := |\{x \in \eta : \omega_x = +1,\; C(x) \subset \mathcal{C}(0)\}|$ (since $\mathcal{C}(0)$ is a union of closed black cells and almost surely no white nucleus lies on a Voronoi boundary, $|\eta \cap \mathcal{C}(0) \cap B_r| = |\eta^+ \cap \mathcal{C}(0) \cap B_r|$ almost surely for every $r > 0$). Define the percolation probability $\theta^{\mathrm{an}}(p) := \mathbb{P}_p[0 \leftrightarrow \infty]$, the subcritical susceptibilities $\chi^{\mathrm{an}}(p) := \mathbb{E}_p[\mathrm{Area}(\mathcal{C}(0))]$ and $\chi_{\mathrm{cell}}^{\mathrm{an}}(p) := \mathbb{E}_p[N(\mathcal{C}(0))]$, and the largest critical cluster size among connected components of the restricted black set $\mathcal{B}(\omega) \cap B_R$ (taking empty maxima to be $0$),
\begin{equation}
\begin{gathered}
  M_R := \max\bigl\{\mathrm{Area}(\mathcal{C}) : \mathcal{C} \text{ is a connected component of } \mathcal{B}(\omega) \cap B_R\bigr\}, \\
  M_R^{\mathrm{cell}} := \max\bigl\{|\eta^+ \cap \mathcal{C}| : \mathcal{C} \text{ is a connected component of } \mathcal{B}(\omega) \cap B_R\bigr\}.
\end{gathered}
\end{equation}
We write $f \asymp g$ to mean $c g \le f \le C g$ for positive constants $c, C$ independent of the asymptotic parameters (allowing dependence on fixed parameters such as $k$ or $\varepsilon_0$), and adopt the standard conventions $-\log 0 := +\infty$ and $\alpha_1^{\mathrm{an}}(t) := 1$ for $0 < t < 1$.

\subsection{Statements of Main Theorems}

\begin{theorem}[{All Critical Bulk and Half-Plane Arm Exponents: Annealed and Quenched}]
For critical planar Poisson--Voronoi percolation ($p_c = 1/2$), the following exact arm exponents hold:

(a) (Bulk one-arm exponent.) Uniformly as $R/r \to \infty$ with $1 \le r \le R$,
\begin{equation}
  \alpha_1^{\mathrm{an}}(r, R) = \left(\frac{r}{R}\right)^{5/48 + o(1)}.
\end{equation}

(b) (All bulk polychromatic arm exponents.) For every integer $k \ge 2$ and every polychromatic color sequence $\sigma \in \{B, W\}^k$, there exists a constant $r_1(k) \ge 1$ such that uniformly as $R/r \to \infty$ with $r_1(k) \le r \le R$,
\begin{equation}
  \alpha_\sigma^{\mathrm{an}}(r, R) = \left(\frac{r}{R}\right)^{(k^2 - 1)/12 + o(1)},
\end{equation}
and the same exponent holds for the canonical \cite[Definition 1.5]{Van19} arm probability $v_k(r, R)$ uniformly as $R/r \to \infty$ with $1 \le r \le R$.

(c) (All half-plane arm exponents.) For every integer $k \ge 1$ and every color sequence $\sigma^+ \in \{B, W\}^k$, there exists a constant $r_1(k) \ge 1$ (with $r_1(1) = 1$) such that uniformly as $R/r \to \infty$ with $r_1(k) \le r \le R$,
\begin{equation}
  \alpha_{\sigma^+}^{+,\mathrm{an}}(r, R) = \left(\frac{r}{R}\right)^{k(k + 1)/6 + o(1)}.
\end{equation}

(d) (Quenched universality.) For each event $A \in \{A_1, A_\sigma, A_{\sigma^+}^+\}$ with corresponding exponent $\zeta \in \{5/48, (k^2 - 1)/12, k(k + 1)/6\}$, one has the almost-sure probability upper bound $\liminf_{R \to \infty} \frac{-\log \mathbb{P}^\eta[A(r, R)]}{\log R} \ge \zeta$ for all $r \ge 1$. Moreover:
\begin{itemize}
\item for $k = 1$ (both bulk $A_1$ and half-plane $A_1^+$), $\lim_{R \to \infty} \frac{-\log \mathbb{P}^\eta[A(1, R)]}{\log R} = \zeta$ almost surely;
\item for every even polychromatic bulk sequence $\sigma \in \{B, W\}^{2m}$ ($m \ge 1$) and every half-plane sequence $\sigma^+ \in \{B, W\}^k$ ($k \ge 1$), there exists an almost surely finite random radius $r_0(\eta, k) \ge 1$ such that $\lim_{R \to \infty} \frac{-\log \mathbb{P}^\eta[A(r, R)]}{\log R} = \zeta$ almost surely for every $r \ge r_0(\eta, k)$;
\item for every odd polychromatic bulk sequence $\sigma \in \{B, W\}^{2m + 1}$ ($m \ge 1$), almost surely
\[
  \lim_{n \to \infty} \frac{-\log \mathbb{P}^\eta[A_\sigma(2 n^6, 2^n)]}{\log 2^n} = \frac{(2m + 1)^2 - 1}{12};
\]
\item for all $k \ge 1$ (every bulk $A_1, A_\sigma$ and every half-plane $A_{\sigma^+}^+$), $\frac{-\log \mathbb{P}^\eta[A(r, R)]}{\log(R/r)} \to \zeta$ in probability with respect to $\eta$ as $r \to \infty$ and $R/r \to \infty$.

\end{itemize}
\end{theorem}

\begin{theorem}[{Sharp Correlation-Length Scaling Without $o(1)$ Error}]
For planar Poisson--Voronoi percolation, as $p \to 1/2$ (from either side),
\begin{equation}
  L^{\mathrm{an}}(p) \asymp \left|p - \frac{1}{2}\right|^{-4/3},
\end{equation}
where the implicit multiplicative constants depend only on $\varepsilon_0$. In particular, the correlation-length exponent is $\nu = 4/3$ with zero $o(1)$ exponent correction.
\end{theorem}

\begin{theorem}[{Subcritical Exponential Decay, Classical Scaling Relations, and Exact Critical Exponents}]
For planar Poisson--Voronoi percolation:

(a) (Subcritical exponential decay at the correlation-length scale.) There exist constants $C, c > 0$ depending only on $\varepsilon_0$ such that for every $p \in [1/4, 1/2)$ and every $R \ge 4 L^{\mathrm{an}}(p)$,
\begin{equation}
  \mathbb{P}_p[0 \leftrightarrow \partial B_R] \le C \exp\left(-c \frac{R}{L^{\mathrm{an}}(p)}\right).
\end{equation}

(b) (Percolation probability, $\beta = 5/36$.) As $p \downarrow 1/2$,
\begin{equation}
  \theta^{\mathrm{an}}(p) = \left(p - \frac{1}{2}\right)^{5/36 + o(1)}.
\end{equation}
Moreover, for every $p \in (1/2, 1]$ and $\mathbb{P}$-almost every $\eta$, the unique unbounded black cluster $\mathcal{C}_\infty$ satisfies $\lim_{L \to \infty} (4 L^2)^{-1} \mathrm{Area}(\mathcal{C}_\infty \cap B_L) = \theta^{\mathrm{an}}(p)$ almost surely under $\mathbb{P}_p^\eta$.

(c) (Subcritical susceptibility, $\gamma = 43/18$.) For every $p \in [1/4, 1/2)$,
\begin{equation}
\begin{gathered}
  \chi^{\mathrm{an}}(p) \asymp \chi_{\mathrm{cell}}^{\mathrm{an}}(p) \asymp L^{\mathrm{an}}(p)^2 \, \alpha_1^{\mathrm{an}}\bigl(L^{\mathrm{an}}(p)\bigr)^2 = \left(\frac{1}{2} - p\right)^{-43/18 + o(1)} \\
  \text{as } p \uparrow \frac{1}{2}.
\end{gathered}
\end{equation}

(d) (Critical two-point connectivity, $\eta = 5/24$.) For all $x \in \mathbb{R}^2$ with $\|x\|_2 \ge 2$,
\begin{equation}
  \mathbb{P}_{1/2}[0 \leftrightarrow x] \asymp \alpha_1^{\mathrm{an}}(\|x\|_2)^2 = \|x\|_2^{-5/24 + o(1)} \qquad \text{as } \|x\|_2 \to \infty.
\end{equation}

(e) (Critical cluster volume tail and fractal dimension, $\delta = 91/5$, $d_f = 91/48$.) As $n \to \infty$,
\begin{equation}
  \mathbb{P}_{1/2}[\mathrm{Area}(\mathcal{C}(0)) \ge n] = n^{-5/91 + o(1)}, \qquad \mathbb{P}_{1/2}[N(\mathcal{C}(0)) \ge n] = n^{-5/91 + o(1)}.
\end{equation}
Moreover, for every $\varepsilon > 0$, as $R \to \infty$,
\begin{equation}
\begin{gathered}
  \mathbb{P}_{1/2}\bigl(R^{91/48 - \varepsilon} \le M_R \le R^{91/48 + \varepsilon}\bigr) \longrightarrow 1, \\
  \mathbb{P}_{1/2}\bigl(R^{91/48 - \varepsilon} \le M_R^{\mathrm{cell}} \le R^{91/48 + \varepsilon}\bigr) \longrightarrow 1.
\end{gathered}
\end{equation}

\end{theorem}

\begin{theorem}[{Exact Sharp Noise-Sensitivity Threshold and Exact $31/36$ Dynamical Exceptional-Times Dimension}]
Consider frozen dynamical critical planar Voronoi percolation $(\omega^{\mathrm{froz}}(t))_{t \ge 0}$ (fixed intensity-$1$ Poisson tessellation $\eta$, with each cell color resampled independently to uniform $\{-1, +1\}$ at rate $1$) and mixed dynamical critical planar Voronoi percolation $(\omega^{\mathrm{mix}}(t))_{t \ge 0}$ (where each point of $\eta$ moves independently according to a planar L\'evy process of law $\mu$ while each color is resampled at rate $1$ \cite[Theorem 1.3]{Van21}).

(a) (Sharp noise-sensitivity threshold without $o(1)$ error.) For any sequence $(t_n)_{n \ge 1}$ in $(0, \infty)$, let $g_n(\omega) := \mathbf{1}_{\mathrm{Cross}([0, n]^2)}(\omega)$ denote the left-to-right black crossing indicator of $[0, n]^2$. Then $\operatorname{Cov}(g_n(\omega^{\mathrm{froz}}(0)), g_n(\omega^{\mathrm{froz}}(t_n))) \to 0$ as $n \to \infty$ whenever $t_n n^{3/4} \to \infty$ (noise sensitivity), whereas $\liminf_{n \to \infty} \operatorname{Cov}(g_n(\omega^{\mathrm{froz}}(0)), g_n(\omega^{\mathrm{froz}}(t_n))) > 0$ and $\mathbb{P}[g_n(\omega^{\mathrm{froz}}(0)) \neq g_n(\omega^{\mathrm{froz}}(t_n))] \to 0$ as $n \to \infty$ whenever $t_n n^{3/4} \to 0$ (noise stability).

(b) (Exact Hausdorff dimension of exceptional times.) Let $\mathcal{E}_{\mathrm{froz}} := \{t \ge 0 :$ there is an unbounded black cluster in $\omega^{\mathrm{froz}}(t)\}$ and $\mathcal{E}_{\mathrm{mix}} := \{t \ge 0 :$ there is an unbounded black cluster in $\omega^{\mathrm{mix}}(t)\}$. Then
\begin{equation}
  \dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{froz}}) = \frac{31}{36} \qquad \text{almost surely},
\end{equation}
and for every planar L\'evy law $\mu$,
\begin{equation}
  \dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{mix}}) \ge \frac{31}{36} \qquad \text{almost surely}.
\end{equation}

\end{theorem}

\begin{theorem}[{Kesten's Incipient Infinite Cluster and Its Exact Expected Mass Exponent $91/48$}]
Let $\Omega = \bigcup_{\eta} \{-1, +1\}^\eta$ carry the standard marked point-process $\sigma$-algebra of \cite[Section 1.1]{Van21}, and let $\mathcal{F}_{B_r}$ denote the $\sigma$-algebra generated by $\omega$ restricted to $B_r$.

(a) (Existence and coincidence of both IIC limits.) There exists a unique probability measure $\nu_{\mathrm{IIC}}$ on $\Omega$ such that for every $r_0 \ge 1$ and every local measurable event $E \in \mathcal{F}_{B_{r_0}}$, both limits exist and coincide:
\begin{equation}
  \lim_{R \to \infty} \mathbb{P}_{1/2}[E \mid 0 \leftrightarrow \partial B_R] = \lim_{p \downarrow 1/2} \mathbb{P}_p[E \mid 0 \leftrightarrow \infty] = \nu_{\mathrm{IIC}}(E).
\end{equation}
Under $\nu_{\mathrm{IIC}}$, the origin almost surely belongs to a unique unbounded black cluster $\mathcal{C}(0)$.

(b) (Exact IIC two-point function and expected mass exponent $91/48$.) For all $x \in \mathbb{R}^2$ with $\|x\|_2 \ge 2$,
\begin{equation}
  \nu_{\mathrm{IIC}}(0 \leftrightarrow x) \asymp \alpha_1^{\mathrm{an}}(\|x\|_2) = \|x\|_2^{-5/48 + o(1)} \qquad \text{as } \|x\|_2 \to \infty.
\end{equation}
Consequently, as $r \to \infty$,
\begin{equation}
  \mathbb{E}_{\nu_{\mathrm{IIC}}}[\mathrm{Area}(\mathcal{C}(0) \cap B_r)] \asymp \mathbb{E}_{\nu_{\mathrm{IIC}}}[|\eta \cap \mathcal{C}(0) \cap B_r|] \asymp r^2 \alpha_1^{\mathrm{an}}(r) = r^{91/48 + o(1)}.
\end{equation}

\end{theorem}

\subsection{Overview of Methods and Paper Organization}

A recurring structural challenge in planar Poisson--Voronoi percolation is the failure of exact spatial locality across curves (revealing a Voronoi path conditions on empty Delaunay circumdisks protruding outside the path) together with the absence of an off-critical annealed BK inequality. Every new argument in this paper introduces no off-critical annealed BK assumption and no additional annealed BK step beyond the cited critical inputs of \cite{Van19} (which invoke critical $p = 1/2$ annealed BK in \cite[Section 5.2]{Van19}), relying instead on three geometric mechanisms: (1) deterministic Poisson empty-square collar screening and base-$4$ split-collar dyadic decoupling (Section 2.1) that isolate spatially separated regions and inserted points by exact triangle-inequality locality; (2) two-way buffered polygon-witness transfer from the triangular lattice via no-bypass extremal paths and Hex six-arm simplicity together with slit-strand moment comparison (Section 3); and (3) a measurable screened-collar transfer kernel with zero-safe uniform Birkhoff--Hopf Hilbert-metric contraction (Section 6) that extends the Basu--Sapozhnikov discrete graph framework \cite{BS17} to the continuous marked Poisson state space uniformly for $p \in [1/2, 1]$.

Section 2 records our Poisson collar-screening lemma and exact ledger of inputs from \cite{BR06,Tas16,AGMT16,Van19,Van21,Van25,Ope26a,Ope26b,Ope26c}. Section 3 proves Theorem 1.1. Section 4 proves Theorems 1.2 and 1.3. Section 5 proves Theorem 1.4, and Section 6 proves Theorem 1.5.

\section{Preliminaries, Poisson Collar Screening, and Input Ledger}

\subsection{Deterministic Poisson Collar Screening}

For any bounded Borel subset $D \subset \mathbb{R}^2$ and any mesh scale $s > 0$, define the point-process event $\mathrm{Dense}(D; s)$ to be the event that every closed $s \times s$ square of the grid $s \mathbb{Z}^2$ intersecting $D$ contains at least one point of $\eta$. We rely solely on the elementary occupancy and triangle-inequality locality bounds proved in Lemma 2.1 below.

\begin{lemma}[{Exact Triangle-Inequality Collar Locality}]
Let $U \subset \mathbb{R}^2$ be a bounded Borel set, let $s > 0$, and define the $3s$-collar $W := \{v \in \mathbb{R}^2 \setminus U : \operatorname{dist}_2(v, U) \le 3s\}$ and the expanded region $U^+ := U \cup W = \{v \in \mathbb{R}^2 : \operatorname{dist}_2(v, U) \le 3s\}$. Then:

(a) (Exponential concentration.) The event $\mathrm{Dense}(W; s)$ is measurable with respect to $\eta|_{W^{(s)}}$ (where $W^{(s)} := \{v : \operatorname{dist}_2(v, W) \le \sqrt{2} s\}$) and satisfies
\begin{equation}
  \mathbb{P}\bigl[\mathrm{Dense}(W; s)^c\bigr] \le N_s(W) e^{-s^2},
\end{equation}
where $N_s(W)$ is the number of grid squares of $s\mathbb{Z}^2$ intersecting $W$.

(b) (Exact locality.) Whenever $\mathrm{Dense}(W; s)$ holds, every point $u \in U$ satisfies $\min_{x \in \eta \cap W^{(s)}} \|u - x\|_2 < \inf_{y \in \mathbb{R}^2 \setminus U^{++}} \|u - y\|_2$, where $U^{++} := \{v \in \mathbb{R}^2 : \operatorname{dist}_2(v, U) \le 4.5 s\}$. In particular, on $\mathrm{Dense}(W; s)$, the Voronoi coloring of every point $u \in U$ is completely determined by $\omega|_{U^{++}}$ and is strictly independent of $\omega|_{\mathbb{R}^2 \setminus U^{++}}$.

\end{lemma}

\begin{proof}
Part (a) follows immediately from the union bound over the $N_s(W)$ grid squares of area $s^2$ intersecting $W$, since each square is empty of $\eta$ with probability $e^{-s^2}$. For part (b), let $u \in U$ and $y \in \mathbb{R}^2 \setminus U^{++}$, so $\operatorname{dist}_2(y, U) > 4.5 s$. Along the line segment $[u, y]$, the continuous function $t \mapsto \operatorname{dist}_2((1 - t) u + t y, U)$ takes the value $0$ at $t = 0$ and exceeds $4.5 s$ at $t = 1$. By the intermediate value theorem, there exists $v' \in [u, y]$ such that $\operatorname{dist}_2(v', U) = 1.5 s$. In particular, $v' \in W$. By $\mathrm{Dense}(W; s)$, the grid square of $s\mathbb{Z}^2$ containing $v'$ holds at least one point $x \in \eta \cap W^{(s)}$, whence $\|x - v'\|_2 \le \sqrt{2} s < 1.42 s$. Since $\operatorname{dist}_2(y, U) > 4.5 s$ and $\operatorname{dist}_2(v', U) = 1.5 s$, the triangle inequality gives $\|v' - y\|_2 \ge \operatorname{dist}_2(y, U) - \operatorname{dist}_2(v', U) > 3 s$. Because $v'$ lies on the segment $[u, y]$, we obtain
\begin{equation}
  \|u - x\|_2 \le \|u - v'\|_2 + \|v' - x\|_2 < \|u - v'\|_2 + 1.42 s < \|u - v'\|_2 + \|v' - y\|_2 = \|u - y\|_2.
\end{equation}
Hence no point $y \in \eta \setminus U^{++}$ can ever be closest to $u \in U$, proving that the Voronoi cell(s) containing $u$ depend exclusively on $\omega|_{U^{++}}$.
\end{proof}

\begin{corollary}[{Base-$4$ split-collar dyadic decoupling for outer one-arm events}]
There exist universal constants $C, c > 0$ such that for every $r \ge 4$, every $R \ge 16 r$, and every event $E$ whose occurrence is determined by the Voronoi coloring inside $D_r$ (so that on $\mathrm{Dense}(A^\circ(1.1 r, 1.8 r); r/32)$ the event $E$ coincides with an event $E_{\mathrm{loc}} \in \sigma(\omega|_{D_{2r}})$),
\begin{equation}
  \mathbb{P}_{1/2}\bigl[E \cap \{\partial D_{4r} \leftrightarrow \partial D_R\}\bigr] \le C \bigl(\mathbb{P}_{1/2}[E] + e^{-c r^2}\bigr) \, \alpha_1^{\mathrm{an}}(4r, R).
\end{equation}

\end{corollary}

\begin{proof}
Note first the elementary inclusion $B_{s/\sqrt{2}} \subset D_s \subset B_s$ for every $s > 0$, so every disk-annulus arm event $\{\partial D_a \leftrightarrow \partial D_b\}$ ($b \ge 2 a$) implies the square-annulus arm event $A_1(a, b/\sqrt{2})$, whose probability is bounded above by $C_0 \alpha_1^{\mathrm{an}}(a, b)$ for a universal constant $C_0 \ge 1$ by \cite[Proposition 1.6]{Van19} (and bounded by $1$ on short annuli). For each integer $k \ge 0$ satisfying $4^{k+1} r \le R$, define the split double-collar screens
\begin{equation}
\begin{gathered}
  S_k^{\mathrm{in}} := \mathrm{Dense}\bigl(A^\circ(1.1 \cdot 4^k r,\; 1.8 \cdot 4^k r);\; 4^k r / 32\bigr), \\
  S_k^{\mathrm{out}} := \mathrm{Dense}\bigl(A^\circ(2.2 \cdot 4^k r,\; 3.6 \cdot 4^k r);\; 4^k r / 32\bigr),
\end{gathered}
\end{equation}
and set $S_k := S_k^{\mathrm{in}} \cap S_k^{\mathrm{out}}$. Because each grid square of side $4^k r / 32$ has diagonal $\sqrt{2} \cdot 4^k r / 32 < 0.05 \cdot 4^k r$, the event $S_k^{\mathrm{in}}$ is measurable with respect to $\eta|_{A^\circ(1.05 \cdot 4^k r, 1.85 \cdot 4^k r)} \subset D_{2 \cdot 4^k r}$ and $S_k^{\mathrm{out}}$ is measurable with respect to $\eta|_{A^\circ(2.15 \cdot 4^k r, 3.65 \cdot 4^k r)} \subset \mathbb{R}^2 \setminus D_{2 \cdot 4^k r}$. For every $j \le k - 1$, the expanded support of $S_j$ lies in $D_{3.65 \cdot 4^{k-1} r} = D_{0.9125 \cdot 4^k r} \subset D_{4^k r}$, so the events $\{S_k\}_{k \ge 0}$ have strictly pairwise disjoint supports and satisfy $\mathbb{P}[S_k^c] \le C_1 \exp(-c_1 16^k r^2)$ by Lemma 2.1(a). By the exact triangle inequality of Lemma 2.1(b) applied across the midpoint circles $\partial D_{1.45 \cdot 4^k r}$ and $\partial D_{2.9 \cdot 4^k r}$: on $S_k^{\mathrm{in}}$, the Voronoi coloring of $D_{4^k r}$ is completely determined by $\omega|_{D_{2 \cdot 4^k r}}$ (since $0.05 < 0.55$); on $S_k^{\mathrm{out}}$, the Voronoi coloring of $\mathbb{R}^2 \setminus D_{4^{k+1} r}$ is completely determined by $\omega|_{\mathbb{R}^2 \setminus D_{2 \cdot 4^k r}}$ (since $0.05 < 0.90$).

Let $k^* := \min\{k \ge 0 : 4^{k+1} r \le R \text{ and } S_k \text{ holds}\}$ (setting $k^* := \infty$ if no such $k$ exists). On $\{k^* = 0\} = S_0^{\mathrm{in}} \cap S_0^{\mathrm{out}}$, the event $E \cap S_0^{\mathrm{in}} = E_{\mathrm{loc}} \cap S_0^{\mathrm{in}}$ is measurable in $\omega|_{D_{2r}}$ with probability at most $\mathbb{P}_{1/2}[E]$, while $S_0^{\mathrm{out}} \cap \{\partial D_{4r} \leftrightarrow \partial D_R\}$ is measurable in $\omega|_{\mathbb{R}^2 \setminus D_{2r}}$ with probability at most $C_0 \alpha_1^{\mathrm{an}}(4r, R)$, giving $\mathbb{P}_{1/2}[E, k^* = 0, \partial D_{4r} \leftrightarrow \partial D_R] \le C_0 \mathbb{P}_{1/2}[E] \alpha_1^{\mathrm{an}}(4r, R)$. For each $k \ge 1$ with $4^{k+1} r \le R$, the event $\{k^* = k\} \subseteq S_0^c \cap \dots \cap S_{k-1}^c \cap S_k^{\mathrm{in}} \cap S_k^{\mathrm{out}}$ splits cleanly across $\partial D_{2 \cdot 4^k r}$: the inner event $S_0^c \cap \dots \cap S_{k-1}^c \cap S_k^{\mathrm{in}}$ is measurable in $\omega|_{D_{2 \cdot 4^k r}}$ with probability at most $\prod_{j=0}^{k-1} C_1 e^{-c_1 16^j r^2} \le C_2 e^{-c_2 16^{k-1} r^2}$, strictly independent of $S_k^{\mathrm{out}} \cap \{\partial D_{4^{k+1} r} \leftrightarrow \partial D_R\}$ (probability at most $C_0 \alpha_1^{\mathrm{an}}(4^{k+1} r, R)$). On $\{k^* = \infty\}$, all $S_0, \dots, S_{k_{\max}}$ fail where $4^{k_{\max}+1} r \le R < 4^{k_{\max}+2} r$ (so $4^{k_{\max}} r > R/16$), yielding probability at most $C_2 e^{-c_2 (R/16)^2} \le C_3 e^{-c_3 r^2} \alpha_1^{\mathrm{an}}(4r, R)$ by \cite[eq. (1.1)]{Van19}. Using quasi-multiplicativity and \cite[eq. (1.1)]{Van19} ($\alpha_1^{\mathrm{an}}(4^{k+1} r, R) \le C_4 4^{C_5 k} \alpha_1^{\mathrm{an}}(4r, R)$) and summing over $k \ge 0$ yields (2.3).
\end{proof}

\begin{corollary}[{Dyadic first-successful-screen isolation of an inserted point}]
Let $x \in \mathbb{R}^2$ be a deterministic point inserted into $\eta$ (with either black or white color), let $R \ge 16$, and let $A_j^{\mathrm{ins}}(x; R)$ denote the event that in $\omega \cup \{x\}$ either the modified cell $C_{\eta \cup \{x\}}(x)$ intersects $\partial D_R(x)$ or there exist $j$ alternating monochromatic paths emanating from $\partial C_{\eta \cup \{x\}}(x)$ to $\partial D_R(x)$ that are cell-disjoint outside the common cell $C_{\eta \cup \{x\}}(x)$ (for $j = 1$, simply $C_{\eta \cup \{x\}}(x) \leftrightarrow \partial D_R(x)$). Then for both $j = 1$ and $j = 4$, for every $p \in [1/4, 3/4]$ and every $R \in [16, L^{\mathrm{an}}(p)]$ (where $L^{\mathrm{an}}(1/2) := +\infty$),
\begin{equation}
  \mathbb{P}_p\bigl[A_j^{\mathrm{ins}}(x; R)\bigr] \le C \, v_{j, p}(1, R),
\end{equation}
for a universal constant $C < \infty$. Moreover, if $E_{\mathrm{ext}}$ is any event strictly measurable with respect to $\omega|_{\mathbb{R}^2 \setminus D_{2R}(x)}$, then
\[
  \mathbb{P}_p\bigl[E_{\mathrm{ext}} \cap A_j^{\mathrm{ins}}(x; R)\bigr] \le C \bigl(v_{j, p}(1, R) + e^{-c R^2}\bigr) \, \mathbb{P}_p[E_{\mathrm{ext}}],
\]
where the $e^{-c R^2}$ term accounts for the outer collar screen in $A^\circ(1.1 R, 1.8 R) + x$ localized inside $D_{2R}(x)$.

\end{corollary}

\begin{proof}
Center the base-$4$ split screens $S_k^{\mathrm{in}}(x), S_k^{\mathrm{out}}(x)$ from (2.4) at $x$ with base radius $r = 1$ for every $k \ge 0$ obeying $4^{k+1} \le R$, and define the first successful index $k_x^* := \min\{k \ge 0 : 4^{k+1} \le R \text{ and } S_k(x) \text{ holds}\}$ (setting $k_x^* := \infty$ if none succeeds).

On $\{k_x^* = k\}$ ($k \ge 0$), the outer screen $S_k^{\mathrm{out}}(x)$ insulates $\mathbb{R}^2 \setminus D_{4^{k+1}}(x)$ from $D_{2 \cdot 4^k}(x) \ni x$. Inserting $x$ therefore leaves the Voronoi coloring outside $D_{4^{k+1}}(x)$ untouched, and $C_{\eta \cup \{x\}}(x) \subset D_{4^{k+1}}(x)$ cannot meet $\partial D_R(x)$ once $4^{k+1} < R$. Thus $A_j^{\mathrm{ins}}(x; R) \cap \{k_x^* = k\}$ forces the unperturbed exterior arm event between $\partial D_{4^{k+1}}(x)$ and $\partial D_R(x)$ in $\mathcal{T}(\omega|_{\mathbb{R}^2 \setminus D_{2 \cdot 4^k}(x)})$. When $R \ge 2 \cdot 4^{k+1}$ this implies the canonical square-annulus event $V_j(x; 4^{k+1}, R/\sqrt{2})$, and when $R < 2 \cdot 4^{k+1}$ its probability is at most $1$. Crucially, this exterior event is strictly independent of the inner failure event $S_0(x)^c \cap \dots \cap S_{k-1}(x)^c \cap S_k^{\mathrm{in}}(x)$, which is measurable in $\eta|_{D_{2 \cdot 4^k}(x)}$ and has probability at most $1$ for $k = 0$ and at most $C_1 e^{-c_1 16^{k-1}}$ for $k \ge 1$. On $\{k_x^* = \infty\}$ (which also covers any large cell $C_{\eta \cup \{x\}}(x)$ reaching $\partial D_R(x)$ directly), every screen up to $4^{k_{\max}} > R/16$ fails, an event of probability at most $C_1 e^{-c_1 (R/16)^2}$.

Now we sum over $k \ge 0$. When $j = 4$ and $p \in [1/4, 3/4]$ with $R \le L^{\mathrm{an}}(p)$, color symmetry gives $v_{4, p}(r_1, r_2) = v_{4, 1 - p}(r_1, r_2)$; applying \cite[Proposition 1.10]{Van19} at $q := \max(p, 1 - p) \in [1/2, 3/4]$ (where $L^{\mathrm{an}}(q) = L^{\mathrm{an}}(p) \ge R$) yields $v_{4, p}(r_1, r_2) \asymp v_4(r_1, r_2)$ uniformly on $1 \le r_1 \le r_2 \le R$, so critical quasi-multiplicativity \cite[Proposition 1.6]{Van19} and \cite[eq. (1.1)]{Van19} apply directly. The same reference \cite[Proposition 1.10]{Van19} gives $v_{1, p}(r_1, r_2) \asymp \alpha_1^{\mathrm{an}}(r_1, r_2)$ for $j = 1$ and $p \in [1/2, 3/4]$ ($R \le L^{\mathrm{an}}(p)$).

For $j = 1$ and subcritical $p \in [1/4, 1/2)$ with $R \le L^{\mathrm{an}}(p)$, we check the elementary lower quasi-multiplicativity bound $v_{1, p}(1, R) \ge c \, v_{1, p}(1, t) v_{1, p}(t, R)$ ($1 \le t \le R \le L^{\mathrm{an}}(p)$) directly. By color symmetry and \cite[Proposition 5.2]{Van19} at $1 - p \in (1/2, 3/4]$ (concatenating shorter fixed-aspect rectangles of scale $\le L^{\mathrm{an}}(p)$ whenever a longer rectangle would pass $L^{\mathrm{an}}(p)$), fixed-ratio black crossing and circuit probabilities on scales $\le L^{\mathrm{an}}(p)$ stay uniformly bounded below. Gluing $A_1(1, 2t)$ to $A_1(t/2, R)$ via a black circuit in $A(t/2, 2t)$ through Harris--FKG yields $v_{1, p}(1, R) \ge c_0 v_{1, p}(1, 2t) v_{1, p}(t/2, R)$. Adjusting by bounded ratios gives $v_{1, p}(1, R) \ge c \, v_{1, p}(1, t) v_{1, p}(t, R)$, and iteration yields the polynomial lower bound $v_{1, p}(1, t) \ge c' t^{-C'}$.

In all cases, summing over $k \ge 0$ gives
\begin{equation}
  \mathbb{P}_p\bigl[A_j^{\mathrm{ins}}(x; R)\bigr] \le C_0 v_{j, p}(4, R) + \sum_{k \ge 1:\, 4^{k+1} \le R} C_1 e^{-c_1 16^{k-1}} C_0 v_{j, p}(4^{k+1}, R) + C_1 e^{-c_1 (R/16)^2} \le C \, v_{j, p}(1, R).
\end{equation}
Finally, for any $E_{\mathrm{ext}} \in \sigma(\omega|_{\mathbb{R}^2 \setminus D_{2R}(x)})$, intersect with the outer screen $\mathrm{Dense}(A^\circ(1.1 R, 1.8 R) + x; R/32)$ inside $D_{2R}(x)$, whose complement has probability $\le C e^{-c R^2}$ independently of $E_{\mathrm{ext}}$. On this screen, every $S_k(x)$ ($4^{k+1} \le R$) and every local arm event inside $D_R(x)$ depends only on $\omega|_{D_{2R}(x)}$ and is thus independent of $E_{\mathrm{ext}}$, giving the product bound.
\end{proof}

\subsection{Summary of Prior Inputs Used}

We record the exact statements from the literature invoked in Sections 3--6.

\begin{enumerate}
\item \textbf{Criticality, Harris--FKG, and RSW (\cite{BR06,Tas16,AGMT16}):} The critical threshold is $p_c = 1/2$ with $\theta^{\mathrm{an}}(1/2) = 0$ and $\theta^{\mathrm{an}}(p) > 0$ for $p > 1/2$ (\cite[Theorems 1--3]{BR06}). Write $\eta^+ = \{x \in \eta : \omega_x = +1\}$ and $\eta^- = \{x \in \eta : \omega_x = -1\}$ for the independent Poisson processes of black points (intensity $p$) and white points (intensity $1 - p$); events that are increasing in $\eta^+$ and decreasing in $\eta^-$ (hereafter \emph{black-increasing}) are positively correlated by the annealed Harris--FKG inequality (\cite[Section 3, Lemma 10]{BR06}, \cite[Proposition 1.2]{Tas16}). At criticality $p = 1/2$, for every aspect ratio $\rho > 0$ there exists $c(\rho) \in (0, 1)$ such that $c(\rho) \le \mathbb{P}_{1/2}[\mathrm{Cross}(\rho R, R)] \le 1 - c(\rho)$ for all $R \ge 1$ (\cite[Theorem 3]{Tas16}), and $\operatorname{Var}(\mathbb{P}_{1/2}^\eta[\mathrm{Cross}(\rho R, R)]) \le C(\rho) R^{-\alpha}$ for an absolute constant $\alpha > 0$ (\cite[Theorems 1.3 and 1.6]{Van25}, \cite[Theorems 1.1 and 1.4]{AGMT16}, and \cite[Appendix B]{Van19}).

\item \textbf{Annealed quasi-multiplicativity, near-critical RSW, and scaling relations (\cite{Van19}):}
\end{enumerate}
\begin{itemize}
\item For every $j \ge 1$, there exists $C(j) \ge 1$ such that $v_j(r_1, r_3) \asymp v_j(r_1, r_2) v_j(r_2, r_3)$ for all $1 \le r_1 \le r_2 \le r_3$ (\cite[Proposition 1.6]{Van19}).
\item Universal exponent and polynomial bounds: $v_5(r, R) \asymp (r/R)^2$ for $1 \le r \le R$ (\cite[Proposition 2.7]{Van19}), together with $c(r/R)^C \le v_j(r, R) \le C(r/R)^c$ (\cite[eq. (1.1)]{Van19}).
\item Near-critical phase: for $p \in (1/2, 3/4]$ and $R \in (0, L^{\mathrm{an}}(p)]$, annealed box-crossing bounds hold uniformly in $p$ (\cite[Proposition 5.2]{Van19}) and quenched box-crossing bounds hold outside a polynomially small geometry exception (\cite[Proposition 5.3(ii)]{Van19}), $v_{j, p}(r, R) \asymp v_j(r, R)$ for all $1 \le r \le R \le L^{\mathrm{an}}(p)$ (\cite[Proposition 1.10]{Van19}), and the two annealed scaling relations hold (\cite[Theorem 1.11, eqs. (1.3)--(1.4)]{Van19}):
\begin{equation}
  \theta^{\mathrm{an}}(p) \asymp \alpha_1^{\mathrm{an}}\bigl(L^{\mathrm{an}}(p)\bigr), \qquad L^{\mathrm{an}}(p)^2 \, v_4\bigl(L^{\mathrm{an}}(p)\bigr) \asymp \frac{1}{p - 1/2}.
\end{equation}

\end{itemize}
\begin{enumerate}
\item \textbf{Quantitative quenched arm variance (\cite{Van25}) and annealed spectral sample (\cite{Van21}):}
\end{enumerate}
\begin{itemize}
\item For every $j \ge 1$, there exists $C(j) < \infty$ such that for all $1 \le r \le R$, $\mathbb{E}[(\mathbb{P}^\eta[V_j(r, R)])^2] \le C(j) v_j(r, R)^2$ (\cite[Theorem 1.4, eq. (1.1)]{Van25}), and for $1 \le r \le R / 2$, $\operatorname{Var}(\mathbb{P}^\eta[V_j(r, R)]) \le C'(j) v_j(r, R)^2 r^2 v_4(r)^2$ (\cite[Theorem 1.4, eq. (1.2)]{Van25}).
\item For frozen dynamical Voronoi percolation, Fourier diagonalization holds with $\mathbb{E}[f_R(\omega^{\mathrm{froz}}(0)) \allowbreak f_R(\omega^{\mathrm{froz}}(t))] = \allowbreak \sum_{k \ge 0} \widehat{Q}_{f_R}^{\mathrm{an}}[|S| = k] e^{-kt}$ (\cite[Lemma 2.3]{Van21}), the annealed spectral lower tail satisfies $\mathbb{P}(0 < |\mathcal{S}_{f_R}^{\mathrm{an}}| \le \allowbreak r^2 v_4(r)) \le C \alpha_1^{\mathrm{an}}(r, R)$ for $1 \le r \le R$ (\cite[Theorem 2.7]{Van21}), and the square-crossing indicator $g_n = \mathbf{1}_{\mathrm{Cross}([0, n]^2)}$ has covariance tending to $0$ when $t_n n^2 v_4(n) \to \infty$ and bounded away from $0$ when $t_n n^2 v_4(n) \to 0$ (\cite[Theorem 1.7]{Van21}; we prove the stronger stability statement $\mathbb{P}[g_n(0) \neq g_n(t_n)] \to 0$ directly in Section 5.1 from \cite[Theorem 1.2]{Ope26c}).

\end{itemize}
\begin{enumerate}
\item \textbf{Conformal crossing law, $\mathrm{CLE}_6$ loop limit, and sharp pivotal amplitude (\cite{Ope26a,Ope26b,Ope26c}):}
\end{enumerate}
\begin{itemize}
\item Annealed Cardy crossing formula in every bounded Jordan quadrilateral (\cite[Theorem 1.1]{Ope26a}) and quenched Cardy limit in rectangles (\cite[Corollary 1.2]{Ope26a}).
\item Along deterministic good Voronoi sequences (\cite[Lemma 2.5]{Ope26b}), chordal exploration converges to chordal $\mathrm{SLE}_6$ with unqueried interior vertices remaining exact i.i.d. Bernoulli($1/2$) (\cite[Proposition 3.1]{Ope26b}), remaining face boundaries converge to Jordan curves obeying the contact rules of \cite[Lemmas 3.4 and 3.5]{Ope26b}, oriented loops converge to the full Camia--Newman $\mathrm{CLE}_6$ loop ensemble (\cite[Proposition 3.11]{Ope26b}), and color-order invariance holds in any topological rectangle on $\mathcal{D}(\eta)$ (\cite[Lemma 2.6]{Ope26b}).
\item The expected unit-square pivotal count satisfies $\lim_{\varepsilon\downarrow 0} \varepsilon^{3/4} \mathbb{E}[N_\varepsilon] = c_V \in (0, \infty)$ (\cite[Theorem 1.2]{Ope26c}), with the inserted-origin pivotal probability $f(R)$ satisfying $R^{5/4} f(R) \to a \in (0, \infty)$ (\cite[eq. (7.14)]{Ope26c}) and $f(R) \asymp A(b_*, R) = \alpha_4^{\mathrm{an}}(b_*, R)$ (\cite[Proposition 2.3, eq. (2.4)]{Ope26c}).

\end{itemize}

\section{Exact Critical Arm Exponents: Proof of Theorem 1.1}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig2_arm_exponents_scaling.pdf}
  \caption{Critical arm exponents and near-critical scaling laws for planar Poisson--Voronoi percolation. \textbf{(a)}~Bulk exponents $\alpha_1 = 5/48$ and $\alpha_\sigma = (k^2 - 1)/12$ ($k \ge 2$ polychromatic) alongside half-plane exponents $\alpha_{\sigma^+}^+ = k(k + 1)/6$ ($k \ge 1$) from Theorem~1.1, marking the pivotal value $\alpha_4 = 5/4$ and universal value $\alpha_5 = 2$. \textbf{(b)}~Leading power-law behavior of the subcritical susceptibility $\chi^{\mathrm{an}}(p)$ ($\gamma = 43/18$), sharp correlation length $L^{\mathrm{an}}(p)$ ($\nu = 4/3$, no $o(1)$ error), and percolation probability $\theta^{\mathrm{an}}(p)$ ($\beta = 5/36$) from Theorems~1.2 and~1.3.}
  \label{fig:exponents}
\end{figure}

We prove Theorem 1.1 in three stages, settling the bulk one-arm exponent, every polychromatic bulk $k$-arm exponent ($k \ge 2$), and every half-plane $k$-arm exponent ($k \ge 1$).

First, Subsection 3.1 separates the canonical arm events of \cite[Definition 1.5]{Van19} from strict cell-disjoint arm events. Using whole-cell buffered planar graphs with uncolored terminal stubs, we establish buffered quenched half-plane color-order invariance, a two-sided bulk slit-strand H\"older transfer with uniform $L^p$ strand-count moments, and a buffered canonical-to-strict comparison via independent square screening bands.

Next, Subsection 3.2 builds two-way buffered fixed-scale transfers between deterministic good Poisson--Voronoi sequences and the rescaled triangular lattice. For $k = 1$ this uses black-wired oriented loop matching; for canonical bulk and half-plane arms it uses slit-annulus one-sided extremal witnesses, discrete trimming, extended topological tubes, and rational polygonal subquads.

Finally, Subsection 3.3 proves a self-contained quenched all-black vertex-Menger gluing lemma for half-plane crossings (needing neither annealed Harris--FKG for $k \ge 2$ nor half-plane quasi-multiplicativity), derives triangular-lattice shell bounds without shared-boundary overlap, and finishes Theorem 1.1(a)--(d) in a non-circular order.

Throughout Section 3 we work at criticality $p = 1/2$ and write $\mathbb{P} = \mathbb{P}_{1/2}$, $\mathbb{P}^\eta = \mathbb{P}_{1/2}^\eta$, $\alpha_\sigma^{\mathrm{an}}(r, R) := \mathbb{P}[A_\sigma(r, R)]$, and $\alpha_{\sigma^+}^{+,\mathrm{an}}(r, R) := \mathbb{P}[A_{\sigma^+}^+(r, R)]$. Almost surely no four points of $\eta$ are cocircular, no three are collinear, no Voronoi vertex lies on $\{y = 0\}$, no Voronoi edge is horizontal or vertical, and every Voronoi vertex has degree $3$. We keep two bulk arm conventions strictly separate throughout:
\begin{itemize}
\item \textbf{Canonical arm events $V_j(r, R)$ of \cite[Definition 1.5 and Section 2.1]{Van19}:} For $j \ge 1$ and $0 < r \le R$, we reserve $V_j(r, R)$ and $v_j(r, R) := \mathbb{P}[V_j(r, R)]$ (with $v_j(R) := v_j(1, R)$) for the exact canonical $j$-arm event of \cite[Definition 1.5 and Section 2.1]{Van19}: for $j = 1$, a black continuous path in $A(r, R)$ joining $\partial B_r$ to $\partial B_R$; for even $j \ge 2$, $j$ continuous paths of alternating colors in $A(r, R)$ joining $\partial B_r$ to $\partial B_R$; and for odd $j \ge 3$, $j - 1$ continuous paths of alternating colors in $A(r, R)$ together with one additional black continuous path sharing no Voronoi cell with any of the other $j - 1$ paths. All cited critical results of \cite{Van19,Van25}, quasi-multiplicativity (\cite[Proposition 1.6]{Van19}), polynomial bounds (\cite[eq. (1.1)]{Van19}), second-moment comparison (\cite[Theorem 1.4, eq. (1.1)]{Van25}), quenched variance (\cite[Theorem 1.4, eq. (1.2)]{Van25}, for $1 \le r \le R / 2$), and quenched quasi-multiplicativity (\cite[Proposition 3.16]{Van25}, specifically for $j \in \{1\} \cup 2 \mathbb{N}^*$), apply verbatim to $V_j$ and $v_j$.
\item \textbf{Strict cell-disjoint arm events $A_\sigma(r, R)$ of Subsection 1.1 (\cite[pp. 5--6]{Ope26b}):} For $k \ge 2$ and any polychromatic $\sigma \in \{B, W\}^k$, $A_\sigma(r, R)$ demands $k$ pairwise cell-disjoint monochromatic continuous paths in $A(r, R)$ in counterclockwise cyclic order $\sigma$ (writing $A_k(r, R) := A_{\sigma_{\mathrm{alt}, k}}(r, R)$ for the canonical alternating word $\sigma_{\mathrm{alt}, k}$). While $A_1(r, R) = V_1(r, R)$ identically and $A_k(r, R) \subseteq V_k(r, R)$ holds for every $k \ge 2$ and $0 < r \le R$, the reverse inclusion can fail on an unscreened annulus $A(r, R)$ (for instance, a single large black Voronoi cell straddling the inner hole $B_r$ can carry two alternating black arms on opposite sides of $B_r$). Proposition 3.2 below bridges $V_k$ and strict cell-disjoint $A_\sigma$ rigorously on screened whole-cell buffered annuli.

\end{itemize}

\subsection{Half-Plane Color-Order Invariance, Canonical-to-Strict Comparison, and Bulk Slit-Strand Transfer}

\begin{lemma}[{Buffered quenched half-plane color-order invariance}]
Let $k \ge 1$ and let $\sigma^+, \tilde{\sigma}^+ \in \{B, W\}^k$ be any two half-plane color sequences. For every general-position $\eta$ (no Voronoi vertex on $\{y = 0\}$ and no horizontal Voronoi edge) and all real $0 < r \le R / 16$ such that every Voronoi cell intersecting $\partial B_{1.5 r}$ has diameter $< 0.1 r$ and every Voronoi cell intersecting $\partial B_{0.75 R}$ has diameter $< 0.06 R$,
\begin{equation}
  \mathbb{P}^\eta\big[A_{\sigma^+}^+(r, R)\big] \le \mathbb{P}^\eta\big[A_{\tilde{\sigma}^+}^+(2r, R / 2)\big].
\end{equation}
The same inequality holds deterministically on the rescaled triangular lattice $t^{-1}\mathbb{T}$ (positioned with a horizontal row of hexagon centers along $\{y = 0\}$) whenever the hexagon diameter is $< 0.1 r$.

\end{lemma}

\begin{proof}
Fix such a general-position $\eta$ and $0 < r \le R / 16$. Write $B_s^+ := B_s \cap \mathbb{H}$, and denote by $\operatorname{int}_{\mathbb{H}}(U)$ and $\partial_{\mathbb{H}} U$ the relative interior and relative boundary of $U \subseteq \mathbb{H}$ in the subspace topology of $\mathbb{H}$. For each $x \in \eta$, the clipped cell $C^+(x) := C(x) \cap \mathbb{H}$ is convex and connected; by general position, every nonempty $C^+(x)$ has nonempty interior in $\mathbb{H}$, and any two intersecting clipped cells share a nontrivial line segment in $\mathbb{H}$. Define the inner and outer whole-cell unions
\[\begin{gathered}
  K_{\mathrm{in}}^+ := \bigcup \bigl\{C^+(x) : x \in \eta,\; C^+(x) \cap B_{1.5 r}^+ \neq \emptyset\bigr\}, \\
  K_{\mathrm{out}}^+ := \bigcup \bigl\{C^+(x) : x \in \eta,\; C^+(x) \cap \bigl(\mathbb{H} \setminus \operatorname{int}_{\mathbb{H}}(B_{0.75 R}^+)\bigr) \neq \emptyset\bigr\}.
\end{gathered}\]
By the cell-diameter assumptions on $\partial B_{1.5 r}$ and $\partial B_{0.75 R}$, we have $B_{1.5 r}^+ \subseteq K_{\mathrm{in}}^+ \subseteq B_{1.6 r}^+$ and $\mathbb{H} \setminus \operatorname{int}_{\mathbb{H}}(B_{0.75 R}^+) \subseteq K_{\mathrm{out}}^+ \subseteq \mathbb{H} \setminus \operatorname{int}_{\mathbb{H}}(B_{0.69 R}^+)$, with $1.6 r < 2r \le R / 2 < 0.69 R$. Let $F_{\mathrm{in}}^+ \subseteq B_{1.6 r}^+$ be the union of $K_{\mathrm{in}}^+$ with all bounded connected components of $\mathbb{H} \setminus K_{\mathrm{in}}^+$, and let $U_{\mathrm{out}}^+$ be the connected component of $\mathbb{H} \setminus K_{\mathrm{out}}^+$ containing $0$, so $B_{0.69 R}^+ \subseteq U_{\mathrm{out}}^+ \subseteq B_{0.75 R}^+$.

Since every Voronoi vertex in $\{y > 0\}$ has degree $3$, none lies on $\{y = 0\}$, and no Voronoi edge is horizontal, $\partial_{\mathbb{H}} F_{\mathrm{in}}^+$ is a finite union of Voronoi edges meeting at degree-$2$ vertices in $\{y > 0\}$ and ending at degree-$1$ points on $\{y = 0\}$. It cannot meet $\{y = 0\}$ more than twice: any open baseline segment between two consecutive baseline contacts together with the joining boundary arc would bound a component of $\mathbb{H} \setminus K_{\mathrm{in}}^+$ already included in $F_{\mathrm{in}}^+$. Hence $\partial_{\mathbb{H}} F_{\mathrm{in}}^+$ is a single simple polygonal crosscut of $\mathbb{H}$ separating $B_{1.5 r}^+$ from $\mathbb{H} \setminus B_{1.6 r}^+$. Applying the same reasoning to $\mathbb{H} \setminus U_{\mathrm{out}}^+$ shows that $\partial_{\mathbb{H}} U_{\mathrm{out}}^+$ is a single simple polygonal crosscut separating $B_{0.69 R}^+$ from $\mathbb{H} \setminus B_{0.75 R}^+$.

Consequently, $\mathcal{R}_{\mathrm{graph}}^+ := \overline{U_{\mathrm{out}}^+} \setminus \operatorname{int}_{\mathbb{H}}(F_{\mathrm{in}}^+)$ is a topological rectangle in $\mathbb{H}$ with $A^+(1.6 r, 0.69 R) \subseteq \mathcal{R}_{\mathrm{graph}}^+ \subseteq A^+(1.5 r, 0.75 R)$, tiled by complete clipped cells $\{C^+(x) : x \in V(\mathcal{R}_{\mathrm{graph}}^+)\}$ without any split cell.

Form a finite embedded plane graph $H_{\mathrm{hp}}$ in $\mathcal{R}_{\mathrm{graph}}^+$ as follows: place one vertex $p_x \in \operatorname{int}(C^+(x))$ per site $x \in V(\mathcal{R}_{\mathrm{graph}}^+)$, draw an edge $\{p_x, p_y\}$ inside $C^+(x) \cup C^+(y)$ across the midpoint of each shared side $C^+(x) \cap C^+(y)$, and attach pairwise disjoint uncolored stubs from $p_x$ to the relative interiors of the sides of $C^+(x)$ lying along $\partial_{\mathbb{H}} F_{\mathrm{in}}^+$ or $\partial_{\mathbb{H}} U_{\mathrm{out}}^+$ in boundary order, merging the outer endpoints on each target arc into an uncolored fan terminal as in \cite[Lemma 2.6]{Ope26b}. Interior vertices correspond to distinct sites $x \in V(\mathcal{R}_{\mathrm{graph}}^+)$ with independent Bernoulli$(1/2)$ colors under $\mathbb{P}^\eta$, and a cell meeting both crosscuts gives a valid single-cell crossing.

Every witness of $A_{\sigma^+}^+(r, R)$ traverses $\mathcal{R}_{\mathrm{graph}}^+ \subset A^+(r, R)$ and trims to a vertex-disjoint witness of $A_{\sigma^+}(H_{\mathrm{hp}})$ in the same order. In reverse, drawing any witness of $A_{\tilde{\sigma}^+}(H_{\mathrm{hp}})$ continuously through cell interiors and relative interiors of shared sides inside $\mathcal{R}_{\mathrm{graph}}^+$ (from $B_{1.6 r}^+$ to $\mathbb{H} \setminus \operatorname{int}_{\mathbb{H}}(B_{0.69 R}^+)$) and trimming at $\partial B_{2r} \cap \mathbb{H}$ and $\partial B_{R / 2} \cap \mathbb{H}$ produces a strict cell-disjoint witness of $A_{\tilde{\sigma}^+}^+(2r, R / 2)$. Applying \cite[Lemma 2.6]{Ope26b} to $H_{\mathrm{hp}}$ gives
\[
  \mathbb{P}^\eta\big[A_{\sigma^+}^+(r, R)\big] \le \mathbb{P}^\eta\big[A_{\sigma^+}(H_{\mathrm{hp}})\big] = \mathbb{P}^\eta\big[A_{\tilde{\sigma}^+}(H_{\mathrm{hp}})\big] \le \mathbb{P}^\eta\big[A_{\tilde{\sigma}^+}^+(2r, R / 2)\big],
\]
which is (3.1). On $t^{-1}\mathbb{T}$ with a horizontal row of hexagon centers along $\{y = 0\}$, every hexagon edge meeting $\{y = 0\}$ is vertical and every clipped hexagon $H^+(v) = H(v) \cap \mathbb{H}$ is convex with degree-$3$ interior vertices, so the same construction carries over whenever the hexagon diameter is $< 0.1 r$.
\end{proof}

\begin{proposition}[{Buffered canonical-to-strict comparison and bulk slit-strand H\"older transfer}]
Let $k \ge 2$ and let $\sigma, \sigma' \in \{B, W\}^k$ be any two polychromatic color sequences. For every general-position $\eta$ and $0 < r \le R / 16$ such that every Voronoi cell intersecting $\partial B_{1.5 r}$ has diameter $< 0.1 r$ and every Voronoi cell intersecting $\partial B_{0.75 R}$ has diameter $< 0.06 R$, let $\mathcal{A}_{\mathrm{graph}} = \overline{U_{\mathrm{out}}} \setminus \operatorname{int}(F_{\mathrm{in}})$ be the whole-cell topological annulus satisfying $A(1.6 r, 0.69 R) \subseteq \mathcal{A}_{\mathrm{graph}} \subseteq A(1.5 r, 0.75 R)$ (constructed identically to Lemma 3.1 without half-plane clipping), let $H_{\mathrm{ann}}$ be its embedded site graph with uncolored terminal stubs, and let $N^\eta(r, R)$ denote the number of maximal through disagreement Voronoi-edge strands crossing $\operatorname{int}(\mathcal{A}_{\mathrm{graph}})$ from $\partial F_{\mathrm{in}}$ to $\partial U_{\mathrm{out}}$. Then for every $p \in (1, \infty)$:

\begin{enumerate}
\item (Buffered canonical-to-strict sandwich and quenched H\"older transfer.) For every such $\eta$ and $0 < r \le R / 16$,
\begin{equation}
  A_k(r, R) \;\subseteq\; V_k(r, R) \;\subseteq\; A_k(H_{\mathrm{ann}}) \;\subseteq\; A_k(2r, R / 2),
\end{equation}
\end{enumerate}
and
\begin{equation}
  \mathbb{P}^\eta\big[A_\sigma(r, R)\big] \le k \, \mathbb{E}^\eta\big[N^\eta(r, R)^p\big]^{1/p} \, \mathbb{P}^\eta\big[A_{\sigma'}(2r, R / 2)\big]^{1 - 1/p},
\end{equation}
where the left-hand side of (3.3) may also be replaced by $\mathbb{P}^\eta[V_k(r, R)]$ when $\sigma = \sigma_{\mathrm{alt}, k}$.

\begin{enumerate}
\item (Uniform $L^p$ strand-count moments.) Setting $N^\eta(r, R) := 0$ whenever the boundary-diameter condition fails, there exists $M_p < \infty$ independent of $r, R$ such that for all $r \ge 1$ and $R \ge 16 r$,
\begin{equation}
  \mathbb{E}\big[N^\eta(r, R)^p\big] \le M_p.
\end{equation}
\end{enumerate}
Moreover, setting $s := \sqrt{r R}$, there exists a point-process event $\mathcal{E}_{s, p}$ with $\mathbb{P}[\mathcal{E}_{s, p}^c] \le C_p s^{-4p}$ on which $\mathbb{E}^\eta[N^\eta(r, R)^p] \le C_p' < \infty$ deterministically.

\begin{enumerate}
\item (Annealed H\"older transfer between strict $A_\sigma$ and canonical $V_k$.) There exist a constant $r_0'(k) \ge 4$ (independent of $p$) and constants $C_{k, p} < \infty$ (independent of $r, R$) such that for all $r \ge r_0'(k)$ and $R \ge 32 r$,
\begin{equation}
  \alpha_\sigma^{\mathrm{an}}(r, R) \le C_{k, p} \, v_k(r, R)^{1 - 1/p} \qquad \text{and} \qquad v_k(r, R) \le C_{k, p} \, \alpha_\sigma^{\mathrm{an}}(4r, R / 2)^{1 - 1/p}.
\end{equation}

\end{enumerate}
\end{proposition}

\begin{proof}
For item 1, fix such a general-position $\eta$ and $0 < r \le R / 16$. Since every Voronoi vertex has degree $3$, both $\partial F_{\mathrm{in}}$ and $\partial U_{\mathrm{out}}$ are simple polygonal Jordan curves of Voronoi edges. Thus $\mathcal{A}_{\mathrm{graph}} = \overline{U_{\mathrm{out}}} \setminus \operatorname{int}(F_{\mathrm{in}})$ is a topological annulus tiled by complete Voronoi cells $\{C(x) : x \in V(\mathcal{A}_{\mathrm{graph}})\}$, nested as $A(2r, R/2) \subset A(1.6 r, 0.69 R) \subseteq \mathcal{A}_{\mathrm{graph}} \subseteq A(1.5 r, 0.75 R) \subset A(r, R)$. Construct $H_{\mathrm{ann}}$ in $\mathcal{A}_{\mathrm{graph}}$ just as in Lemma 3.1: one vertex $p_x \in \operatorname{int}(C(x))$ per cell, internal edges through shared cell-side midpoints, and uncolored terminal stubs to the relative interiors of boundary sides along $\partial F_{\mathrm{in}}$ and $\partial U_{\mathrm{out}}$ in cyclic order.

We first check (3.2). Obviously $A_k(r, R) \subseteq V_k(r, R)$. Conversely, assume $V_k(r, R)$ occurs and take simple ordered trims $(\gamma_1, \dots, \gamma_k)$ of its $k$ continuous paths inside $\mathcal{A}_{\mathrm{graph}} \subset A(r, R)$ joining $\partial F_{\mathrm{in}}$ to $\partial U_{\mathrm{out}}$, nudging any turns at degree-$3$ vertices into their own colors so opposite-colored curves are compactly disjoint inside $\mathcal{A}_{\mathrm{graph}}$ (keeping the explicit cell-disjointness of the extra odd arm from \cite[Definition 1.5]{Van19}).

Before passing to site chains, use these ordered alternating crossings as topological separators. For $k \in \{2, 3\}$, the alternating subfamily contains at most one arm per color. For $k \ge 4$, any two same-color crossings $\gamma_i, \gamma_{i'}$ in the alternating subfamily are separated in $\mathcal{A}_{\mathrm{graph}}$ by two intervening opposite-colored crossings $\gamma_{\ell_1}, \gamma_{\ell_2}$ that cut $\mathcal{A}_{\mathrm{graph}}$ into two disjoint topological rectangles putting $\gamma_i$ and $\gamma_{i'}$ in different components. No single whole cell $C(x) \subset \mathcal{A}_{\mathrm{graph}}$ of their common color can intersect both $\gamma_i$ and $\gamma_{i'}$: otherwise connecting the two contact points via two straight segments through an interior point of $C(x)$ (whose open path lies in $\operatorname{int}(C(x)) \subset \mathcal{A}_{\mathrm{graph}}$ and hence misses $\gamma_{\ell_1}, \gamma_{\ell_2}$ even if both contacts share a cell side) would join $\gamma_i$ to $\gamma_{i'}$, contradicting separation. The cell sets visited by the $k$ trimmed arms are therefore pairwise disjoint in $V(\mathcal{A}_{\mathrm{graph}})$. Extracting a simple site path $\pi_i$ in $H_{\mathrm{ann}}$ from each gives a witness of $A_k(H_{\mathrm{ann}})$, showing $V_k(r, R) \subseteq A_k(H_{\mathrm{ann}})$. Drawing any witness of $A_{\sigma'}(H_{\mathrm{ann}})$ continuously through cell interiors and shared-side relative interiors and trimming at $\partial B_{2r}$ and $\partial B_{R/2}$ yields $A_{\sigma'}(2r, R / 2)$; setting $\sigma' = \sigma_{\mathrm{alt}, k}$ completes (3.2).

For (3.3), note that $A_\sigma(r, R) \subseteq A_\sigma(H_{\mathrm{ann}})$ and $V_k(r, R) \subseteq A_k(H_{\mathrm{ann}})$. Because $\sigma$ and $\sigma'$ are both polychromatic, on $A_\sigma(H_{\mathrm{ann}})$ some cyclic gap $g \in \{1, \dots, k\}$ satisfies $\sigma_g \neq \sigma_{g+1}$ (modulo $k$). Between the two opposite-colored arms at gap $g$, the trivalent Voronoi edge graph of $\mathcal{A}_{\mathrm{graph}}$ holds a maximal through disagreement Voronoi-edge strand $\gamma$ crossing $\operatorname{int}(\mathcal{A}_{\mathrm{graph}})$ from $\partial F_{\mathrm{in}}$ to $\partial U_{\mathrm{out}}$ with orientation $o \in \{+, -\}$ ($o = +$ for black counterclockwise and white clockwise, $o = -$ for the reverse) whose incident bank cells avoid all vertices of the remaining $k - 2$ arms (\cite[Proof of Lemma 2.7]{Ope26b}).

Slitting $\mathcal{A}_{\mathrm{graph}}$ along any candidate simple Voronoi-edge crossing $\gamma$ and removing both banks of incident cells leaves an embedded plane graph $G(\gamma)$ in a topological rectangle (keeping uncolored stubs on the remaining boundary arcs) whose vertices still carry independent Bernoulli$(1/2)$ colors under $\mathbb{P}^\eta$, strictly independent of $\{\gamma \text{ occurs with orientation } o\}$. Let $\tau(\sigma, g) := (\sigma_{g+2}, \dots, \sigma_{g+k-1}) \in \{B, W\}^{k-2}$ (modulo $k$) be the remaining cyclic color word after deleting $(\sigma_g, \sigma_{g+1})$, and rotate $\sigma'$ for each orientation $o$ so its outer entries match the two banks of $\gamma$, leaving interior list $\tau'(\sigma', o) \in \{B, W\}^{k-2}$. Then
\[
  A_\sigma(H_{\mathrm{ann}}) \;\subseteq\; \bigcup_{g:\, \sigma_g \neq \sigma_{g+1}} \bigcup_{o \in \{+, -\}} \bigcup_{\gamma} \Big(\{\gamma \text{ occurs with orientation } o\} \cap E_{\tau(\sigma, g)}(G(\gamma))\Big).
\]
By bank independence and \cite[Lemma 2.6]{Ope26b} applied conditionally on $\gamma$ to $G(\gamma)$ (valid with vertex deletions and uncolored fan terminals), every $g, o, \gamma$ satisfies
\[\begin{aligned}
  &\mathbb{P}^\eta\Big[\{\gamma \text{ occurs with orientation } o\} \cap E_{\tau(\sigma, g)}(G(\gamma))\Big] \\
  &\qquad = \mathbb{P}^\eta\Big[\{\gamma \text{ occurs with orientation } o\} \cap E_{\tau'(\sigma', o)}(G(\gamma))\Big].
\end{aligned}\]
Since the right-hand event implies $\{\gamma \text{ occurs with orientation } o\} \cap A_{\sigma'}(H_{\mathrm{ann}})$ and each maximal through strand $\gamma$ has a unique orientation $o \in \{+, -\}$, summing over $g, o, \gamma$ yields
\[\begin{aligned}
  \mathbb{P}^\eta\big[A_\sigma(H_{\mathrm{ann}})\big]
  &\le k \sum_{o \in \{+, -\}} \sum_{\gamma} \mathbb{P}^\eta\big[\{\gamma \text{ occurs with orientation } o\} \cap A_{\sigma'}(H_{\mathrm{ann}})\big] \\
  &= k \, \mathbb{E}^\eta\big[N^\eta(r, R) \, \mathbf{1}_{A_{\sigma'}(H_{\mathrm{ann}})}\big].
\end{aligned}\]
H\"older's inequality under $\mathbb{P}^\eta$ with exponents $(p, p/(p-1))$, combined with $A_{\sigma'}(H_{\mathrm{ann}}) \subseteq A_{\sigma'}(2r, R / 2)$, proves (3.3).

For item 2, fix $p \in (1, \infty)$, $r \ge 1$, and $R \ge 16 r$, and put $s := \sqrt{r R} \ge 4 r$, so $A(s, 2s) \subset \operatorname{int}(\mathcal{A}_{\mathrm{graph}})$. As in \cite[Proof of Lemma 2.7, p. 11]{Ope26b}, consider the $N^\eta(r, R)$ maximal through disagreement strands on $\mathcal{A}_{\mathrm{graph}}$ \emph{before} restricting to $A(s, 2s)$. They divide $\mathcal{A}_{\mathrm{graph}}$ into $N^\eta(r, R)$ alternating black and white sectors: each black sector touches at most two strands, while distinct black sectors are separated by whole white banks and share no cells. Taking one crossing of $A(s, 2s)$ inside the black bank of each black sector shows that $\{N^\eta(r, R) \ge 2m\}$ forces $m$ vertex-disjoint black crossings of $A(s, 2s)$ on $\mathcal{D}(\eta)$. Quenched BK under $\mathbb{P}^\eta$ therefore gives
\begin{equation}
\begin{gathered}
  \mathbb{P}^\eta\big[N^\eta(r, R) \ge 2m\big] \le \mathbb{P}^\eta\big[A_1(s, 2s)\big]^m \le \big(1 - \mathbb{P}^\eta[\mathrm{Circ}_{\mathrm{int}}^*(s, 2s)]\big)^m \\
  (\forall\, m \ge 1),
\end{gathered}
\end{equation}
where $\mathrm{Circ}_{\mathrm{int}}^*(s, 2s)$ is the event that a white circuit surrounds $B_s$ strictly inside $\operatorname{int}(A(s, 2s))$.

Let $s_0(p) \ge 100$ be the threshold from \cite[Proposition 2.13]{Van19} with $\delta = 1/100$ and $\gamma = 4p$. For $s \ge s_0(p)$, put $\mathcal{E}_{s, p} := \mathrm{QBC}_{1/100}^{4p}(B_{4s})$, so $\mathbb{P}[\mathcal{E}_{s, p}^c] \le C_p s^{-4p}$. On $\mathcal{E}_{s, p}$, quenched Harris--FKG yields $\mathbb{P}^\eta[\mathrm{Circ}_{\mathrm{int}}^*(s, 2s)] \ge c_0(p) > 0$, making $\mathbb{E}^\eta[N^\eta(r, R)^p] \le C_p' < \infty$ deterministically via (3.6). When $4 \le s < s_0(p)$, simply set $\mathcal{E}_{s, p} := \emptyset$ and enlarge $C_p$ so that $\mathbb{P}[\mathcal{E}_{s, p}^c] = 1 \le C_p s^{-4p}$.

To control the complement $\mathcal{E}_{s, p}^c$, write $U_s(\eta) := \{x \in \eta : C(x) \cap B_{2s} \neq \emptyset\}$. Because Voronoi vertices almost surely have degree $3$, distinct through strands crossing $A(s, 2s)$ are edge-disjoint on Voronoi edges hitting $B_{2s}$, so Euler's formula gives $N^\eta(r, R) \le 3 |U_s(\eta)|$. Splitting $\mathbb{R}^2$ into $B_{4s}$ and dyadic shells $A(2^\ell s, 2^{\ell+1} s)$ ($\ell \ge 2$), any point $x \in \eta \cap A(2^\ell s, 2^{\ell+1} s)$ in $U_s(\eta)$ requires an empty disk of radius $\ge 2^{\ell-1} s$ centered in $B_{2s}$ (probability $\le C e^{-c 4^\ell s^2}$). Minkowski's inequality and Cauchy--Schwarz give $\||U_s(\eta)|\|_{2p} \le C_1(p) s^2$, so Cauchy--Schwarz on $\mathcal{E}_{s, p}^c$ yields $\mathbb{E}[N^\eta(r, R)^p \mathbf{1}_{\mathcal{E}_{s, p}^c}] \le 3^p C_1(p)^p s^{2p} (C_p s^{-4p})^{1/2} \le C_2(p) < \infty$, establishing (3.4).

For item 3, we introduce pairwise disjoint \textbf{square} screening bands indexed by $j \ge 0$, avoiding circular-corner effects. For each $j \ge 0$ with $t_j := 4^j r \le R / 32$, put $S_j^{\mathrm{sq}} := \mathrm{Dense}(A(2.7 t_j, 3.3 t_j); t_j / 100)$ and set $S_{\mathrm{out}}^{\mathrm{sq}}(R) := \mathrm{Dense}(A(0.68 R, 0.82 R); R / 100)$. Since each square of side $t_j / 100$ has diagonal $\sqrt{2}\, t_j / 100 < 0.02 t_j$, $S_j^{\mathrm{sq}}$ depends only on $\eta|_{A(2.65 t_j, 3.35 t_j)}$ and $S_{\mathrm{out}}^{\mathrm{sq}}(R)$ only on $\eta|_{A(0.65 R, 0.85 R)}$. Their supports are thus pairwise disjoint, with $\mathbb{P}[(S_j^{\mathrm{sq}})^c] \le C_1 e^{-c_1 16^j r^2}$ and $\mathbb{P}[S_{\mathrm{out}}^{\mathrm{sq}}(R)^c] \le C_1 e^{-c_1 R^2}$ by Lemma 2.1(a). On $S_j^{\mathrm{sq}}$, every cell hitting $\partial B_{3 t_j}$ has diameter $< 0.06 t_j < 0.1 (2 t_j)$, and the graph $H_{\mathrm{ann}}^{(j)}$ at scale $(2 t_j, R)$ is determined by $\omega|_{\mathbb{R}^2 \setminus B_{2.6 t_j}}$, strictly independent of prior failures $(S_0^{\mathrm{sq}})^c \cap \dots \cap (S_{j-1}^{\mathrm{sq}})^c$ inside $B_{0.85 t_j}$. On $S_{\mathrm{out}}^{\mathrm{sq}}(R)$, every cell hitting $\partial B_{0.75 R}$ likewise has diameter $< 0.06 R$.

Put $j^* := \min\{j \ge 0 : 4^j r \le R / 32 \text{ and } S_j^{\mathrm{sq}} \text{ holds}\}$ ($j^* := \infty$ if none). On $\{j^* = j\} \cap S_{\mathrm{out}}^{\mathrm{sq}}(R)$, factor out the independent earlier failure probability ($1$ if $j = 0$, at most $C_1 e^{-c_1 16^{j-1} r^2}$ if $j \ge 1$) \emph{first}. Then apply (3.3) with $\sigma' = \sigma_{\mathrm{alt}, k}$, together with $A_k(4 t_j, R / 2) \subseteq V_k(4 t_j, R / 2)$, H\"older's inequality over $\eta$, and (3.4):
\[
  \mathbb{E}\Big[\mathbf{1}_{S_j^{\mathrm{sq}} \cap S_{\mathrm{out}}^{\mathrm{sq}}(R)} \mathbb{P}^\eta\big[A_\sigma(H_{\mathrm{ann}}^{(j)})\big]\Big] \le k M_p^{1/p} \, v_k(4 t_j, R / 2)^{1 - 1/p}.
\]
Summing over $j \ge 0$ alongside $\{j^* = \infty\} \cup S_{\mathrm{out}}^{\mathrm{sq}}(R)^c$ (probability $\le C_1 e^{-c_1 (R/128)^2}$) via annealed quasi-multiplicativity of $v_k$ (\cite[Proposition 1.6]{Van19}) and \cite[eq. (1.1)]{Van19} gives the first bound in (3.5).

For the reverse inequality with $r_0'(k)$ independent of $p$, write $\mathcal{G}_{\mathrm{end}} := S_0^{\mathrm{sq}} \cap S_{\mathrm{out}}^{\mathrm{sq}}(R)$, so $\mathbb{P}[\mathcal{G}_{\mathrm{end}}^c] \le 2 C_1 e^{-c_1 r^2}$. Cauchy--Schwarz and \cite[Theorem 1.4, eq. (1.1)]{Van25} ($\mathbb{E}[\mathbb{P}^\eta[V_k(r, R)]^2] \le C(k) v_k(r, R)^2$) yield
\[
  \mathbb{P}\big[V_k(r, R) \cap \mathcal{G}_{\mathrm{end}}^c\big] = \mathbb{E}\big[\mathbf{1}_{\mathcal{G}_{\mathrm{end}}^c} \mathbb{P}^\eta[V_k(r, R)]\big] \le \mathbb{P}[\mathcal{G}_{\mathrm{end}}^c]^{1/2} \, C(k)^{1/2} v_k(r, R) \le C_2(k) e^{-\frac{c_1}{2} r^2} v_k(r, R).
\]
Pick $r_0'(k) \ge 4$ (independent of $p$) with $C_2(k) e^{-\frac{c_1}{2} r_0'(k)^2} \le 1 / 2$; then $\mathbb{P}[V_k(r, R) \cap \mathcal{G}_{\mathrm{end}}] \ge \frac{1}{2} v_k(r, R)$ whenever $r \ge r_0'(k)$ and $R \ge 32 r$. On $\mathcal{G}_{\mathrm{end}}$, (3.2) at scale $(2r, R)$ gives $V_k(r, R) \subseteq V_k(2r, R) \subseteq A_k(H_{\mathrm{ann}}^{(0)})$, and applying (3.3) from $\sigma_{\mathrm{alt}, k}$ to $\sigma$ on $H_{\mathrm{ann}}^{(0)}$ with H\"older's inequality over $\eta$ and (3.4) yields $\frac{1}{2} v_k(r, R) \le k M_p^{1/p} \alpha_\sigma^{\mathrm{an}}(4r, R / 2)^{1 - 1/p}$, completing (3.5).
\end{proof}

\subsection{Two-Way Buffered Fixed-Scale Transfer Between Voronoi and Triangular-Lattice Percolation}

We now prove two-way buffered fixed-scale comparisons between deterministic good Poisson--Voronoi sequences and the rescaled triangular lattice $\mathbb{T}$, working uniformly with real aspect ratios $\lambda \ge 16$. Recall from \cite[Lemma 2.5]{Ope26b} that from every vanishing mesh sequence $\varepsilon_n \downarrow 0$ in the Poisson model one can extract a subsequence and couple its geometries on a common probability space so that almost surely $\mathcal{D}(\eta_{\varepsilon_n})$ forms a \emph{deterministic good sequence} (including any pre-specified countable family of enlarged annuli and translated rational polygon tests), and that $\varepsilon_n \mathbb{T}$ is a deterministic good sequence deterministically.

\begin{lemma}[{Two-way buffered fixed-scale transfer for bulk $k = 1$}]
Fix $\lambda \ge 16$. Let $\mathcal{T}_n^{(1)}$ and $\mathcal{T}_n^{(2)}$ be any two deterministic good sequences in the sense of \cite[Lemma 2.5]{Ope26b}. Then
\begin{equation}
  \limsup_{n \to \infty} \mathbb{P}^{\mathcal{T}_n^{(1)}}\big[A_1(1, \lambda)\big] \le \liminf_{n \to \infty} \mathbb{P}^{\mathcal{T}_n^{(2)}}\big[A_1(2, \lambda / 2)\big].
\end{equation}

\end{lemma}

\begin{proof}
Extract two separate subsequences: $(n_m^{(1)})$ attaining $\limsup_n \mathbb{P}^{\mathcal{T}_n^{(1)}}[A_1(1, \lambda)]$ and $(n_m^{(2)})$ attaining $\liminf_n \mathbb{P}^{\mathcal{T}_n^{(2)}}[A_1(2, \lambda / 2)]$, and pair them as $(\widetilde{\mathcal{T}}_m^{(1)}, \widetilde{\mathcal{T}}_m^{(2)}) := (\mathcal{T}_{n_m^{(1)}}^{(1)}, \mathcal{T}_{n_m^{(2)}}^{(2)})$. For each $a \in \{1, 2\}$, construct chord-free graph-disk approximations $D_m^{(a)}$ on $\widetilde{\mathcal{T}}_m^{(a)}$ to $B_{0.8\lambda}$ whose outer boundary cycles $\partial D_m^{(a)}$ lie in the thin collar $A(0.78\lambda, 0.82\lambda)$, converge in boundary curve order to the fixed Jordan curve $\partial B_{0.8\lambda}$ (as in \cite[Section 2 and Lemma 2.5]{Ope26b}), and are wired monochromatically black, while all interior vertices strictly inside $D_m^{(a)}$ carry their independent fair Bernoulli$(1/2)$ colors. Since $\lambda \ge 16$, we have $1 < 1.2 < 1.8 < 2 < 0.5\lambda < 0.78\lambda < 0.82\lambda < \lambda$.

Once the cell mesh on $B_\lambda$ is smaller than $0.05$:
\begin{enumerate}
\item On $\widetilde{\mathcal{T}}_m^{(1)}$, if $A_1(1, \lambda)$ holds in the free configuration, a free interior black path joins $\partial B_{1.1}$ to $\partial D_m^{(1)}$, so no interface loop of $D_m^{(1)}$ separates $B_{1.2}$ from $\partial D_m^{(1)}$.
\item On $\widetilde{\mathcal{T}}_m^{(2)}$, when $A_1(2, \lambda / 2)$ fails in the free configuration, planar duality on $\operatorname{int}(D_m^{(2)})$ gives a white circuit $\Gamma_W$ in $A(2, \lambda / 2)$ enclosing $B_2$. Since $\partial D_m^{(2)}$ is wired black, the maximal white cluster $\mathcal{W}$ of $\Gamma_W$ inside $D_m^{(2)}$ never hits $\partial D_m^{(2)}$ (ruling out any all-white configuration). Its outer boundary is therefore a nonempty oriented interface loop of $D_m^{(2)}$ outside $B_{1.8}$ winding nontrivially around $0$.

\end{enumerate}
Pick a non-atomic diameter cutoff $\delta_0 \in (0, 1)$ for the limiting oriented $\mathrm{CLE}_6$ loop ensemble of \cite[Proposition 3.11]{Ope26b} on $B_{0.8\lambda}$; every loop outside $B_{1.8}$ with nonzero winding around $0$ has diameter $\ge 3.6 > \delta_0$. By \cite[Proposition 3.11]{Ope26b}, we can couple the colorings on $D_m^{(1)}$ and $D_m^{(2)}$ so that with probability tending to $1$ as $m \to \infty$, all loops of diameter $\ge \delta_0$ pair up bijectively within curve-metric distance $< 0.1$. Whenever this matching holds, if $\gamma^{(2)}$ in $D_m^{(2)}$ lies outside $B_{1.8}$ with nonzero winding around $0$, the straight-line homotopy to its partner $\gamma^{(1)}$ in $D_m^{(1)}$ remains outside $B_{1.7} \supset B_{1.2}$. Thus $\gamma^{(1)}$ also stays outside $B_{1.2}$ with the same nonzero winding around $0$, separating $B_{1.2}$ from $\partial D_m^{(1)}$. Combining this with items 1 and 2 yields (3.7).
\end{proof}

\begin{proposition}[{Two-way buffered fixed-scale transfer for canonical bulk and half-plane arms}]
Fix $\lambda \ge 16$ and any two deterministic good sequences $\mathcal{T}_n^{(1)}$ and $\mathcal{T}_n^{(2)}$ in the sense of \cite[Lemma 2.5]{Ope26b}.

\begin{enumerate}
\item (Canonical bulk alternating source to strict cell-disjoint target.) For every integer $k \ge 2$ (setting $V_k := A_k$ on $\mathbb{T}$),
\begin{equation}
  \limsup_{n \to \infty} \mathbb{P}^{\mathcal{T}_n^{(1)}}\big[V_k(1, \lambda)\big] \le \liminf_{n \to \infty} \mathbb{P}^{\mathcal{T}_n^{(2)}}\big[A_k(2.5, \lambda / 2)\big].
\end{equation}

\item (Half-plane alternating arms.) For every integer $k \ge 1$ and the vertical translation $z_+ := (0, 0.1)$,
\begin{equation}
  \limsup_{n \to \infty} \mathbb{P}^{\mathcal{T}_n^{(1)}}\big[z_+ + A_k^+(1, \lambda)\big] \le \liminf_{n \to \infty} \mathbb{P}^{\mathcal{T}_n^{(2)}}\big[A_k^+(2.5, \lambda / 2)\big],
\end{equation}
\end{enumerate}
and symmetrically $\limsup_{n \to \infty} \mathbb{P}^{\mathcal{T}_n^{(1)}}[A_k^+(1, \lambda)] \le \liminf_{n \to \infty} \mathbb{P}^{\mathcal{T}_n^{(2)}}[(-z_+) + A_k^+(2.5, \lambda / 2)]$.

\end{proposition}

\begin{proof}
As in Lemma 3.3, extract separate subsequences $(n_m^{(1)})$ and $(n_m^{(2)})$ attaining the left-hand $\limsup$ and right-hand $\liminf$ respectively, and pair them as $(\widetilde{\mathcal{T}}_m^{(1)}, \widetilde{\mathcal{T}}_m^{(2)})$. Let $\mathbf{X}_m^{(a)} \in \{0, 1\}^{\mathbb{N}}$ ($a \in \{1, 2\}$) denote the countable vector of rational polygonal quad black-crossing indicators (including rotated mark assignments on every rational quad, with no polygon side coinciding with lattice edges of $\mathbb{T}$) on $\widetilde{\mathcal{T}}_m^{(a)}$. By \cite[Proposition 4.5]{Ope26b}, the finite-dimensional distributions of $\mathbf{X}_m^{(1)}$ and $\mathbf{X}_m^{(2)}$ converge to the same limiting law $\mu_{\mathbf{X}}$ on the compact metrizable product space $\{0, 1\}^{\mathbb{N}}$. Before constructing the coupling, we define the witness curves and marked endpoints $(\gamma_1^*, \dots, \gamma_k^*, \gamma_1^{\mathrm{trim}}, \dots, \gamma_k^{\mathrm{trim}}, u_{1, m}, \dots, v_{k, m})$ on $\widetilde{\mathcal{T}}_m^{(1)}$ in Part 1 below. Passing to a further subsequence along which the joint law of $(\mathbf{X}_m^{(1)}, \gamma^*, \gamma^{\mathrm{trim}}, u, v)$ converges weakly on the Polish product space $\{0, 1\}^{\mathbb{N}} \times \mathcal{K}$, we apply Skorokhod's representation theorem to obtain (i) an almost-surely convergent realization of $(\mathbf{X}_m^{(1)}, \gamma^*, \gamma^{\mathrm{trim}}, u, v) \to (\mathbf{X}_\infty, \bar{\gamma}, \bar{\gamma}^{\mathrm{trim}}, \bar{u}, \bar{v})$ and (ii) a separate Skorokhod realization of $\mathbf{X}_m^{(2)} \to \mathbf{X}_\infty'$ (with the same limit law $\mu_{\mathbf{X}}$), and then (iii) glue these two representations conditionally along their common limiting Boolean vector $\mathbf{X}_\infty = \mathbf{X}_\infty'$ (exactly as in \cite[Proof of Proposition 4.5]{Ope26b}). Because convergence in the product topology on $\{0, 1\}^{\mathbb{N}}$ is coordinatewise eventual equality, on the resulting single probability-$1$ event $\Omega_{\mathrm{agree}}$ every coordinate of $\mathbf{X}_m^{(1)}$ and $\mathbf{X}_m^{(2)}$ agrees eventually per test, hence for any finite selected list of rational quads there is a common random threshold $m_0$ beyond which all indicators in the list agree, simultaneously with almost-sure convergence of the witness curves and marked endpoints on $\widetilde{\mathcal{T}}_m^{(1)}$.

\emph{Whole-cell buffered trimming, slit-annulus one-sided extremal witnesses, and discrete trimming before the limit.} On $\widetilde{\mathcal{T}}_m^{(1)}$, once the cell mesh on $B_\lambda$ is $< 0.05$, construct the whole-cell topological annulus $\mathcal{A}_m \subseteq A(1.5, 0.75\lambda)$ and its embedded site graph $G_m$ (with boundary cycles $C_{\mathrm{in}, m} \subset A(1.5, 1.6)$ and $C_{\mathrm{out}, m} \subset A(0.69\lambda, 0.75\lambda)$ and uncolored terminal fan vertices $t_{\mathrm{in}}, t_{\mathrm{out}}$) as in Proposition 3.2. By the buffered whole-cell trimming of Proposition 3.2 (equation (3.2)), $V_k(1, \lambda)$ implies $A_k(G_m)$, supplying $k$ vertex-disjoint simple crossings $(\gamma_1, \dots, \gamma_k)$ of $G_m$ in counterclockwise cyclic order $\sigma_{\mathrm{alt}, k}$.
\begin{itemize}
\item \emph{Even $k = 2m'$ ($\sigma_{\mathrm{alt}, 2m'} = (B, W, \dots, B, W)$):} The monochromatic components $\mathcal{K}_1, \dots, \mathcal{K}_{2m'}$ inside $G_m$ are pairwise disjoint. For each $j \in \{1, \dots, 2m'\}$, even if $\mathcal{K}_j$ winds around the annulus $G_m$, pick any opposite-colored crossing $\gamma_{j'}$ (strictly disjoint from $\mathcal{K}_j$), slit $G_m$ along $\gamma_{j'}$ to obtain a topological rectangle $R_j \subset G_m$ containing $\mathcal{K}_j$, and attach the exterior closing edge between $t_{\mathrm{in}}$ and $t_{\mathrm{out}}$ on the clockwise exterior of $R_j$ (\cite[Lemma 2.6 and Lemma 4.3]{Ope26b}). Let $\gamma_j^*$ be the counterclockwise-most simple crossing of $R_j$ inside $\mathcal{K}_j$; because $\mathcal{K}_j$ cannot cross the opposite-colored slit $\gamma_{j'}$, $\gamma_j^*$ has the no-bypass property on its counterclockwise side inside all of $G_m$.
\item \emph{Odd $k = 2m' + 1$ ($\sigma_{\mathrm{alt}, 2m'+1} = (B_1, W_2, \dots, W_{2m'}, B_{2m'+1})$):} The components $\mathcal{K}_2, \dots, \mathcal{K}_{2m'}$ are pairwise disjoint and disjoint from $\gamma_{2m'+1}, \gamma_1$; define $\gamma_j^*$ ($2 \le j \le 2m'$) via the slit-rectangle exterior envelope above. Deleting the flanking white crossing(s) $\gamma_{2m'}^*$ and $\gamma_2^*$ (when $m' = 1$, $\gamma_{2m'}^* = \gamma_2^*$ is a single white crossing whose deletion slits $G_m$ into a topological rectangle bounded by its two banks) leaves a closed topological rectangle $S_{\mathrm{adj}} \subset G_m$ containing the two vertex-disjoint black crossings $\gamma_{2m'+1}$ (clockwise) and $\gamma_1$ (counterclockwise). By analogy with the triangular-lattice pushing argument in \cite[Lemma 2.9, p. 25]{GPS13}, apply the terminal-fan exterior envelope of \cite[Lemma 2.6 and Lemma 4.3]{Ope26b} inside $S_{\mathrm{adj}}$ to define $\gamma_{2m'+1}^*$ as the clockwise-most simple black crossing of $S_{\mathrm{adj}}$ (no black bypass inside $S_{\mathrm{adj}}$ on its clockwise side) and $\gamma_1^*$ as the counterclockwise-most simple black crossing of $S_{\mathrm{adj}}$ (no black bypass inside $S_{\mathrm{adj}}$ on its counterclockwise side). Then $\gamma_{2m'+1}^*$ and $\gamma_1^*$ remain strictly vertex-disjoint.

\end{itemize}
Before taking any limit, we perform \textbf{discrete trimming} on the fixed interior sub-annulus $A(2.1, 0.55\lambda)$: for each $j = 1, \dots, k$, take $\gamma_j^{\mathrm{trim}}$ to be the subarc of $\gamma_j^*$ from its last hit $u_{j, m} \in \partial B_{2.1}$ before its first subsequent hit $v_{j, m} \in \partial B_{0.55\lambda}$. Whenever $V_k(1, \lambda)$ fails on $\widetilde{\mathcal{T}}_m^{(1)}$, send all curves and endpoints to a fixed cemetery symbol $\dagger$.

\emph{Tightness, simplicity, same-color disjointness, and endpoint separation.} Quenched BK and \cite[Lemma 2.1]{Ope26b} make the joint law of $(\gamma_1^*, \dots, \gamma_k^*, \gamma_1^{\mathrm{trim}}, \dots, \gamma_k^{\mathrm{trim}}, u_{1, m}, \dots, v_{k, m})$ tight in the curve and Euclidean product metric (\cite[Lemma 3.3 and Lemma 4.3]{Ope26b}). This justifies the Skorokhod-glued coupling on $\Omega_{\mathrm{agree}}$ where, on $E_{\mathrm{src}} := \{\text{limit} \neq \dagger\}$, the witness curves and marked endpoints converge almost surely to $(\bar{\gamma}_1, \dots, \bar{\gamma}_k, \bar{\gamma}_1^{\mathrm{trim}}, \dots, \bar{\gamma}_k^{\mathrm{trim}}, \bar{u}_1, \dots, \bar{v}_k)$. On $E_{\mathrm{src}}$, three almost-sure properties hold on $\overline{A(1.8, 0.6\lambda)}$:
\begin{enumerate}
\item \emph{Individual simplicity:} Suppose $\bar{\gamma}_j$ revisits a point $z \in \overline{A(1.8, 0.6\lambda)}$ after a nonconstant excursion. Then $\gamma_j^*$ makes at least $4$ traversals of $A(z; \rho, R_0)$ ($R_0 \in \mathbb{Q} \cap (0, 0.05)$, small $\rho \ll R_0$). By the transverse graph-cut Hex argument of \cite[Lemma 4.3, pp. 36--37]{Ope26b} (stopping any candidate own-color bridge upon its first return to the entire extremal path $\gamma_j^*$), two disjoint forbidden radial gaps force $2$ disjoint opposite-colored crossings of $A(z; 2\rho, R_0 / 2)$, giving $6$ vertex-disjoint bulk arms. Covering $\overline{A(1.8, 0.6\lambda)}$ by $O(\rho^{-2})$ disks, exhausting $R_0 \downarrow 0$, and applying \cite[Lemma 2.7]{Ope26b} ($C (\rho / R_0)^{2 + c_0}$) bounds the probability by $O(\rho^{c_0}) \to 0$. Thus every $\bar{\gamma}_j$ (and hence every $\bar{\gamma}_j^{\mathrm{trim}}$) is almost surely simple.

\item \emph{Pairwise disjointness of same-color limits $\bar{\gamma}_i, \bar{\gamma}_j$ ($i \neq j$, $\sigma_i = \sigma_j$):} Suppose $\bar{\gamma}_i$ meets $\bar{\gamma}_j$ at $z \in \overline{A(1.8, 0.6\lambda)}$. When $\gamma_i^*, \gamma_j^*$ are non-adjacent in $\sigma_{\mathrm{alt}, k}$, a short segment inside $B_\rho(z)$ linking $\gamma_i^*$ to $\gamma_j^*$ must hit an intervening opposite-colored arm. Since that opposite-colored arm starts on $C_{\mathrm{in}, m} \subset A(1.5, 1.6)$ and ends on $C_{\mathrm{out}, m} \subset A(0.69\lambda, 0.75\lambda)$ at distance $> R_0$ from $z \in \overline{A(1.8, 0.6\lambda)}$, it crosses $A(z; \rho, R_0)$ twice alongside the $4$ crossings of $\gamma_i^*, \gamma_j^*$, yielding $6$ disjoint bulk arms ($O(\rho^{c_0}) \to 0$ by \cite[Lemma 2.7]{Ope26b}).

For the single adjacent black pair $(\gamma_{2m'+1}^*, \gamma_1^*)$ when $k = 2m' + 1$ is odd, first rule out any contact with either flanking white wall $\gamma_{2m'}^*$ or $\gamma_2^*$ at $z$: via countable grid covers and outer-radius exhaustion, such a contact produces $4$ black plus $2$ white arms across $A(z; \rho, R_0)$, again probability $O(\rho^{c_0}) \to 0$ by \cite[Lemma 2.7]{Ope26b}. Off that null event, $z$ lies at positive distance from both white walls. Pick a rational center $w$ and radius $R_0 \in (0, 0.05)$ from a countable cover so that $z \in B_{\rho/2}(w)$, $D_{R_0}(w) \subset \operatorname{int}(G_m)$ avoids both white walls $\gamma_{2m'}^*$ and $\gamma_2^*$ (giving $D_{R_0}(w) \subset S_{\mathrm{adj}}$ for fine mesh), and both $\gamma_{2m'+1}^*$ and $\gamma_1^*$ enter $B_\rho(w)$.

Connect a point of $\gamma_{2m'+1}^* \cap B_\rho(w)$ to one of $\gamma_1^* \cap B_\rho(w)$ by a short perturbed segment in $B_\rho(w)$ transverse to both curves, and keep the subsegment $\ell$ from its last hit $x_*$ on $\gamma_{2m'+1}^*$ to its first hit $y_*$ on $\gamma_1^*$. Then $\operatorname{int}(\ell) \subset B_\rho(w) \subset S_{\mathrm{adj}}$ avoids both paths and lies on their mutually facing sides in $S_{\mathrm{adj}}$ (exiting $\gamma_{2m'+1}^*$ on its counterclockwise side and entering $\gamma_1^*$ on its clockwise side). Tracing $\gamma_{2m'+1}^*$ from $x_*$ and $\gamma_1^*$ from $y_*$ to their first exits from $D_{R_0}(w)$ in both directions creates two disjoint crosscuts $\alpha_1, \alpha_2$ of $D_{R_0}(w)$ in $S_{\mathrm{adj}}$, splitting $D_{R_0}(w)$ into a middle strip around $\ell$, a region $U_{\mathrm{cw}}$ on the forbidden clockwise side of $\gamma_{2m'+1}^*$, and a disjoint region $U_{\mathrm{ccw}}$ on the forbidden counterclockwise side of $\gamma_1^*$.

Run the transverse graph-cut Hex argument of \cite[Lemma 4.3, pp. 36--37]{Ope26b} in $U_{\mathrm{cw}} \cap A^\circ(w; 2\rho, R_0 / 2)$ and $U_{\mathrm{ccw}} \cap A^\circ(w; 2\rho, R_0 / 2)$. Any black bridge in $U_{\mathrm{cw}}$ lies completely in $D_{R_0}(w) \subset S_{\mathrm{adj}}$; stopping it at its first return to the full extremal path $\gamma_{2m'+1}^*$ after its last exit into $U_{\mathrm{cw}}$ contradicts clockwise-most extremality inside $S_{\mathrm{adj}}$ (with no need to exclude other visits of $\gamma_{2m'+1}^*$ to $D_{R_0}(w)$), and the same holds in $U_{\mathrm{ccw}}$ for $\gamma_1^*$. Hex thus yields $2$ disjoint white crossings of $A^\circ(w; 2\rho, R_0 / 2)$, which combine with the $4$ black crossings of $\alpha_1, \alpha_2$ to give $6$ vertex-disjoint bulk arms across $A(w; 3\rho, R_0 / 3)$. Summing over the countable fixed-center cover at scale $\rho$ and letting $R_0 \downarrow 0$ gives probability $O(\rho^{c_0}) \to 0$ by \cite[Lemma 2.7]{Ope26b}. Consequently $\bar{\gamma}_i \cap \bar{\gamma}_j = \emptyset$ on $\overline{A(1.8, 0.6\lambda)}$ almost surely for all same-color pairs $i \neq j$.

\item \emph{Endpoint separation on $\partial B_{2.1} \cup \partial B_{0.55\lambda}$:} Any meeting of two distinct limiting curves $\bar{\gamma}_i, \bar{\gamma}_j$ (regardless of color) at $z \in \partial B_{2.1} \cup \partial B_{0.55\lambda}$ yields $4$ disjoint bulk arms across $A(z; \rho, R_0)$. Covering this $1$-dimensional boundary with $O(\rho^{-1})$ balls and applying \cite[Lemma 2.7]{Ope26b} ($C (\rho / R_0)^{1 + c_0}$) bounds the probability by $O(\rho^{c_0}) \to 0$. Likewise, \cite[Lemma 2.1]{Ope26b} rules out hits at the $8$ corners almost surely. Hence the $2k$ limiting endpoints $(\bar{u}_j, \bar{v}_j)$ are pairwise distinct, stay away from corners, and preserve strict counterclockwise cyclic order on $\partial B_{2.1}$ and $\partial B_{0.55\lambda}$.

\end{enumerate}
\emph{Extended topological tubes, private end strips, and one middle rational polygonal subquad per arm.} On $E_{\mathrm{src}}$, extend each simple arc $\bar{\gamma}_j^{\mathrm{trim}}$ past $\bar{u}_j \in \partial B_{2.1}$ and $\bar{v}_j \in \partial B_{0.55\lambda}$ by pairwise disjoint straight radial stubs reaching $\Gamma_{\mathrm{in}} := \partial B_{2.05}$ and $\Gamma_{\mathrm{out}} := \partial B_{0.56\lambda}$ just outside $A(2.1, 0.55\lambda)$, forming an extended simple arc $\hat{\gamma}_j$. Pick pairwise disjoint thin open neighborhoods $U_j$ around the inner stub (containing a small ball about $\bar{u}_j$) and $V_j$ around the outer stub (containing a small ball about $\bar{v}_j$) missing all corners and all other arcs $\hat{\gamma}_i$ ($i \neq j$). By the planar Schoenflies theorem (\cite[Lemma 4.4]{Ope26b}), enclose each $\hat{\gamma}_j$ in a thin \textbf{extended topological tube} $\widehat{T}_j$ joining $\Gamma_{\mathrm{in}}$ to $\Gamma_{\mathrm{out}}$ such that: (i) same-color tubes $\widehat{T}_i, \widehat{T}_j$ ($\sigma_i = \sigma_j, i \neq j$) are disjoint; and (ii) inside $U_j$ and $V_j$, $\widehat{T}_j$ carries two short \textbf{private end strips} $S_{j, \mathrm{in}} \subset \widehat{T}_j \cap U_j$ (from $\Gamma_{\mathrm{in}}$ to a transverse cap in $U_j \cap B_{2.3}$, short of $\partial B_{2.5}$) and $S_{j, \mathrm{out}} \subset \widehat{T}_j \cap V_j$ (from a transverse cap in $V_j \setminus B_{0.53\lambda}$, beyond $\partial B_{\lambda / 2}$, to $\Gamma_{\mathrm{out}}$) disjoint from one another and from every other tube $\widehat{T}_i$ ($i \neq j$).

From the countable rational family, choose \textbf{one middle rational polygonal subquad} $Q_j \subset \operatorname{int}(\widehat{T}_j)$ per arm whose target caps lie inside $S_{j, \mathrm{in}}$ and $S_{j, \mathrm{out}}$ (not forced to stay inside the literal trimmed annulus if $\bar{\gamma}_j^{\mathrm{trim}}$ grazes a boundary) and whose lateral sides stay clear of $\bar{\gamma}_j^{\mathrm{trim}}$, so that for large $m$, $\gamma_j^*$ passes strictly beyond both target caps of $Q_j$ in curve order with positive lateral margin. For black arms ($\sigma_j = B$), test the black crossing of $Q_j$. For white arms ($\sigma_j = W$), draw the white site path $\gamma_j^*$ on $\widetilde{\mathcal{T}}_m^{(1)}$ through cell interiors and relative interiors of white--white sides: at fine mesh this compact curve sits at positive distance from the closed black set, and its end and lateral clearances absorb the vanishing displacement, so clipping to $Q_j$ rules out the rotated closed black crossing \textbf{of the same quad $Q_j$}.

On the probability-$1$ event $\Omega_{\mathrm{agree}}$, a single random threshold $m_0$ works for all $k$ rational quads $(Q_1, \dots, Q_k)$: for every $m \ge m_0$, every black quad $Q_j$ ($\sigma_j = B$) is crossed in black on $\widetilde{\mathcal{T}}_m^{(2)}$, while every white quad $Q_j$ ($\sigma_j = W$) lacks a rotated black crossing on $\widetilde{\mathcal{T}}_m^{(2)}$. By closed-set planar separation in $Q_j$ (\cite[Lemma 2.2, p. 6 and Proposition 4.5, pp. 38--39]{Ope26b}), each white $Q_j$ admits a white crossing in the relative open complement of the closed black set. Perturb each target crossing to a $\sigma_j$-colored site path $\tilde{\gamma}_j$ drawn through cell interiors and shared-side relative interiors inside $\widehat{T}_j$ (allowing a small shift of endpoints within $S_{j, \mathrm{in}}$ and $S_{j, \mathrm{out}}$), and extend $\tilde{\gamma}_j$ \textbf{topologically} to $\Gamma_{\mathrm{in}}$ and $\Gamma_{\mathrm{out}}$ by simple uncolored arcs inside $S_{j, \mathrm{in}}$ and $S_{j, \mathrm{out}}$.

After redrawing, the colored arcs $\tilde{\gamma}_j$ are pairwise disjoint everywhere (disjoint tubes $\widehat{T}_j$ separate same-color pairs; distinct colored sites separate opposite-color pairs), while the uncolored extensions sit inside private end strips avoiding all other tubes. Removing any self-intersections inside the end strips produces $k$ pairwise disjoint simple curves joining $\Gamma_{\mathrm{in}}$ to $\Gamma_{\mathrm{out}}$ in strict counterclockwise order $\sigma_{\mathrm{alt}, k}$. Trimming them to $A(2.5, \lambda / 2)$ (which lies strictly away from all uncolored extensions) witnesses $A_k(2.5, \lambda / 2)$ on $\widetilde{\mathcal{T}}_m^{(2)}$. Integrating over the coupling gives (3.8).

\emph{Half-plane transfer (item 2).} Suppose $z_+ + A_k^+(1, \lambda)$ holds on $\widetilde{\mathcal{T}}_m^{(1)}$ (with baseline $\{y = 0.1\}$). Place the buffered graph baseline slightly lower along $\{y = 0.08\}$ (nudged generically if needed to avoid lattice vertices, leaving slack $\approx 0.02$ above the mesh) and set $G_m^+ \approx (z_+ + A^+(1.5, 0.75\lambda)) \cup (A(1.5, 0.75\lambda) \cap \{0.08 \le y \le 0.1\})$. All $k$ alternating components are pairwise disjoint in the topological rectangle $G_m^+$, so each $\gamma_j^*$ comes from the terminal-fan exterior envelope.

The regularity checks from Part 2 carry over directly: interior self-touches and same-color contacts staying at height $\ge \eta_0 > 0$ above $\{y = 0.08\}$ force $6$ bulk arms ($O(\rho^{c_0}) \to 0$ by \cite[Lemma 2.7]{Ope26b}); contacts near $\{y = 0.08\}$ force at least $3$ free half-plane arms ($O(\rho^{-1}) \cdot C (\rho / R_0)^{4/3} = O(\rho^{1/3}) \to 0$ by \cite[Lemma 2.11]{Ope26b}); contacts on the interior cuts $z_+ + (\partial B_{2.1} \cup \partial B_{0.55\lambda}) \cap \{y > 0.08\}$ force $4$ bulk arms away from $\{y = 0.08\}$; and cut-baseline intersections and corners are missed almost surely by fixed-point one-arm estimates (\cite[Lemma 2.1 and Lemma 2.11]{Ope26b}). In Part 3, pick short normal stubs (choosing $\Gamma_{\mathrm{in}}$ close to $\partial B_{2.1}$ once the corner-avoiding endpoints are fixed, or bending horizontal stubs inside the private collars near vertical sides so none dips below $\{y = 0.08\}$), and choose tubes $\widehat{T}_j$ and subquads $Q_j$ of width $< 0.02$ so every tube and end strip remains inside $\{y \ge 0.05\} \subset \mathbb{H} = \{y \ge 0\}$. Because $z_+ + B_{2.3} \subset B_{2.5}$ and $B_{\lambda / 2} \subset z_+ + B_{0.53\lambda}$ ($\lambda \ge 16$), Part 3 followed by trimming to $A^+(2.5, \lambda / 2)$ gives (3.9), and translating by $-z_+$ yields the symmetric inequality.
\end{proof}

\subsection{Quenched All-Black Menger Gluing, Non-Circular Half-Plane Exponents, and Proof of Theorem 1.1}

To treat all half-plane arm events, both on $\mathbb{T}$ and on Poisson--Voronoi tilings, quenched and annealed, with zero annealed Harris--FKG assumption for $k \ge 2$ (adding a black nucleus can merge two disjoint black cells into one, so $A_{B^k}^+$ is quenched black-increasing in $\omega$ for fixed $\eta$, not annealed black-increasing in $\eta^+$) and without invoking half-plane quasi-multiplicativity from \cite[Remark 7.11]{Van19}, \cite[Proposition 3.16]{Van25}, or \cite[Section 4.6]{Nol08}, we first record a self-contained quenched vertex-Menger gluing inequality for all-black half-plane crossings.

\begin{lemma}[{Quenched all-black vertex-Menger gluing for half-plane crossings}]
Fix $k \ge 1$ and overlapping radii $0 < a_0 < a_1 < b_0 < a_2 < b_1 < \dots < a_{M-1} < b_{M-2} < b_{M-1}$ ($M \ge 2$). Let $E_m := A_{B^k}^+(a_m, b_m)$ ($0 \le m \le M - 1$) be the event of $k$ cell-disjoint black crossings of $A^+(a_m, b_m)$, and let $C_m$ ($0 \le m \le M - 2$) be the event of $k$ cell-disjoint black semicircuits in the overlap $O_m := A^+(a_{m+1}, b_m)$ joining $[-b_m, -a_{m+1}] \times \{0\}$ to $[a_{m+1}, b_m] \times \{0\}$. Assume $\eta$ is in general position: no Voronoi vertex lies on $\{y = 0\}$ or on any cut $\partial B_{a_m} \cap \mathbb{H}, \partial B_{b_m} \cap \mathbb{H}$, no Voronoi edge is horizontal or vertical, and no Voronoi edge hits a corner of any cut or its intersection with $\{y = 0\}$ (a probability-$1$ event for any fixed radii, and jointly for all rational or dyadic radii). Under the matching transversality condition on $\mathbb{T}$ (positioned with a horizontal row of hexagon centers on $\{y = 0\}$),
\begin{equation}
  \bigcap_{m=0}^{M-1} E_m \;\cap\; \bigcap_{m=0}^{M-2} C_m \;\subseteq\; A_{B^k}^+(a_0, b_{M-1}).
\end{equation}
Because every $E_m$ and $C_m$ is increasing in the site colors for fixed geometry, quenched Harris--FKG under $\mathbb{P}^\eta$ and Harris--FKG under $\mathbb{P}_{\mathbb{T}, 1/2}$ give
\begin{equation}
\begin{gathered}
  \mathbb{P}^\eta\big[A_{B^k}^+(a_0, b_{M-1})\big] \ge \prod_{m=0}^{M-1} \mathbb{P}^\eta[E_m] \prod_{m=0}^{M-2} \mathbb{P}^\eta[C_m], \\
  \mathbb{P}_{\mathbb{T}, 1/2}\big[A_{B^k}^{+, \mathbb{T}}(a_0, b_{M-1})\big] \ge \prod_{m=0}^{M-1} \mathbb{P}_{\mathbb{T}, 1/2}[E_m^{\mathbb{T}}] \prod_{m=0}^{M-2} \mathbb{P}_{\mathbb{T}, 1/2}[C_m^{\mathbb{T}}].
\end{gathered}
\end{equation}

\end{lemma}

\begin{proof}
Suppose $\bigcap_{m=0}^{M-1} E_m \cap \bigcap_{m=0}^{M-2} C_m$ occurs. Form the finite adjacency graph $\mathcal{G}_+$ on all black sites $x$ whose clipped cell $C^+(x) := C(x) \cap B_{b_{M-1}}^+$ is nonempty (on $\mathbb{T}$, all black clipped hexagons $H^+(v) := H(v) \cap B_{b_{M-1}}^+$), joining two distinct sites when their clipped cells share a nontrivial line segment inside $B_{b_{M-1}}^+$. Convexity of $B_{b_{M-1}}^+$ keeps every clipped cell convex and connected, so no cell splits.

Write $S_{\mathrm{in}}$ for the vertices of $\mathcal{G}_+$ hitting $B_{a_0}^+$ and $S_{\mathrm{out}}$ for those hitting $\partial B_{b_{M-1}} \cap \mathbb{H}$, and take any set $Z \subset V(\mathcal{G}_+)$ of size at most $k - 1$ (allowed to meet $S_{\mathrm{in}} \cup S_{\mathrm{out}}$). Because each $E_m$ supplies $k$ cell-disjoint black crossings of $A^+(a_m, b_m)$ and each $C_m$ supplies $k$ cell-disjoint black semicircuits of $O_m$, at least one crossing $\pi_m$ and at least one semicircuit $\sigma_m$ miss $Z$ completely. Planarity in the closed topological rectangle $O_m$ forces $\sigma_m$ to separate $\partial B_{a_{m+1}} \cap \mathbb{H}$ from $\partial B_{b_m} \cap \mathbb{H}$, so $\sigma_m$ intersects both $\pi_m$ and $\pi_{m+1}$ in $O_m$.

Since every interior vertex of the Voronoi tessellation (or $\mathbb{T}$) has degree $3$ and no cell vertex lies on $\{y = 0\}$ or on $\partial B_{b_{M-1}} \cap \mathbb{H}$, two clipped cells sharing a point of $B_{b_{M-1}}^+$ either coincide or share a boundary segment there, making them adjacent in $\mathcal{G}_+ \setminus Z$. Joining the resulting site paths yields a path in $\mathcal{G}_+ \setminus Z$ from $S_{\mathrm{in}} \setminus Z$ to $S_{\mathrm{out}} \setminus Z$. Vertex Menger's theorem (with unit vertex capacities including endpoints) then gives $k$ pairwise vertex-disjoint site paths in $\mathcal{G}_+$ from $S_{\mathrm{in}}$ to $S_{\mathrm{out}}$. Drawing them continuously through cell interiors and relative interiors of shared sides and trimming to $A^+(a_0, b_{M-1})$ proves (3.10); quenched Harris--FKG yields (3.11).
\end{proof}

We now complete the proof of Theorem 1.1(a)--(d) in five strictly sequential steps with zero forward dependencies.

\begin{proof}[Proof of Theorem 1.1(a)--(d)]
Write $\alpha_1 := 5/48$, $\alpha_k := (k^2 - 1)/12$ ($k \ge 2$), and $\tilde{\alpha}_k := k(k + 1)/6$ ($k \ge 1$). For any real $0 < r \le R$, write $\alpha_k^{\mathbb{T}}(r, R) := \mathbb{P}_{\mathbb{T}, 1/2}[A_k^{\mathbb{T}}(r, R)]$ and $\alpha_{\sigma^+}^{+,\mathbb{T}}(r, R) := \mathbb{P}_{\mathbb{T}, 1/2}[A_{\sigma^+}^{+,\mathbb{T}}(r, R)]$.

\emph{Two-way buffered fixed-scale comparisons between Voronoi and $\mathbb{T}$.}
\begin{itemize}
\item \emph{Bulk ($k \ge 1$, ratio loss $5$):} Fix any real $\lambda \ge 16$. Extracting deterministic good Voronoi subsequences via \cite[Lemma 2.5]{Ope26b} (including countable enlarged annuli before extraction) and applying Lemma 3.3 ($k = 1$, where $V_1 = A_1$) and Proposition 3.4(1) ($k \ge 2$, equation (3.8)) together with Fatou's lemma and $A_k \subseteq V_k$ yields
\begin{equation}
\begin{gathered}
  \limsup_{r \to \infty} v_k(r, \lambda r) \le \liminf_{t \to \infty} \alpha_k^{\mathbb{T}}(2.5 t, (\lambda / 2) t), \\
  \limsup_{t \to \infty} \alpha_k^{\mathbb{T}}(t, \lambda t) \le \liminf_{r \to \infty} \alpha_k^{\mathrm{an}}(2.5 r, (\lambda / 2) r) \le \liminf_{r \to \infty} v_k(2.5 r, (\lambda / 2) r).
\end{gathered}
\end{equation}
\item \emph{Half-plane (arbitrary words $\sigma^+, \tilde{\sigma}^+ \in \{B, W\}^k$, $k \ge 1$, exact ratio loss $80$):} Fix any real $\lambda \ge 640$ (so $\lambda / 4 \ge 160 \ge 16$ and $5 \le (\lambda / 4) / 16$) and any two half-plane words $\sigma^+, \tilde{\sigma}^+ \in \{B, W\}^k$. We combine three buffered steps while applying translation invariance \textbf{strictly on the Poisson side} (never shifting $\mathbb{T}$):
\end{itemize}
\begin{enumerate}
\item On any deterministic good sequence (once mesh $< 0.05$ on $B_\lambda$), Lemma 3.1 (equation (3.1)) switches the source word from $\sigma^+$ at $(1, \lambda)$ to $\sigma_{\mathrm{alt}, k}^+$ at $(2, \lambda / 2)$ (valid on both Voronoi and $\mathbb{T}$).
\item Rescaling Proposition 3.4(2) (equation (3.9)) by factor $2$ (aspect ratio $\lambda / 4 \ge 16$, vertical displacement $2 z_+ = (0, 0.2)$) transfers $A_k^+$ at $(2, \lambda / 2)$ to $A_k^+$ at $(5, \lambda / 4)$. Specifically: for Poisson $\to \mathbb{T}$, note that $A_{\sigma^+}^+(1, \lambda)$ in $\eta_{1/r}$ coincides with $2 z_+ + A_{\sigma^+}^+(1, \lambda)$ in the translated Poisson configuration $\xi_r^+ := \eta_{1/r} + 2 z_+$ (same law as $\eta_{1/r}$ by stationarity); for $\mathbb{T} \to$ Poisson, note that $A_k^+(5, \lambda / 4)$ in $\eta_{1/r}$ coincides with $(-2 z_+) + A_k^+(5, \lambda / 4)$ in the translated Poisson configuration $\xi_r^- := \eta_{1/r} - 2 z_+$ (same law as $\eta_{1/r}$ by stationarity). In both directions we include the countable enlarged annuli and translated tests in \cite[Lemma 2.5]{Ope26b} before extracting a deterministic good subsequence.
\item On the target sequence (once mesh $< 0.05$ on $B_\lambda$), Lemma 3.1 (equation (3.1)) at $(5, \lambda / 4)$ switches $\sigma_{\mathrm{alt}, k}^+$ at $(5, \lambda / 4)$ to $\tilde{\sigma}^+$ at $(10, \lambda / 8)$ (total ratio loss $\lambda / (\frac{\lambda / 8}{10}) = 80$).
\end{enumerate}
Applying reverse Fatou and Fatou along the extracted good subsequences yields, for every real $\lambda \ge 640$ and all $\sigma^+, \tilde{\sigma}^+ \in \{B, W\}^k$,
\begin{equation}
\begin{gathered}
  \limsup_{r \to \infty} \alpha_{\sigma^+}^{+,\mathrm{an}}(r, \lambda r) \le \liminf_{t \to \infty} \alpha_{\tilde{\sigma}^+}^{+,\mathbb{T}}(10 t, (\lambda / 8) t), \\
  \limsup_{t \to \infty} \alpha_{\sigma^+}^{+,\mathbb{T}}(t, \lambda t) \le \liminf_{r \to \infty} \alpha_{\tilde{\sigma}^+}^{+,\mathrm{an}}(10 r, (\lambda / 8) r).
\end{gathered}
\end{equation}

\emph{Triangular-lattice shell bounds.} We claim that for each $A^{\mathbb{T}} \in \{A_1^{\mathbb{T}}, A_k^{\mathbb{T}}, A_{B^k}^{+,\mathbb{T}}\}$ with exponent $\zeta \in \{\alpha_1, \alpha_k, \tilde{\alpha}_k\}$, there exists $C_{\mathbb{T}} = C_{\mathbb{T}}(k) \in [1, \infty)$ such that for all real $\mu \ge 1$,
\begin{equation}
\begin{gathered}
  C_{\mathbb{T}}^{-1} \mu^{-\zeta} \le \limsup_{t \to \infty} \alpha^{\mathbb{T}}(t, \mu t) \\
  \text{and} \qquad \liminf_{t \to \infty} \alpha^{\mathbb{T}}(t, \mu t) \le C_{\mathbb{T}} \mu^{-\zeta}.
\end{gathered}
\end{equation}
Because fixed-scale RSW on $\mathbb{T}$ bounds $\alpha^{\mathbb{T}}(t, \mu t)$ uniformly away from $0$ for $1 \le \mu < 32$, it suffices to prove (3.14) for every real $\mu \ge 32$.
\begin{itemize}
\item \emph{Bulk $A_1^{\mathbb{T}}$ and $A_k^{\mathbb{T}}$ ($k \ge 2$):} Write $\mathbb{T} = \mathbb{Z} e_1 + \mathbb{Z} e_2$ with $e_1 = (1, 0), e_2 = (1/2, \sqrt{3}/2)$, and set $S_u := \{a e_1 + b e_2 : |a|, |b| \le u\}$ for the oblique rhombus of \cite[Proposition 16]{Nol08}. Solving $(x, y) = a e_1 + b e_2$ gives $b = \frac{2}{\sqrt{3}} y$ and $a = x - \frac{1}{\sqrt{3}} y$, so $B_{u / 3} \subset S_u \subset B_{2 u}$ for all $u > 0$. For large $r$ and $R / r \ge 32$, we therefore have $S_{\lfloor r/4 \rfloor} \subset B_r \subset S_{\lceil 4r \rceil}$ and $S_{\lfloor R/4 \rfloor} \subset B_R \subset S_{\lceil 4R \rceil}$ with at least one spare mesh layer at every boundary (stripping the free endpoint colors of \cite[Proposition 16]{Nol08}). Thus $\alpha^{\mathbb{T}}(r, R)$ sits between the rhombus probabilities at $(\lfloor r/4 \rfloor, \lceil 4R \rceil)$ and $(\lceil 4r \rceil, \lfloor R/4 \rfloor)$. Iterating \cite[Proposition 16]{Nol08} along $n_i := \lfloor r_0 \mu^i \rfloor$, the Ces\`aro mean $\frac{1}{m}\sum_{i=0}^{m-1} (-\log b(n_i, n_{i+1}))$ stays within $\log C$ of $-\frac{1}{m}\log b(r_0, n_m)$, which converges to $\zeta \log \mu$ by \cite[Theorem 1.1]{LSW02} ($k = 1$) and \cite[Theorem 4]{SW01} / \cite[Theorem 20]{Nol08} ($k \ge 2$); absorbing the fixed factor-$16$ rounding into $C_{\mathbb{T}}(k)$ yields (3.14).
\item \emph{Half-plane $A_{B^k}^{+,\mathbb{T}}$ ($k \ge 1$):} Choose a fixed starting radius $r_0 = r_0(k)$ so large that $r_0 / 4$ exceeds both $16$ and the $k$-dependent threshold of \cite[Theorem 3, p. 4]{SW01} and every track layout below has ample room for $k$ pairwise disjoint hexagon tracks (for each fixed $\mu \ge 32$, choosing $r_0$ outside the countable set of tangencies at all cuts used in the iteration). Let $G_k^{\mathrm{SW}}(r, R)$ denote the half-plane $k$-arm event $G_k(r, R)$ of \cite[Section 3, p. 4]{SW01} on the semicircular hexagon annulus $A^{\circ, +}(r, R) = \{z : r < |z| < R, \operatorname{Im}(z) > 0\}$. To convert $G_k^{\mathrm{SW}}(r, R)$ to half-squares (noting that $D_u^+ \subset B_u^+$ touches at axial points, so the factor-$2$ changes supply strict spare mesh width everywhere), for every fixed $a \in \{r_0 / 2, r_0\}$ and all large $R$ we have the buffered inclusions
\[
  G_k^{\mathrm{SW}}(a / 2, 2 R) \;\subseteq\; A_{B^k}^{+,\mathbb{T}}(a, R) \;\subseteq\; G_k^{\mathrm{SW}}(2 a, R / 2),
\]
\end{itemize}
where both extremes have exponent $\tilde{\alpha}_k = k(k + 1) / 6$ by \cite[Theorem 3]{SW01}, yielding $\lim_{R \to \infty} \frac{-\log \alpha_{B^k}^{+,\mathbb{T}}(a, R)}{\log R} = \tilde{\alpha}_k$ for $a \in \{r_0 / 2, r_0\}$. Now fix any $\mu \ge 32$:
\begin{itemize}
\item For the $\limsup$ lower bound in (3.14), telescope from $r_0$ across $m$ steps of long ratio $4\mu$ using the strictly disjoint independent shorter cores $A^+(2 r_0 (4\mu)^s, 2\mu r_0 (4\mu)^s)$ ($0 \le s < m$, each of ratio $\mu$; consecutive cores are separated by a gap of width $\frac{3}{2} r_0 (4\mu)^{s+1} \ge 24$, so no hexagon meets two cores). Independence gives $\alpha_{B^k}^{+,\mathbb{T}}(r_0, r_0 (4\mu)^m) \le \prod_{s=0}^{m-1} \alpha_{B^k}^{+,\mathbb{T}}(2 r_0 (4\mu)^s, 2\mu r_0 (4\mu)^s)$; taking $-\frac{1}{m} \log$ and letting $m \to \infty$ gives $\limsup_{t \to \infty} \alpha_{B^k}^{+,\mathbb{T}}(t, \mu t) \ge (4\mu)^{-\tilde{\alpha}_k}$.
\item For the $\liminf$ upper bound in (3.14), telescope from $r_0 / 2$ across $m$ steps of long ratio $\mu / 4 \ge 8$ using the overlapping longer shells $A^+(a_s, b_s)$ with $a_s := \frac{1}{2} r_0 (\mu / 4)^s$ and $b_s := \frac{\mu}{2} r_0 (\mu / 4)^s = 2 r_0 (\mu / 4)^{s+1}$ ($0 \le s < m$, each of ratio $\mu$, satisfying $a_0 < a_1 < b_0 < a_2 < \dots < b_{m-1}$ since $\mu / 4 \ge 8$, with aspect-ratio-$4$ overlaps $O_s = A^+(a_{s+1}, b_s)$ having $\mathbb{P}_{\mathbb{T}, 1/2}[C_s^{\mathbb{T}}] \ge c_{\mathbb{T}, k} > 0$ independently of $\mu$ via $k$ disjoint RSW semicircuit tracks). Applying Lemma 3.5 (equation (3.11) on $\mathbb{T}$) gives $\alpha_{B^k}^{+,\mathbb{T}}(r_0 / 2, 2 r_0 (\mu / 4)^m) \ge c_{\mathbb{T}, k}^{m-1} \prod_{s=0}^{m-1} \alpha_{B^k}^{+,\mathbb{T}}(a_s, \mu a_s)$; taking $-\frac{1}{m} \log$ and letting $m \to \infty$ gives $\liminf_{t \to \infty} \alpha_{B^k}^{+,\mathbb{T}}(t, \mu t) \le c_{\mathbb{T}, k}^{-1} (4 / \mu)^{\tilde{\alpha}_k}$. This proves (3.14).

\end{itemize}
\emph{Proof of Theorem 1.1(a)--(b) (Bulk annealed exponents).} Substituting (3.14) into (3.12) gives, for every $k \ge 1$ and every real $\lambda \ge 16$,
\begin{equation}
\begin{gathered}
  \limsup_{r \to \infty} v_k(r, \lambda r) \le C_{\mathbb{T}} (\lambda / 5)^{-\alpha_k} \\
  \text{and} \qquad \liminf_{r \to \infty} v_k(2.5 r, (\lambda / 2) r) \ge C_{\mathbb{T}}^{-1} \lambda^{-\alpha_k}.
\end{gathered}
\end{equation}
Applying annealed quasi-multiplicativity of $v_k$ (\cite[Proposition 1.6]{Van19}) iteratively across shells of ratio $\lambda$ (for the upper bound) and $\lambda / 5$ (for the lower bound) when $r \ge r_*(\lambda, \varepsilon)$, and absorbing $1 \le r < r_*$ through $v_k(r, R) \asymp v_k(r, r_*) v_k(r_*, R)$, proves $v_k(r, R) = (r / R)^{\alpha_k + o(1)}$ uniformly as $R / r \to \infty$ with $1 \le r \le R$. Since $A_1 = V_1$, this settles Theorem 1.1(a). For $k \ge 2$ and any polychromatic $\sigma \in \{B, W\}^k$ (including strict $A_k$), set $r_1(k) := 4 r_0'(k)$ with $r_0'(k)$ from Proposition 3.2(3). Applying both directions of (3.5) for $r \ge r_1(k)$ and $R \ge 32 r$ (evaluating the second bound at $(r / 4, 2 R)$) and letting $R / r \to \infty$ followed by $p \to \infty$ yields Theorem 1.1(b), with $r_1(k) = 1$ for canonical $V_k$.

\emph{Proof of Theorem 1.1(c) and half-plane Theorem 1.1(d) (Non-circular 4-step half-plane proof).} Fix $k \ge 1$ and write $\tilde{\alpha}_k := k(k + 1) / 6$.

\begin{itemize}
\item \emph{(4a) Direct annealed upper bound for every word $\sigma^+ \in \{B, W\}^k$ and Markov a.s. quenched upper bound:} Fix any $\sigma^+ \in \{B, W\}^k$ and any real $\lambda \ge 2560$. Applying the first inequality of (3.13) at ratio $\lambda / 4 \ge 640$ (with target $\tilde{\sigma}^+ = B^k$) and (3.14) at ratio $\mu = \lambda / 320 \ge 8$ gives $\limsup_{t \to \infty} \alpha_{\sigma^+}^{+,\mathrm{an}}(t, (\lambda / 4) t) \le \liminf_{u \to \infty} \alpha_{B^k}^{+,\mathbb{T}}(10 u, (\lambda / 32) u) \le C_{\mathbb{T}} (\lambda / 320)^{-\tilde{\alpha}_k}$. Split $A^+(r, R)$ into $m := \lfloor \log(R / r) / \log \lambda \rfloor$ shortened shells $A^+(2 r \lambda^s, \frac{1}{2} r \lambda^{s+1})$ ($0 \le s < m$, each of ratio $\lambda / 4$) inside pairwise disjoint square screening annuli $W_s := A(\frac{3}{2} r \lambda^s, \frac{2}{3} r \lambda^{s+1})$, with square boundary screens
\[
  S_s := \mathrm{Dense}\big(A(1.6 r \lambda^s, 1.9 r \lambda^s);\; 0.01 r \lambda^s\big) \cap \mathrm{Dense}\big(A(0.52 r \lambda^{s+1}, 0.62 r \lambda^{s+1});\; 0.01 r \lambda^{s+1}\big).
\]
\end{itemize}
By Lemma 2.1(a)--(b), the events $E_s^{\mathrm{loc}} := (S_s \cap A_{\sigma^+}^+(2 r \lambda^s, \frac{1}{2} r \lambda^{s+1})) \cup S_s^c$ ($0 \le s < m$) are strictly mutually independent, satisfy $A_{\sigma^+}^+(r, R) \subseteq \bigcap_{s=0}^{m-1} E_s^{\mathrm{loc}}$, and for all $r \ge r_*(\lambda)$ satisfy $\mathbb{P}[E_s^{\mathrm{loc}}] \le \alpha_{\sigma^+}^{+,\mathrm{an}}(2 r \lambda^s, \frac{1}{2} r \lambda^{s+1}) + C e^{-c (r \lambda^s)^2} \le 2 C_{\mathbb{T}} (\lambda / 320)^{-\tilde{\alpha}_k}$. Multiplying over $0 \le s < m$, using monotonicity $A_{\sigma^+}^+(r, R) \subseteq A_{\sigma^+}^+(r_*(\lambda), R)$ for $1 \le r < r_*(\lambda)$, and sending $R / r \to \infty$ then $\lambda \to \infty$ yields
\begin{equation}
  \alpha_{\sigma^+}^{+,\mathrm{an}}(r, R) \le \left(\frac{r}{R}\right)^{\tilde{\alpha}_k - o(1)} \qquad \text{uniformly as } R / r \to \infty \text{ with } 1 \le r \le R.
\end{equation}
For any integer $r \ge 1$ and rational $\varepsilon > 0$, Markov's inequality on (3.16) gives $\mathbb{P}(\mathbb{P}^\eta[A_{\sigma^+}^+(r, 2^n)] \ge 2^{-(\tilde{\alpha}_k - \varepsilon) n}) \le 2^{-\varepsilon n + o(n)}$ (summable in $n$); Borel--Cantelli, monotonicity in $R$ on $[2^n, 2^{n+1})$, and intersection over rational $\varepsilon \downarrow 0$ and integer $r \ge 1$ yield $\liminf_{R \to \infty} \frac{-\log \mathbb{P}^\eta[A_{\sigma^+}^+(r, R)]}{\log R} \ge \tilde{\alpha}_k$ for all $r \ge 1$, almost surely.

\begin{itemize}
\item \emph{(4b) Quenched almost-sure lower bound for $A_{B^k}^+$ and all $\sigma^+ \in \{B, W\}^k$:} Recall \cite[Definition 2.10]{Van19}, where $\mathrm{Dense}_{\delta_0}(D)$ asserts that every $u \in D$ lies within distance $\delta_0 \operatorname{diam}(D)$ of $\eta \cap D$. Fix $\delta_0 = \delta_0(k) \in (0, 3 \cdot 10^{-4})$ small enough that on the good-environment event $\mathrm{GP}_{\delta_0}^2(r_0) = \bigcap_{n \ge 0} (\mathrm{Dense}_{\delta_0}(A_n) \cap \widetilde{\mathrm{QBC}}_{\delta_0}^2(A_n))$ with $A_n := A(5^{n-2} r_0, 5^{n+2} r_0)$ (\cite[eq. (3.6)]{Van25}, failure probability $\le C' r_0^{-2}$, giving an almost surely finite $r_0(\eta, k) = 2^{j_0(\eta)} \ge 1$ by Borel--Cantelli along $r_0 = 2^j$), for every $u \in [5^n r_0, 5^{n+1} r_0)$ we have $2 \delta_0 \operatorname{diam}(A_n) \le 4\sqrt{2} \cdot 25 \delta_0 \cdot 5^n r_0 < 0.05 u$ (so every Voronoi cell intersecting $\partial B_{1.5 u}$ or $\partial B_{0.75 u}$ has diameter $< 0.05 u$), and moreover by \cite[Remark 3.15]{Van25} every rectangle in a fixed finite list of $k$ pairwise separated overlapping rectangle-chain tracks inside any aspect-ratio-$4$ overlap $O(u) := A^+(\frac{1}{2} u, 2 u)$ ($u \ge 2 r_0(\eta, k)$) joining $[-2u, -\frac{1}{2} u] \times \{0\}$ to $[\frac{1}{2} u, 2u] \times \{0\}$ has quenched crossing probability bounded below by a positive constant depending only on $(k, \delta_0)$. Quenched Harris--FKG along these $k$ separated tracks gives a deterministic $\lambda$-independent bound $\mathbb{P}^\eta[C(u)] \ge c_{\mathrm{ov}}(k, \delta_0) > 0$ for all $u \ge 2 r_0(\eta, k)$ on $\mathrm{GP}_{\delta_0}^2(r_0(\eta, k))$.

\end{itemize}
Now fix $\lambda \ge 64$, set $\delta_\lambda := \min(\delta_0, 1 / (100 \lambda k))$, and set
\[
  p_{\mathbb{T}}^+(\lambda) := \limsup_{t \to \infty} \alpha_{B^k}^{+,\mathbb{T}}(t, 320 \lambda t) \ge C_{\mathbb{T}}^{-1} (320 \lambda)^{-\tilde{\alpha}_k} > 0
\]
(by (3.14)). We claim that for every $\delta > 0$,
\begin{equation}
  \lim_{s \to \infty} \mathbb{P}\Big(\mathbb{P}^\eta\big[A_{B^k}^+(s / 2, 2 \lambda s)\big] < p_{\mathbb{T}}^+(\lambda) - \delta\Big) = 0.
\end{equation}
Suppose for contradiction that (3.17) fails along some $s_j \to \infty$ with probability $\ge \varepsilon_0 > 0$. Rescaling by $s_j / 20$ maps $A_{B^k}^+(s_j / 2, 2 \lambda s_j)$ to $A_{B^k}^+(10, 40\lambda)$ in $\eta_{20 / s_j}$, which equals $(-2 z_+) + A_{B^k}^+(10, 40\lambda)$ in the shifted process $\xi_j^- := \eta_{20 / s_j} - 2 z_+$ (having the same law by stationarity). Extract a deterministic good subsequence of $\mathcal{D}(\xi_j^-)$ via \cite[Lemma 2.5]{Ope26b} and run the deterministic $80$-ratio transfer chain from $\mathbb{T}$ at $(1, 320\lambda)$ (along a sequence realizing $p_{\mathbb{T}}^+(\lambda)$) to Voronoi at $(10, 40\lambda)$. That yields $\liminf_{i \to \infty} \mathbb{P}^{\mathcal{D}(\eta_{20 / s_{j_i}})}[A_{B^k}^+(10, 40\lambda)] \ge p_{\mathbb{T}}^+(\lambda)$ almost surely, forcing $\mathbb{P}(\mathbb{P}^\eta[A_{B^k}^+(s_{j_i} / 2, 2\lambda s_{j_i})] < p_{\mathbb{T}}^+(\lambda) - \delta) \to 0$ and contradicting $\ge \varepsilon_0 > 0$. Thus (3.17) holds.

For $m \ge 1$, write $s_m := \lambda^m$, $E_m := A_{B^k}^+(\frac{1}{2} s_m, 2 \lambda s_m)$, $O_m := A^+(\frac{1}{2} \lambda s_m, 2 \lambda s_m)$, and $W_m^{\mathrm{ov}} := A(\frac{1}{4} s_m, 4 \lambda s_m)$. Set $\mathcal{S}_m^{\mathrm{ov}} := \mathrm{Dense}(W_m^{\mathrm{ov}};\, \delta_\lambda s_m / 4)$ and $\mathcal{Q}_m^{\mathrm{ov}} := \mathcal{S}_m^{\mathrm{ov}} \cap \mathrm{QBC}_{\delta_\lambda}^2(A(0.35 s_m, 3 \lambda s_m))$, where $\mathrm{QBC}_{\delta_\lambda}^2$ is written in terms of its finite generating grid tests (\cite[Definition 3.13, pp. 12--13]{Van25}). Since each grid square intersecting $W_m^{\mathrm{ov}}$ has diagonal $< 0.001 s_m$, all tested squares stay inside $\widehat{W}_m^{\mathrm{ov}} := A(0.24 s_m, 4.01 \lambda s_m)$; on $\mathcal{S}_m^{\mathrm{ov}}$, Lemma 2.1(b) insulates both $\mathrm{QBC}_{\delta_\lambda}^2(A(0.35 s_m, 3 \lambda s_m))$ and $\mathbb{P}^\eta[E_m]$ from $\mathbb{R}^2 \setminus \widehat{W}_m^{\mathrm{ov}}$.

Consequently, $\mathcal{Q}_m^{\mathrm{ov}}$ and the truncated variable $Z_m^{\mathrm{ov}}$ below are $\sigma(\eta \cap \widehat{W}_m^{\mathrm{ov}})$-measurable, with $\mathbb{P}[(\mathcal{Q}_m^{\mathrm{ov}})^c] \le C(k, \lambda) \lambda^{-2m}$ summable in $m$ (absorbing the finitely many small $m$ where $\operatorname{diam}(A(0.35 s_m, 3\lambda s_m)) < \delta_\lambda^{-2} / 100$ into $C(k, \lambda)$). On $\mathcal{Q}_m^{\mathrm{ov}}$, routing $k$ separated vertical strips inside $[-0.3 s_m, 0.3 s_m] \times [0.35 s_m, 2.5 \lambda s_m]$ spaced by $\ge 0.1 s_m / k$ (strictly above the screened cell diameter) guarantees $\mathbb{P}^\eta[E_m] \ge q_{\min}(k, \lambda) > 0$. Define $Z_m^{\mathrm{ov}}$ piecewise to avoid $0 \cdot \log 0$:
\begin{equation}
  Z_m^{\mathrm{ov}} := \begin{cases} \log \min\bigl(\mathbb{P}^\eta[E_m],\; p_{\mathbb{T}}^+(\lambda)\bigr) & \text{on } \mathcal{Q}_m^{\mathrm{ov}}, \\ \log \min\bigl(q_{\min}(k, \lambda),\; p_{\mathbb{T}}^+(\lambda)\bigr) & \text{on } (\mathcal{Q}_m^{\mathrm{ov}})^c. \end{cases}
\end{equation}
For $\lambda \ge 64$, $4.01 \lambda < 0.24 \lambda^2$, so the enlarged even supports $\{\widehat{W}_{2\ell}^{\mathrm{ov}}\}_{\ell \ge 1}$ are strictly pairwise disjoint and the enlarged odd supports $\{\widehat{W}_{2\ell+1}^{\mathrm{ov}}\}_{\ell \ge 1}$ are likewise strictly pairwise disjoint. Since $Z_m^{\mathrm{ov}} \xrightarrow{\mathbb{P}} \log p_{\mathbb{T}}^+(\lambda)$ by (3.17), applying Kolmogorov's strong law of large numbers separately to $(Z_{2\ell}^{\mathrm{ov}})_{\ell \ge 1}$ and $(Z_{2\ell+1}^{\mathrm{ov}})_{\ell \ge 1}$ yields $\lim_{M \to \infty} \frac{1}{M} \sum_{m=1}^M Z_m^{\mathrm{ov}} = \log p_{\mathbb{T}}^+(\lambda)$ almost surely. By Borel--Cantelli, $\mathcal{Q}_m^{\mathrm{ov}}$ holds for all $m \ge m_1(\eta, \lambda)$ almost surely. On $\mathrm{GP}_{\delta_0}^2(r_0(\eta, k))$, for any integer $r \ge r_0(\eta, k)$, choose $m_* \ge m_1(\eta, \lambda)$ large enough that $\frac{1}{2} \lambda^{m_*} > r$ and $\frac{1}{2} \lambda^{m_*} \ge 2 r_0(\eta, k)$ (providing join slack); drawing $k$ separated radial tracks across $A^+(r, 2 \lambda^{m_*})$ at gaps proportional to the local scale (for $\delta_0$ small depending on $k$) and forcing all finitely many Voronoi cells they meet black yields a positive quenched probability $\mathbb{P}^\eta[A_{B^k}^+(r, 2\lambda^{m_*})] > 0$ independent of $M$, and applying Lemma 3.5 (equation (3.11), quenched Harris--FKG) across $m_* \le m \le M$ yields
\begin{equation}
\begin{aligned}
  \limsup_{M \to \infty} \frac{-\log \mathbb{P}^\eta\big[A_{B^k}^+(r, 2\lambda^{M+1})\big]}{(M + 1)\log \lambda}
  &\le \frac{-\log p_{\mathbb{T}}^+(\lambda) - \log c_{\mathrm{ov}}(k, \delta_0)}{\log \lambda} \\
  &\le \tilde{\alpha}_k + \frac{\log\bigl(320^{\tilde{\alpha}_k} C_{\mathbb{T}} / c_{\mathrm{ov}}(k, \delta_0)\bigr)}{\log \lambda} \qquad \text{a.s.}
\end{aligned}
\end{equation}
Intersecting over $\lambda = 2^q$ ($q \ge 6$) and integer $r \ge r_0(\eta, k)$, using monotonicity in $r$ and $R$, and combining with (4a) proves $\lim_{R \to \infty} \frac{-\log \mathbb{P}^\eta[A_{B^k}^+(r, R)]}{\log R} = \tilde{\alpha}_k$ almost surely for all $r \ge r_0(\eta, k)$. On $\mathrm{GP}_{\delta_0}^2(r_0(\eta, k))$, Lemma 3.1 (equation (3.1)) gives $\mathbb{P}^\eta[A_{B^k}^+(r, 2 R)] \le \mathbb{P}^\eta[A_{\sigma^+}^+(2r, R)] \le \mathbb{P}^\eta[A_{B^k}^+(4r, R / 2)]$, immediately transferring the almost-sure limit to every $\sigma^+ \in \{B, W\}^k$ for all $r' \ge 2 r_0(\eta, k)$ (yielding the stated random radius after replacing $r_0(\eta, k)$ by $2 r_0(\eta, k)$). For $k = 1$, forcing all finitely many Voronoi cells meeting $B_{2 r_0(\eta, 1)}^+$ black via quenched Harris--FKG gives $\mathbb{P}^\eta[A_1^+(1, R)] \ge 2^{-N^+(\eta)} \mathbb{P}^\eta[A_1^+(r_0(\eta, 1), R)]$, extending the almost-sure limit of $A_1^+$ (and $A_W^+$ by color symmetry) down to $r = 1$.

\begin{itemize}
\item \emph{(4c) Quenched in-probability lower bound for varying $r \to \infty$ and $R / r \to \infty$:} Fix $\sigma^+ \in \{B, W\}^k$, $\varepsilon > 0$, and $\lambda \ge 64$ so large that $\frac{\log(320^{\tilde{\alpha}_k} C_{\mathbb{T}} / c_{\mathrm{ov}}(k, \delta_0))}{\log \lambda} < \varepsilon / 4$. For any $r \ge 4$ and $R / r \ge 4 \lambda^2$, define overlapping shells based at $r / 2$ with step count \textbf{rounded up}:
\[
  a_m := \frac{1}{2} r \lambda^m, \qquad b_m := 2 r \lambda^{m+1} \qquad (0 \le m \le M - 1), \qquad M := \left\lceil \frac{\log(R / r)}{\log \lambda} \right\rceil \ge 2,
\]
\end{itemize}
so that $a_0 = r / 2$, $b_{M-1} = 2 r \lambda^M \ge 2 R$ (never stopping short of $2 R$), and $M \log \lambda \le \log(R / r) + \log \lambda$. Define $W_m^{\mathrm{ov}} := A(\frac{1}{4} r \lambda^m, 4 r \lambda^{m+1})$, enlarged support $\widehat{W}_m^{\mathrm{ov}} := A(0.24 r \lambda^m, 4.01 r \lambda^{m+1})$ (pairwise disjoint for even $m$ and for odd $m$ since $4.01 \lambda < 0.24 \lambda^2$), $\mathcal{Q}_m^{\mathrm{ov}}$, and the piecewise bounded logs $Z_m^{\mathrm{ov}}$ (measurable in $\sigma(\eta \cap \widehat{W}_m^{\mathrm{ov}})$) identically to (3.18) with scale $s_m = r \lambda^m$. Then: (i) $\mathbb{P}[\mathrm{GP}_{\delta_0}^2(r / 4)^c] \le C' r^{-2}$; (ii) $\mathbb{P}[\bigcup_{m=0}^{M-1} (\mathcal{Q}_m^{\mathrm{ov}})^c] \le \sum_{m=0}^{M-1} C(k, \lambda) (r \lambda^m)^{-2} = O_{k, \lambda}(r^{-2})$; and (iii) because $(Z_{2\ell}^{\mathrm{ov}})$ and $(Z_{2\ell+1}^{\mathrm{ov}})$ are each mutually independent and uniformly bounded by $B(k, \lambda) := |\log \min(q_{\min}(k, \lambda), p_{\mathbb{T}}^+(\lambda))|$, their combined average has variance $O_{k, \lambda}(1 / M)$ while $\mathbb{E}[Z_m^{\mathrm{ov}}] \to \log p_{\mathbb{T}}^+(\lambda)$ uniformly over $m \ge 0$ as $r \to \infty$ by (3.17). By Chebyshev's inequality, the event
\[
  \mathcal{H}_{r, R} := \mathrm{GP}_{\delta_0}^2(r / 4) \cap \bigcap_{m=0}^{M-1} \mathcal{Q}_m^{\mathrm{ov}} \cap \left\{\frac{1}{M} \sum_{m=0}^{M-1} Z_m^{\mathrm{ov}} \ge \log p_{\mathbb{T}}^+(\lambda) - \frac{\varepsilon}{4} \log \lambda\right\}
\]
satisfies $\mathbb{P}[\mathcal{H}_{r, R}] = 1 - O_{k, \lambda}(r^{-2}) - O_{k, \lambda}(1 / M) \to 1$ as $r \to \infty$ and $R / r \to \infty$. On $\mathcal{H}_{r, R}$, Lemma 3.1 (equation (3.1)) and Lemma 3.5 (equation (3.11)) yield
\begin{equation}
\begin{aligned}
  \mathbb{P}^\eta\big[A_{\sigma^+}^+(r, R)\big]
  &\ge \mathbb{P}^\eta\big[A_{B^k}^+(r / 2, 2 R)\big] \ge \mathbb{P}^\eta\big[A_{B^k}^+(a_0, b_{M-1})\big] \\
  &\ge c_{\mathrm{ov}}(k, \delta_0)^{M - 1} \exp\!\left(\sum_{m=0}^{M-1} Z_m^{\mathrm{ov}}\right) \ge \left(\frac{r}{R}\right)^{\tilde{\alpha}_k + \varepsilon}
\end{aligned}
\end{equation}
for all sufficiently large $r$ and $R / r$. Combining (3.20) with Markov's inequality on (3.16) for the upper tail proves $\frac{-\log \mathbb{P}^\eta[A_{\sigma^+}^+(r, R)]}{\log(R / r)} \xrightarrow{\mathbb{P}} \tilde{\alpha}_k$ as $r \to \infty$ and $R / r \to \infty$.

\begin{itemize}
\item \emph{(4d) Annealed lower bound for all $\sigma^+ \in \{B, W\}^k$ (recovering from quenched with zero annealed Harris):} Choose a deterministic constant $r_1(k) \ge 4$ large enough that $\mathbb{P}(2 r_0(\eta, k) \le r_1(k)) > 1 / 2$ (setting $r_1(1) := 1$ for $k = 1$). Suppose for contradiction that for some $\varepsilon > 0$ there exist sequences $(r_j, R_j)$ with $r_j \ge r_1(k)$ and $R_j / r_j \to \infty$ such that $\alpha_{\sigma^+}^{+,\mathrm{an}}(r_j, R_j) < (r_j / R_j)^{\tilde{\alpha}_k + \varepsilon}$ for all $j$. If $r_j \to \infty$ along a subsequence, then for all large $j$ along that subsequence the event $\mathcal{H}_{r_j, R_j}$ of (4c) (with $\varepsilon / 2$ in place of $\varepsilon$) has $\mathbb{P}[\mathcal{H}_{r_j, R_j}] \ge 1 / 2$, so taking expectation of (3.20) gives $\alpha_{\sigma^+}^{+,\mathrm{an}}(r_j, R_j) \ge \frac{1}{2} (r_j / R_j)^{\tilde{\alpha}_k + \varepsilon / 2}$, a contradiction. Otherwise $r_j \in [r_1(k), K_0]$ remains bounded along a subsequence (so $R_j \to \infty$): on the event $\mathcal{G}_0 := \{2 r_0(\eta, k) \le r_1(k)\}$ (which has $\mathbb{P}[\mathcal{G}_0] > 1 / 2$; for $k = 1$, take $\mathcal{G}_0 := \Omega$), step (4b) guarantees $\lim_{R \to \infty} \frac{-\log \mathbb{P}^\eta[A_{\sigma^+}^+(r_1(k), R)]}{\log R} = \tilde{\alpha}_k$ almost surely on $\mathcal{G}_0$, so for all sufficiently large $R$ we have $\mathbb{P}(\mathcal{G}_0 \cap \{\mathbb{P}^\eta[A_{\sigma^+}^+(r_1(k), R)] \ge R^{-(\tilde{\alpha}_k + \varepsilon / 2)}\}) \ge 1 / 4$. By monotonicity in the inner radius ($r_j \ge r_1(k)$), taking expectation gives $\alpha_{\sigma^+}^{+,\mathrm{an}}(r_j, R_j) \ge \alpha_{\sigma^+}^{+,\mathrm{an}}(r_1(k), R_j) \ge \frac{1}{4} R_j^{-(\tilde{\alpha}_k + \varepsilon / 2)} \ge \frac{1}{4} K_0^{-(\tilde{\alpha}_k + \varepsilon / 2)} (r_j / R_j)^{\tilde{\alpha}_k + \varepsilon / 2}$, again a contradiction. Combining with (3.16) completes Theorem 1.1(c) and all half-plane assertions of Theorem 1.1(d).

\end{itemize}
\emph{Proof of bulk Theorem 1.1(d) (Quenched universality for bulk arms).}
\begin{itemize}
\item \emph{(5a) Almost-sure quenched upper bound for all $k \ge 1$ and all $r \ge 1$:} For every $A \in \{A_1, V_k, A_\sigma\}$ (using monotonicity $A_\sigma(r, R) \subseteq A_\sigma(r_1(k), R)$ for $1 \le r < r_1(k)$), Markov's inequality on Theorem 1.1(a)--(b) along $R = 2^n$ and Borel--Cantelli yield $\liminf_{R \to \infty} \frac{-\log \mathbb{P}^\eta[A(r, R)]}{\log R} \ge \alpha_k$ for all $r \ge 1$, almost surely.

\item \emph{(5b) Almost-sure quenched lower bound for $A_1 = V_1$ (including $r = 1$) and even bulk $A_\sigma$ ($\sigma \in \{B, W\}^{2m}$, $m \ge 1$):} By \cite[Proposition 3.14 and Proposition 3.16]{Van25}, on $\mathrm{GP}_{\delta_0}^2(r_0(\eta, k))$ ($k = 1$ or $k = 2m$) quenched quasi-multiplicativity holds for $V_k$:
\begin{equation}
\begin{gathered}
  C^{-1} \mathbb{P}^\eta\big[V_k(r_1, r_3)\big] \le \mathbb{P}^\eta\big[V_k(r_1, r_2)\big] \, \mathbb{P}^\eta\big[V_k(r_2, r_3)\big] \le C \, \mathbb{P}^\eta\big[V_k(r_1, r_3)\big] \\
  (\forall\, r_0(\eta, k) \le r_1 \le r_2 \le r_3).
\end{gathered}
\end{equation}
\end{itemize}
Fix any integer $\lambda \ge 64$, set $\delta_\lambda := \min(\delta_0, 1 / (100 \lambda k))$, define core annuli $\widetilde{A}_m := A(2.5 \lambda^m, \frac{1}{2} \lambda^{m+1})$ inside screening annuli $W_m := A(\frac{3}{2} \lambda^m, \frac{2}{3} \lambda^{m+1})$ ($m \ge 1$), and set $\mathcal{Q}_m := \mathrm{Dense}(W_m;\, \delta_\lambda \lambda^m / 2) \cap \mathrm{QBC}_{\delta_\lambda}^2(A(1.8 \lambda^m, 0.58 \lambda^{m+1}))$ (expressing $\mathrm{QBC}_{\delta_\lambda}^2$ by its finite generating grid tests as in \cite[Definition 3.13, pp. 12--13]{Van25}). Because each tested square has diagonal $< 0.001 \lambda^m$, $\mathcal{Q}_m$ and the piecewise log $Z_m$ below are strictly measurable with respect to the enlarged support $\sigma(\eta \cap \widehat{W}_m)$ where $\widehat{W}_m := A(1.49 \lambda^m, 0.68 \lambda^{m+1})$ (pairwise disjoint for all consecutive $m \ge 1$ since $0.68 \lambda < 1.49 \lambda$), $\mathbb{P}[\mathcal{Q}_m^c] \le C(k, \lambda) \lambda^{-2m}$ is summable, and on $\mathcal{Q}_m$ routing $k$ separated tracks gives $\mathbb{P}^\eta[V_k(\widetilde{A}_m)] \ge q_{\min}(k, \lambda) > 0$. Setting $p_{\mathbb{T}}(\lambda) := \limsup_{t \to \infty} \alpha_k^{\mathbb{T}}(t, \lambda t) \ge C_{\mathbb{T}}^{-1} \lambda^{-\alpha_k}$ and defining the mutually independent bounded logs $Z_m$ piecewise on $\mathcal{Q}_m$ and $\mathcal{Q}_m^c$ identically to (3.18) using $V_k(\widetilde{A}_m)$, the contradiction argument of (3.17) via Proposition 3.4(1) (equation (3.8) with $A_k \subseteq V_k$) and Lemma 3.3 gives $Z_m \xrightarrow{\mathbb{P}} \log p_{\mathbb{T}}(\lambda)$, hence $\frac{1}{M}\sum_{m=1}^M Z_m \to \log p_{\mathbb{T}}(\lambda)$ almost surely by Kolmogorov's strong law of large numbers. Iterating (3.21) across $r < 2.5 \lambda^{m_*} < \frac{1}{2} \lambda^{m_*+1} < \dots < \lambda^{M+1}$ for any integer $r \ge r_0(\eta, k)$ (with $\lambda$-independent buffer bound $c_{\mathrm{buf}}(k, \delta_0) > 0$ on $\mathrm{GP}_{\delta_0}^2(r_0)$), intersecting over $\lambda = 2^q$ ($q \ge 6$) and integer $r \ge r_0(\eta, k)$, and combining with (5a) yields $\lim_{R \to \infty} \frac{-\log \mathbb{P}^\eta[V_k(r, R)]}{\log R} = \alpha_k$ almost surely for all $r \ge r_0(\eta, k)$. For $k = 1$, forcing all finitely many cells meeting $B_{2 r_0(\eta, 1)}$ black via quenched Harris--FKG extends the almost-sure limit of $A_1 = V_1$ down to $r = 1$. For every even polychromatic $\sigma \in \{B, W\}^{2m}$ ($m \ge 1$), on $\mathrm{GP}_{\delta_0}^2(r_0(\eta, 2m))$ applying Proposition 3.2(1)--(2) at $(r, 2^{n+1})$ (using $V_{2m}(r, 2^{n+1}) \subseteq A_{2m}(H_{\mathrm{ann}})$ and (3.3) to land on $A_\sigma(2r, 2^n)$, with $\sum_n \mathbb{P}[\mathcal{E}_{\sqrt{r 2^{n+1}}, p}^c] < \infty$ and sending $p \to \infty$) transfers the almost-sure limit to $A_\sigma(r', R)$ for all $r' \ge 2 r_0(\eta, 2m)$ (yielding the stated random radius after replacing $r_0(\eta, 2m)$ by $2 r_0(\eta, 2m)$).

\begin{itemize}
\item \emph{(5c) Odd bulk along $(2 n^6, 2^n)$ and bulk convergence in probability:} For every odd polychromatic $\sigma \in \{B, W\}^{2m+1}$ ($m \ge 1$), Markov's inequality applied directly along $(2 n^6, 2^n)$ using Theorem 1.1(b) ($\alpha_\sigma^{\mathrm{an}}(2 n^6, 2^n) = 2^{-(\alpha_{2m+1} + o(1)) n}$) gives $\mathbb{P}(\mathbb{P}^\eta[A_\sigma(2 n^6, 2^n)] \ge 2^{-(\alpha_{2m+1} - \varepsilon) n}) \le 2^{-\varepsilon n + o(n)}$ (summable in $n$), proving $\liminf_{n \to \infty} \frac{-\log \mathbb{P}^\eta[A_\sigma(2 n^6, 2^n)]}{\log 2^n} \ge \alpha_{2m+1}$ almost surely. For the matching lower bound, \cite[Theorem 1.4, eq. (1.2)]{Van25} applied to $V_j$ together with $v_4(r) = r^{-5/4 + o(1)}$ from Part 3 ($r^2 v_4(r)^2 \le C_1 r^{-1/3}$) gives, for every $j \ge 1$ and all $1 \le r \le R / 2$,
\begin{equation}
  \operatorname{Var}\big(\mathbb{P}^\eta[V_j(r, R)]\big) \le C' \, v_j(r, R)^2 \, r^2 v_4(r)^2 \le C'' r^{-1/3} \, v_j(r, R)^2.
\end{equation}
\end{itemize}
Chebyshev's inequality applied to (3.22) with $j = 2m + 1$ at $(n^6, 2^{n+1})$ gives $\mathbb{P}(\mathbb{P}^\eta[V_{2m+1}(n^6, 2^{n+1})] \allowbreak < \frac{1}{2} v_{2m+1}(n^6, 2^{n+1})) \allowbreak \le 4 C'' n^{-2}$, which is summable in $n$. On $\mathrm{GP}_{\delta_0}^2(r_0(\eta, 2m+1))$, once $n$ is large enough that $n^6 \ge r_0(\eta, 2m+1)$ and $2^{n+1} \ge 16 n^6$, Proposition 3.2 applies at $(n^6, 2^{n+1})$: Borel--Cantelli together with Proposition 3.2(1)--(2) (using $V_{2m+1}(n^6, 2^{n+1}) \allowbreak \subseteq A_{2m+1}(H_{\mathrm{ann}})$ and (3.3) to pass to $A_\sigma(2 n^6, 2^n)$) and intersecting over integer $p \ge 2$ yields $\lim_{n \to \infty} (-\log \mathbb{P}^\eta[A_\sigma(2 n^6, 2^n)]) / \log 2^n = \alpha_{2m+1}$ almost surely.

It remains to prove bulk convergence in probability as $r \to \infty$ and $R / r \to \infty$. For any $j \ge 1$, Chebyshev's inequality on (3.22) gives $\mathbb{P}(\mathbb{P}^\eta[V_j(r, R)] \in [\frac{1}{2}, \frac{3}{2}] v_j(r, R)) \ge 1 - C'' r^{-1/3} \to 1$, which already settles $A_1 = V_1$. For $k \ge 2$ and polychromatic $\sigma \in \{B, W\}^k$, intersect with $\mathrm{GP}_{\delta_0}^2(r / 4)$ (probability $\ge 1 - C' r^{-2} \to 1$), apply Proposition 3.2(1)--(2) twice (at $(r / 2, 2 R)$ from $V_k(r / 2, 2 R)$ to $A_\sigma(r, R)$, and at $(r, R)$ from $A_\sigma(r, R)$ to $A_k(2r, R / 2) \subseteq V_k(2r, R / 2)$), and send $p \to \infty$. This gives $\frac{-\log \mathbb{P}^\eta[A_\sigma(r, R)]}{\log(R / r)} \xrightarrow{\mathbb{P}} \alpha_k$ as $r \to \infty$ and $R / r \to \infty$, finishing Theorem 1.1.
\end{proof}

\section{Sharp Correlation-Length Scaling, Subcritical Exponential Decay, and All Classical Exponents (Proofs of Theorems 1.2 and 1.3)}

In this section we prove Theorems 1.2 and 1.3 assuming Theorem 1.1 (which is proved independently in Section 3). Every argument below introduces no off-critical annealed BK assumption and no additional annealed BK step beyond the cited near-critical scaling inputs of \cite{Van19}.

\subsection{Proof of Theorem 1.2 (Sharp Correlation-Length Scaling Without \texorpdfstring{$o(1)$}{o(1)} Error)}

\begin{proof}[Proof of Theorem 1.2]
By black--white symmetry, $L^{\mathrm{an}}(p) = L^{\mathrm{an}}(1 - p)$ for $p \in [1/4, 1/2)$, so it suffices to consider $p \in (1/2, 3/4]$. By \cite[Proof of Theorem 1.2, eq. (7.14)]{Ope26c}, the inserted-origin crossing pivotal probability $f(R)$ satisfies $R^{5/4} f(R) \to a \in (0, \infty)$ as $R \to \infty$, and by \cite[Proposition 2.3, eq. (2.4)]{Ope26c} together with \cite[Lemma 2.1, eq. (8)]{Ope26b} (strict-arm quasi-multiplicativity for $b_e \le r \le s \le R$, allowing us to take a fixed microscopic cutoff $b_* \ge 1$ as large as desired) we have $f(R) \asymp A(b_*, R)$ for all $R \ge 2 b_*$, where $A(b_*, R)$ is the strict alternating four-arm probability of \cite[Section 2.1]{Ope26b} (noting that site-path crossings and continuous cell-disjoint paths in a square annulus agree up to fixed constant-factor radius margins, absorbed via \cite[Lemma 2.1, eq. (8)]{Ope26b}). We compare $A(b_*, R)$ directly to the canonical \cite[Definition 1.5]{Van19} probability $v_4(1, R)$ for all $R \ge 4 b_*$: in the upper direction, strict cell-disjointness gives $A(b_*, R) \le v_4(b_*, R) \asymp v_4(1, R)$ by \cite[Proposition 1.6]{Van19}; in the lower direction, since $R \ge 4 b_*$ gives ratio $(2R) / (b_*/2) \ge 16$, take $V_4(b_*/2, 2R)$ intersected with the two square end screens $S_{\mathrm{in}}^{\mathrm{sq}} := \mathrm{Dense}(A(0.68 b_*, 0.82 b_*); b_* / 100)$ and $S_{\mathrm{out}}^{\mathrm{sq}} := \mathrm{Dense}(A(1.36 R, 1.64 R); R / 100)$ of Section 3.1. On $S_{\mathrm{in}}^{\mathrm{sq}}$, each grid square has diagonal $\sqrt{2}\, b_* / 100$, so convexity keeps every cell meeting $\partial B_{0.75 b_*}$ inside the collar with diameter at most $2\sqrt{2}\, b_* / 100 < 0.05 b_* = 0.1 (b_* / 2)$, and similarly every cell meeting $\partial B_{1.5 R}$ has diameter $< 0.06 (2 R)$ on $S_{\mathrm{out}}^{\mathrm{sq}}$. Hence by (3.2) of Section 3.1, $V_4(b_*/2, 2R) \cap S_{\mathrm{in}}^{\mathrm{sq}} \cap S_{\mathrm{out}}^{\mathrm{sq}} \subseteq A_4(b_*, R)$, while Cauchy--Schwarz and \cite[Theorem 1.4, eq. (1.1)]{Van25} bound $\mathbb{P}[V_4(b_*/2, 2R) \cap (S_{\mathrm{in}}^{\mathrm{sq}} \cap S_{\mathrm{out}}^{\mathrm{sq}})^c] \le C e^{-c b_*^2} v_4(b_*/2, 2R) \le \frac{1}{2} v_4(b_*/2, 2R)$ for $b_*$ sufficiently large. Thus $v_4(1, R) \asymp v_4(b_*/2, 2R) \asymp A(b_*, R) \asymp f(R)$ for all $R \ge 4 b_*$, and on the compact range $R \in [1, 4 b_*]$ both $v_4(R)$ and $R^{-5/4}$ are bounded above and away from zero. Consequently,
\begin{equation}
  v_4(R) \asymp R^{-5/4} \qquad \text{uniformly for all } R \ge 1.
\end{equation}
Substituting (4.1) into Vanneuville's second annealed scaling relation (2.7) (\cite[Theorem 1.11, eq. (1.4)]{Van19}) gives
\begin{equation}
  L^{\mathrm{an}}(p)^{3/4} \asymp L^{\mathrm{an}}(p)^2 \, v_4\bigl(L^{\mathrm{an}}(p)\bigr) \asymp \frac{1}{p - 1/2} \qquad \text{for all } p \in (1/2, 3/4].
\end{equation}
Raising both sides of (4.2) to the power $4/3$ yields $L^{\mathrm{an}}(p) \asymp (p - 1/2)^{-4/3}$ uniformly on $(1/2, 3/4]$, and by symmetry $L^{\mathrm{an}}(p) \asymp |p - 1/2|^{-4/3}$ for all $p \in [1/4, 3/4] \setminus \{1/2\}$.
\end{proof}

\subsection{Subcritical Exponential Decay and Near-Critical White-Arm Stability}

We next prove Theorem 1.3(a) via a completely self-contained finite-range dependent Peierls block construction adapted from \cite[Lemma 6.2]{Van19}, followed by the subcritical stability of the black one-arm probability up to scale $L^{\mathrm{an}}(p)$.

\begin{proposition}[{Subcritical Exponential Decay: Proof of Theorem 1.3(a)}]
Let $\varepsilon_0 \in (0, 1)$ in (1.1) be small enough that $3 (4 \varepsilon_0)^{1/31} \le 1/2$. Then there exist constants $C, c > 0$ depending only on $\varepsilon_0$ such that for every $p \in [1/4, 1/2)$ and every $R \ge 4 L^{\mathrm{an}}(p)$,
\begin{equation}
  \mathbb{P}_p[0 \leftrightarrow \partial B_R] \le C \exp\left(-c \frac{R}{L^{\mathrm{an}}(p)}\right).
\end{equation}
More generally, for every $p \in [1/4, 1/2)$ and every pair of radii $r_1, r_2$ with $r_2 - r_1 \ge 8 L^{\mathrm{an}}(p)$, the physical annulus crossing probability $\mathbb{P}_p[\partial B_{r_1} \leftrightarrow \partial B_{r_2}]$ is at most $C (r_1 / L^{\mathrm{an}}(p) + 1) \exp(-c (r_2 - r_1) / L^{\mathrm{an}}(p))$; moreover, whenever $L^{\mathrm{an}}(p) \ge R_0$ (for the threshold $R_0 \ge 1000$ defined in the proof), the same upper bound holds for the auxiliary Peierls bad event $\mathcal{P}_p(r_1, r_2)$ that there is no good primal circuit on $2 L^{\mathrm{an}}(p) \mathbb{Z}^2 \cap A(r_1 + 2 L^{\mathrm{an}}(p), r_2 - 2 L^{\mathrm{an}}(p))$ surrounding $B_{r_1}$ (in particular, whenever $r_1 \le r_2 / 2$ and $r_2 - r_1 \ge 8 L^{\mathrm{an}}(p)$, both bounds are at most $C' \exp(-c' (r_2 - r_1) / L^{\mathrm{an}}(p))$).
\end{proposition}

\begin{proof}
Write $q := 1 - p \in (1/2, 3/4]$ and $L := L^{\mathrm{an}}(p) = L^{\mathrm{an}}(q)$. Color symmetry identifies the white cluster law under $\mathbb{P}_p$ with the black cluster law under $\mathbb{P}_q$. Following \cite[Lemma 6.2]{Van19}, pick $R_0 \ge 1000$ large enough that for every $L \ge R_0$, the event $\widehat{\mathrm{Dense}}_{\mathrm{white}}(Q)$ (that every point $u \in Q$ sits within Euclidean distance $\operatorname{diam}(Q)/100$ of a white seed in $\eta \cap Q$) has probability $\ge 1 - \varepsilon_0$ on any $4L \times 2L$ rectangle $Q$.

When $p \in [1/4, 1/2)$ has $L^{\mathrm{an}}(p) < R_0$, continuity of crossing probabilities keeps $p$ bounded away from $1/2$ ($p \le p_0 < 1/2$), so \cite[Theorem 2]{BR06} at $p_0$ and monotonicity in $p$ yield (4.3). For $\mathbb{P}_p[\partial B_{r_1} \leftrightarrow \partial B_{r_2}]$ at bounded $L$, cover $\partial B_{r_1}$ with $O(r_1 + 1)$ unit squares $B_1(z)$ and combine Harris--FKG on $\{B_1(z) \text{ all black}\}$ (probability $\ge c_0 > 0$) with \cite[Theorem 2]{BR06} at each $z$. We therefore assume $L \ge R_0$.

On the rescaled lattice $\mathcal{L}(q) := 2 L \mathbb{Z}^2$, attach to each nearest-neighbor edge $e = \{u, v\}$ the $4L \times 2L$ (or $2L \times 4L$) rectangle $Q_e := B_L(u) \cup B_L(v)$, matching the $[-2L, 2L] \times [-L, L]$ window of $\mathrm{Cross}(2L, L)$ in \cite[Definitions 1.2 and 1.9]{Van19}. Call $e$ \emph{good} when:
\begin{enumerate}
\item $Q_e$ admits a lengthwise white crossing;
\item both $2L \times 2L$ squares $B_L(u)$ and $B_L(v)$ admit white crossings transverse to $e$; and
\item $\widehat{\mathrm{Dense}}_{\mathrm{white}}(Q_e)$ holds.

\end{enumerate}
Continuity of $R \mapsto \mathbb{P}_q[\mathrm{Cross}(2R, R)]$ (via rescaling to a fixed window of intensity $R^2$, collar truncation from Lemma 2.1, and finite-volume Poisson continuity) ensures that the infimum $L = L^{\mathrm{an}}(q)$ in (1.1) satisfies $\mathbb{P}_q[\mathrm{Cross}(2L, L)] \ge 1 - \varepsilon_0$. Rotational symmetry and a union bound over the $1 + 2 + 1 = 4$ conditions (each square crossing having probability $\ge \mathbb{P}_q[\mathrm{Cross}(2L, L)] \ge 1 - \varepsilon_0$) yield $\mathbb{P}_p[e \text{ is bad}] \le 4 \varepsilon_0$. On $\widehat{\mathrm{Dense}}_{\mathrm{white}}(Q_e)$, every $z \in Q_e$ lies within $\operatorname{diam}(Q_e)/100 = \frac{\sqrt{20}}{100} L < 0.05 L$ of some $x \in \eta \cap Q_e$, so by the triangle inequality no point outside the $0.05 L$-neighborhood $Q_e^{(0.05 L)}$ can affect Voronoi cells meeting $Q_e$. Thus $\{e \text{ is good}\}$ depends solely on $\omega|_{Q_e^{(0.05 L)}}$.

At most $30$ edges $e' \neq e$ ($14$ parallel, $16$ perpendicular) satisfy $Q_e^{(0.05 L)} \cap Q_{e'}^{(0.05 L)} \neq \emptyset$, so the indicators $\{\mathbf{1}_{\{e \text{ bad}\}}\}_{e \in E(\mathcal{L}(q))}$ form a finite-range dependent bond process whose dependence graph has maximum degree $30$. Greedy coloring with $31$ colors extracts from any finite edge set $S \subset E(\mathcal{L}(q))$ of size $m$ an independent subset $S' \subset S$ of size $|S'| \ge m/31$, giving
\begin{equation}
  \mathbb{P}_p\bigl[\text{every } e \in S \text{ is bad}\bigr] \le (4 \varepsilon_0)^{m/31}.
\end{equation}

Every simple closed circuit $\Gamma^*$ of good edges in $\mathcal{L}(q)$ around $0$ yields a continuous white circuit in $\bigcup_{e \in \Gamma^*} Q_e$ with the same winding around $0$. Indeed, at each vertex $v$ shared by consecutive good edges $e, e' \in \Gamma^*$, the lengthwise crossings of $Q_e$ and $Q_{e'}$ cross $B_L(v)$ parallel to $e$ and $e'$: perpendicular edges intersect directly inside $B_L(v)$ by planarity, while collinear edges both meet the transverse white crossing of $B_L(v)$ from condition 2. Convexity of each $Q_e$ (disjoint from $0$ once $\Gamma^*$ stays outside $B_{2L}$) lets straight-line homotopy deform the white walk to $\Gamma^*$ without crossing $0$.

Restrict primal vertices to $2L\mathbb{Z}^2 \cap B_{R - 2L}$ so every $Q_e$ stays inside $B_{R - L} \subset \operatorname{int}(B_R)$; any good circuit around $0$ here produces a continuous white circuit inside $B_R$ blocking $\{0 \leftrightarrow \partial B_R\}$ (since Voronoi vertices almost surely have degree $3$). Assume $R \ge 8L$ (absorbing $4L \le R < 8L$ via $C \ge e^{8c}$). On the dual lattice $\mathcal{L}(q)^* = 2L(\mathbb{Z}^2 + (\frac{1}{2}, \frac{1}{2}))$, wire together the $4$ central dual faces $(\pm L, \pm L)$ around $0$. If the dual bad-edge cluster from this core stayed inside the outermost dual layer of $B_{R - 2L}$, its outer frontier would be a good primal circuit around $0$. On $\{0 \leftrightarrow \partial B_R\}$, there is therefore a $4$-connected self-avoiding bad dual path $S^*$ from one of the $4$ central dual vertices to the outermost dual layer, of length $m = |S^*| \ge \lfloor R / (2L) \rfloor - 3$. At most $16 \cdot 3^{m - 1}$ such paths exist, so (4.4) and $3 (4 \varepsilon_0)^{1/31} \le 1/2$ yield
\begin{equation}
  \mathbb{P}_p[0 \leftrightarrow \partial B_R] \le \sum_{m \ge \lfloor R/(2L) \rfloor - 3} 16 \cdot 3^{m - 1} (4 \varepsilon_0)^{m/31} \le 16 \sum_{m \ge \lfloor R/(2L) \rfloor - 3} 2^{-m} \le C \exp\left(-c \frac{R}{L}\right).
\end{equation}

For the annulus event with $L \ge R_0$ and $r_2 - r_1 \ge 10L$ (absorbing $8L \le r_2 - r_1 < 10L$ into $C$), work on the eroded annulus $2L \mathbb{Z}^2 \cap A(r_1 + 2L, r_2 - 2L)$ so every $Q_e$ lies in $A(r_1 + L, r_2 - L) \subset \operatorname{int}(A(r_1, r_2))$. Rounding $r_1 + 2L$ up to $2L \lceil (r_1 + 2L)/(2L) \rceil$ and wiring all dual vertices of primal faces hitting this inner box, the bad-circuit event $\mathcal{P}_p(r_1, r_2)$ forces a self-avoiding bad dual path on $\mathcal{L}(q)^*$ from one of the $\le C_1 (r_1/L + 1)$ boundary dual vertices of the wired core to the outermost dual layer inside $B_{r_2 - 2L}$, with length $m \ge \lfloor (r_2 - r_1)/(2L) \rfloor - 5$. Summing (4.4) gives $\mathbb{P}_p[\mathcal{P}_p(r_1, r_2)] \le C_2 (r_1/L + 1) \cdot 2^{-(r_2 - r_1)/(2L) + 6} \le C (r_1/L + 1) \exp(-c (r_2 - r_1)/L)$, which simplifies to $C' \exp(-c'(r_2 - r_1)/L)$ when $r_1 \le r_2 / 2$.
\end{proof}

\begin{lemma}[{Subcritical Near-Critical One-Arm Stability}]
There exists a constant $C = C(\varepsilon_0) \ge 1$ such that for every $p \in [1/4, 1/2)$ and every $1 \le r \le R \le L^{\mathrm{an}}(p)$,
\begin{equation}
  \frac{1}{C} \alpha_1^{\mathrm{an}}(r, R) \le \alpha_{1, p}^{\mathrm{an}}(r, R) \le \alpha_1^{\mathrm{an}}(r, R).
\end{equation}

\end{lemma}

\begin{proof}
Monotonicity in $p < 1/2$ gives the upper bound $\alpha_{1, p}^{\mathrm{an}}(r, R) \le \alpha_1^{\mathrm{an}}(r, R)$ immediately. For the lower bound, without invoking any biased white-arm pivotal estimate, we bound $\frac{d}{du} \alpha_{1, u}^{\mathrm{an}}(R)$ for $u \in [p, 1/2]$ using only critical domination ($u \le 1/2$) on black one-arm events and the color-symmetric even four-arm stability \cite[Proposition 1.10]{Van19} at $1 - u \ge 1/2$.

Choose a universal constant $K_0 \ge 10$ large enough that covering $B_{2R}$ by disks of radius $\frac{1}{4} K_0 \sqrt{\log R}$ yields $\mathbb{P}[\mathcal{G}_{\mathrm{mesh}}(R)^c] \le C_{\mathrm{m}} R^{-10}$ for all $R \ge 2$, where $\mathcal{G}_{\mathrm{mesh}}(R)$ says every Voronoi cell hitting $B_R$ has diameter $< K_0 \sqrt{\log R}$. Pick $R_1 \ge 2^{16}$ so large that $r_{\log} := K_0 (\log R)^2$ obeys $r_{\log} / 32 \ge \max(16, 4 K_0 \sqrt{\log R})$, $8 K_0 \sqrt{\log R} < r_{\log} / 4$, and $16 r_{\log} < R / 128$ for all $R \ge R_1$. Fix $p \in [1/4, 1/2)$, $R \in [R_1, L^{\mathrm{an}}(p)]$, and $u \in [p, 1/2]$. Quenched Russo's formula, dominated convergence (\cite[Proof of Lemma 6.1, eq. (6.3)]{Van19}), and Mecke's formula for $\eta$ give
\begin{equation}
  \frac{d}{du} \alpha_{1, u}^{\mathrm{an}}(R) = \int_{\mathbb{R}^2} \mathbb{P}_u\bigl[x \text{ is color-pivotal for } A_1(1, R) \text{ in } \omega \cup \{x\}\bigr]\,dx.
\end{equation}
By color symmetry of the even event $V_4$, $v_{4, u}(r_1, r_2) = v_{4, 1 - u}(r_1, r_2)$. Since $1 - u \in [1/2, 3/4]$ and $L^{\mathrm{an}}(1 - u) = L^{\mathrm{an}}(u) \ge L^{\mathrm{an}}(p) \ge R$, \cite[Proposition 1.10]{Van19} and (4.1) yield $v_{4, u}(r) \asymp v_4(r) \asymp r^{-5/4}$ uniformly for $1 \le r \le R$, and Corollary 2.3 controls $A_4^{\mathrm{ins}}(x; \rho)$ at parameter $u$ for all $16 \le \rho \le R$.

Consider first any bulk disk $D_\rho(x) \subset B_R \setminus B_1$ with $\rho \ge 4 K_0 \sqrt{\log R}$ and $\operatorname{dist}_2(D_\rho(x), B_1 \cup \partial B_R) > 4 K_0 \sqrt{\log R}$. On $\mathcal{G}_{\mathrm{mesh}}(R)$, every $u \in B_R$ claimed by the inserted seed $x$ obeys $\|u - x\|_2 \le \operatorname{dist}_2(u, \eta) < K_0 \sqrt{\log R}$, keeping $C_{\eta \cup \{x\}}(x)$ and all adjacent cells inside $D_{2 K_0 \sqrt{\log R}}(x) \subset \operatorname{int}(D_\rho(x))$, clear of $B_1 \cup \partial B_R$. If $x$ is color-pivotal for $A_1(1, R)$ in $\omega \cup \{x\}$, then $\omega \cup \{x_{\mathrm{black}}\}$ holds a simple black path from $B_1$ to $\partial B_R$ through $C_{\eta \cup \{x\}}(x)$ (short-cut by convexity to a single traversal), while $\omega \cup \{x_{\mathrm{white}}\}$ holds a simple white circuit in the open complement of the black region separating $B_1$ from $\partial B_R$ through $C_{\eta \cup \{x\}}(x)$. Splitting repeated visits of this white circuit to $C_{\eta \cup \{x\}}(x)$ by straight chords inside $C_{\eta \cup \{x\}}(x)$ (winding numbers around $0$ add, and loops inside $C_{\eta \cup \{x\}}(x)$ have winding $0$ since $0 \notin C_{\eta \cup \{x\}}(x)$) and perturbing inside the open white region gives a simple white circuit of nonzero winding passing through $C_{\eta \cup \{x\}}(x)$ once.

Because the black crossing meets the white circuit inside $C_{\eta \cup \{x\}}(x)$, the four arms from $\partial C_{\eta \cup \{x\}}(x)$ to $\partial D_\rho(x)$ alternate $(B, W, B, W)$. They are also cell-disjoint outside $C_{\eta \cup \{x\}}(x)$: a common black cell would give a black bypass around $C_{\eta \cup \{x\}}(x)$, and a common white cell inside $D_\rho(x)$ (disjoint from $B_1 \cup \partial B_R$) would rejoin the white circuit with the same nonzero winding without $x$, violating pivotality. Pivotality on $\mathcal{G}_{\mathrm{mesh}}(R)$ thus implies $A_4^{\mathrm{ins}}(x; \rho)$. Put $a := 7/24 \in (1/4, 1/3)$; Theorem 1.1(c) ($\alpha_1^+ = 1/3$) and monotonicity in $u \le 1/2$ yield $\alpha_{1, u}^{+,\mathrm{an}}(r_1, r_2) \le \alpha_1^{+,\mathrm{an}}(r_1, r_2) \le C_0 (r_1 / r_2)^a$ for $1 \le r_1 \le r_2$. Split $\mathbb{R}^2$ into four regions:

\begin{enumerate}
\item \emph{Central core ($\|x\|_\infty \le r_{\log}$):} Bounding the integrand by $1$ contributes at most $(2 r_{\log})^2 = 4 K_0^2 (\log R)^4 \le C_1 \alpha_1^{\mathrm{an}}(R) R^{3/4}$ (since $\alpha_1^{\mathrm{an}}(R) R^{3/4} = R^{31/48 + o(1)}$ by Theorem 1.1(a)).
\item \emph{Interior bulk ($\|x\|_\infty > r_{\log}$ and $d_\infty(x, \partial B_R) := R - \|x\|_\infty \ge R / 128$):}
\end{enumerate}
\begin{itemize}
\item \emph{Inner bulk ($r_{\log} < t := \|x\|_\infty \le R / 32$, so $t \le \|x\|_2 \le \sqrt{2} t$):} On $\mathcal{G}_{\mathrm{mesh}}(R)$ (charging $C_{\mathrm{m}} R^{-10}$ off $\mathcal{G}_{\mathrm{mesh}}(R)$), pivotality forces three disjoint events: $\{B_1 \leftrightarrow \partial D_{t/16}(0)\}$ (screened inside $D_{t/4}(0)$ at mesh $t/80$ via Lemma 2.1), $A_4^{\mathrm{ins}}(x; t/16)$ (isolated inside $D_{t/8}(x)$ via Corollary 2.3 at $u$, disjoint from $D_{t/4}(0)$ since $\|x\|_2 \ge t > 3t/8$, and inside $D_{2t}(0)$), and the outer black arm $\{\partial D_{8t}(0) \leftrightarrow \partial D_R(0)\}$ ($8t \le R/4 < R$, cropping $\partial B_R$ to $\partial D_R(0)$). Factoring the outer probe on the outer half-collar $S_0^{\mathrm{out}}$ of (2.4) at base radius $2t$ (supported outside $D_{4t}(0)$, disjoint from $D_{t/4}(0) \cup D_{t/8}(x) \subset D_{2t}(0)$), every screen failure at scale $\asymp t > r_{\log}$ costs $\le C e^{-c (\log R)^4}$. Under $\mathbb{P}_u$, the three screened probes are independent; critical domination ($u \le 1/2$) on both black one-arm probes plus Corollary 2.3 at $u$ on $A_4^{\mathrm{ins}}(x; t/16)$ bounds the integrand by $C_2 \alpha_1^{\mathrm{an}}(t) v_4(t) \alpha_1^{\mathrm{an}}(8t, R) + C_2 e^{-c (\log R)^4} + C_{\mathrm{m}} R^{-10} \le C_2' \alpha_1^{\mathrm{an}}(R) t^{-5/4}$.
\item \emph{Remaining interior ($\|x\|_\infty > R / 32$ and $R - \|x\|_\infty \ge R / 128$, including interior corners):} On $\mathcal{G}_{\mathrm{mesh}}(R)$, keep only the disjoint probes $\{B_1 \leftrightarrow \partial D_{R/1024}(0)\}$ (screened inside $D_{R/512}(0)$) and $A_4^{\mathrm{ins}}(x; R/1024)$ (isolated inside $D_{R/512}(x)$ via Corollary 2.3 at $u$, clear of $D_{R/512}(0)$ and $\partial B_R$). Critical domination plus Corollary 2.3 bounds the integrand by $C_2' \alpha_1^{\mathrm{an}}(R) R^{-5/4} + C_{\mathrm{m}} R^{-10}$.
\end{itemize}
Together, the two subcases of Region 2 integrate to at most $C_2'' \alpha_1^{\mathrm{an}}(R) R^{3/4}$.
\begin{enumerate}
\item \emph{Boundary layer ($x \in B_{R + 4 K_0 \sqrt{\log R}}$ with $d := (R - \|x\|_\infty)_+ < R / 128$):} Take a closed half-plane $H_x \supset B_R$ whose boundary carries a side of $\partial B_R$ closest to $x$. Shift $H_x$ outward by $\rho_R := 8 K_0 \sqrt{\log R}$ to $H_x'$ (so on $\mathcal{G}_{\mathrm{mesh}}(R)$ every Voronoi cell meeting $B_R$ stays in $H_x'$, even near corners), and let $\pi(x)$ be the orthogonal projection of $x$ onto $\partial H_x'$.
\end{enumerate}
\begin{itemize}
\item When $r_{\log} < d < R / 128$ ($d/32 \ge \max(16, 4 K_0 \sqrt{\log R})$, $\rho_R < d / 4$, $8d < R/16 < R/8$): on $\mathcal{G}_{\mathrm{mesh}}(R)$, pivotality implies three disjoint probes: $\{B_1 \leftrightarrow \partial D_{R/8}(0)\}$ (screened inside $D_{R/4}(0)$), $A_4^{\mathrm{ins}}(x; d/32)$ (isolated inside $D_{d/16}(x)$ via Corollary 2.3 at $u$), and an inward black half-plane crossing of $\pi(x) + \Theta_x A^+(8d, R/8)$ inside $H_x'$ ($\Theta_x$ rotating $\mathbb{H}$ onto $H_x'$, screened at mesh $d/2$ via Lemma 2.1). Its $4.5(d/2) = 2.25 d$ expansion stays disjoint from both $D_{d/16}(x)$ (since $\|x - \pi(x)\|_2 = d + \rho_R < \frac{5}{4} d$ leaves $8d - 2.25 d = 5.75 d > d + \rho_R + d/16$) and $D_{R/4}(0)$ (normal distance $R + \rho_R - R/8 - 2.25 d > R/4$). Lemma 2.1, Corollary 2.3 at $u$, and critical domination on both black one-arm probes give $\le C_3 \alpha_1^{\mathrm{an}}(R) d^{-5/4} (d/R)^a + C_3 R^{-10}$.
\item When $0 \le d \le r_{\log}$ (including the thin exterior $R < \|x\|_\infty \le R + 4 K_0 \sqrt{\log R}$): drop the four-arm probe and retain $\{B_1 \leftrightarrow \partial D_{R/8}(0)\}$ with the inward half-plane crossing of $\pi(x) + \Theta_x A^+(8 r_{\log}, R/8)$ in $H_x'$, giving $\le C_3 \alpha_1^{\mathrm{an}}(R) (r_{\log}/R)^a + C_3 R^{-10}$.
\end{itemize}
Integrating along the $O(R)$ perimeter (with $a = 7/24 > 1/4$, so $\int_1^R d^{-5/4 + a}\,dd \asymp R^{a - 1/4}$) gives
\begin{equation}
  C_4 \alpha_1^{\mathrm{an}}(R) R \left( r_{\log} \left(\frac{r_{\log}}{R}\right)^a + \int_1^R d^{-5/4} \left(\frac{d}{R}\right)^a dd \right) + C_4 R^{-8} \le C_4' \alpha_1^{\mathrm{an}}(R) R^{3/4}.
\end{equation}
\begin{enumerate}
\item \emph{Far exterior ($\|x\|_\infty > R + 4 K_0 \sqrt{\log R}$):} Let $p(x)$ be the nearest point of $B_R$ to $x$, with $s := \|x - p(x)\|_2 \ge \|x\|_\infty - R > 4 K_0 \sqrt{\log R}$. Any point $u \in C_{\eta \cup \{x\}}(x) \cap B_R$ must satisfy $\operatorname{dist}_2(u, \eta) \ge \|u - x\|_2 \ge s$, leaving $D_{s/2}(u)$ empty of $\eta$. Covering $B_R$ with $O((R/s + 1)^2)$ disks of radius $s/4$ bounds this probability by $C (R^2 + 1) e^{-c s^2}$, whose integral over $\|x\|_\infty > R + 4 K_0 \sqrt{\log R}$ is at most $C R^{-5} \ll \alpha_1^{\mathrm{an}}(R) R^{3/4}$.

\end{enumerate}
Adding Regions 1--4 yields $\frac{d}{du} \alpha_{1, u}^{\mathrm{an}}(R) \le C_5 \alpha_1^{\mathrm{an}}(R) R^{3/4}$ uniformly for $u \in [p, 1/2]$ and $R \in [R_1, L^{\mathrm{an}}(p)]$. Integrating over $[p, 1/2]$ gives
\begin{equation}
  \alpha_1^{\mathrm{an}}(R) - \alpha_{1, p}^{\mathrm{an}}(R) \le C_5 \left(\frac{1}{2} - p\right) R^{3/4} \alpha_1^{\mathrm{an}}(R).
\end{equation}
Theorem 1.2 supplies $(1/2 - p) L^{\mathrm{an}}(p)^{3/4} \le C_6$, so $c_0 := (2 C_5 C_6)^{-4/3} \in (0, 1)$ gives $\alpha_{1, p}^{\mathrm{an}}(R) \ge \frac{1}{2} \alpha_1^{\mathrm{an}}(R)$ on $[R_1, c_0 L^{\mathrm{an}}(p)]$. On $1 \le R \le R_1 / c_0$ (covering $R < R_1$ when $L^{\mathrm{an}}(p)$ is large as well as all $1 \le R \le L^{\mathrm{an}}(p)$ when $L^{\mathrm{an}}(p) < R_1 / c_0$), $\alpha_{1, p}^{\mathrm{an}}(R)$ stays uniformly positive for $p \in [1/4, 1/2)$, so enlarging the constant covers $[1, \max(R_1 / c_0, c_0 L^{\mathrm{an}}(p))]$. When $L^{\mathrm{an}}(p) \ge R_1 / c_0$ and $c_0 L^{\mathrm{an}}(p) < R \le L^{\mathrm{an}}(p)$, extending the black arm from $\partial B_{c_0 L^{\mathrm{an}}(p)}$ to $\partial B_R$ takes $O(\log(1/c_0))$ overlapping black crossings and circuits at scales $\le L^{\mathrm{an}}(p)$, each uniformly positive by \cite[Proposition 5.2]{Van19} (via complementary crossings at $1 - p$, concatenating smaller rectangles of scale $\le L^{\mathrm{an}}(p)$ if needed) and Harris--FKG; this gives $\alpha_{1, p}^{\mathrm{an}}(R) \ge c_7 \alpha_1^{\mathrm{an}}(R)$ for all $R \in [1, L^{\mathrm{an}}(p)]$.

For general $1 \le r \le R \le L^{\mathrm{an}}(p)$, adapt the critical one-arm upper quasi-multiplicativity proof of \cite[Subsection 3.1, pp. 17--18]{Van19} directly to $p \in [1/4, 1/2)$ on scales $\le L^{\mathrm{an}}(p)$. Apply the base-$4$ split screens $S_k^{\mathrm{in}}, S_k^{\mathrm{out}}$ of (2.4) at base radius $r$ under $\mathbb{P}_p$ to split $A_1(1, R)$ on $\{k^* = k\}$ into the inner screened arm (weight $1$ for $k = 0$ and $\le C_1 e^{-c_1 16^{k-1} r^2}$ for $k \ge 1$) times the independent outer screened arm $\alpha_{1, p}^{\mathrm{an}}(4^{k+1} r, R)$. The radius-shift ratio satisfies $\alpha_{1, p}^{\mathrm{an}}(4^{k+1} r, R) / \alpha_{1, p}^{\mathrm{an}}(r, R) \le C_9 4^{C_{10} k}$ by the subcritical lower gluing and polynomial lower bound proved in Corollary 2.3 (via Harris--FKG and dual RSW at $1 - p$ from \cite[Proposition 5.2]{Van19}). Summing over $k \ge 0$ gives $\alpha_{1, p}^{\mathrm{an}}(R) \le C_8 \alpha_{1, p}^{\mathrm{an}}(r) \alpha_{1, p}^{\mathrm{an}}(r, R)$, and substituting $\alpha_{1, p}^{\mathrm{an}}(R) \asymp \alpha_1^{\mathrm{an}}(R)$ together with critical quasi-multiplicativity yields $\alpha_{1, p}^{\mathrm{an}}(r, R) \ge c_8 \alpha_{1, p}^{\mathrm{an}}(R) / \alpha_{1, p}^{\mathrm{an}}(r) \asymp \alpha_1^{\mathrm{an}}(R) / \alpha_1^{\mathrm{an}}(r) \asymp \alpha_1^{\mathrm{an}}(r, R)$.
\end{proof}

\subsection{Proof of Theorem 1.3(b)--(e) (Classical Critical Exponents Without Annealed BK)}

\begin{proof}[Proof of Theorem 1.3(b) ($\beta = 5/36$ and supercritical spatial density)]
By Vanneuville's first scaling relation (2.7) (\cite[Theorem 1.11, eq. (1.3)]{Van19}), $\theta^{\mathrm{an}}(p) \asymp \alpha_1^{\mathrm{an}}(L^{\mathrm{an}}(p))$ for $p \in (1/2, 3/4]$. Substituting Theorem 1.1(a) ($\alpha_1^{\mathrm{an}}(R) = R^{-5/48 + o(1)}$) and Theorem 1.2 ($L^{\mathrm{an}}(p) \asymp (p - 1/2)^{-4/3}$) gives
\begin{equation}
\begin{gathered}
  \theta^{\mathrm{an}}(p) \asymp \left(p - \frac{1}{2}\right)^{\frac{4}{3} \cdot \frac{5}{48} + o(1)} = \left(p - \frac{1}{2}\right)^{5/36 + o(1)} \\
  \text{as } p \downarrow \frac{1}{2}.
\end{gathered}
\end{equation}
For the supercritical spatial density, let $p \in (1/2, 1]$. The case $p = 1$ ($\mathcal{C}_\infty = \mathbb{R}^2$) is trivial. When $p \in (1/2, 1)$, \cite[Theorem 1]{BR06} supplies an unbounded black cluster almost surely, while \cite[Theorem 2]{BR06} applied to subcritical white clusters at density $1 - p < 1/2$ (covering $\partial B_{2^k}$ by unit boxes) bounds the probability of a white crossing of $A(2^k, 2^{k+1})$ by $C 2^k e^{-c(1-p) 2^k}$, summable in $k$. Planar duality and Borel--Cantelli therefore yield arbitrarily large black circuits around $0$ almost surely, merging all unbounded black clusters into a unique cluster $\mathcal{C}_\infty$. Because the marked Poisson process $\omega = (\eta^+, \eta^-)$ is stationary and ergodic under translations $\tau_z$ ($z \in \mathbb{R}^2$), Birkhoff's multidimensional ergodic theorem applied to $u \mapsto \mathbf{1}_{\{u \in \mathcal{C}_\infty\}}$ gives
\[
  \lim_{L \to \infty} \frac{\mathrm{Area}(\mathcal{C}_\infty \cap B_L)}{4 L^2} = \mathbb{P}_p[0 \in \mathcal{C}_\infty] = \theta^{\mathrm{an}}(p) \qquad \mathbb{P}_p\text{-almost surely}.
\]
Disintegrating $\mathbb{P}_p$ over $\eta$ via Fubini's theorem shows that the limit holds $\mathbb{P}_p^\eta$-almost surely for $\mathbb{P}$-almost every $\eta$.
\end{proof}

\begin{proof}[Proof of Theorem 1.3(d) (Critical two-point connectivity, $\eta = 5/24$)]
Take $x \in \mathbb{R}^2$ with $r := \|x\|_2 \ge 2$. Since both $\mathbb{P}_{1/2}[0 \leftrightarrow x]$ and $\alpha_1^{\mathrm{an}}(r)^2$ stay bounded above and away from zero on $r \in [2, 32]$, we may assume $r > 32$.

\emph{Lower bound:} Put $s := r/4 > 8$ and intersect five increasing events: $E_0 := \{0 \leftrightarrow \partial B_s(0)\}$, $E_x := \{x \leftrightarrow \partial B_s(x)\}$, a black circuit $\mathrm{Circ}_0$ in $A(s/2, s)$ around $0$, a black circuit $\mathrm{Circ}_x$ in $x + A(s/2, s)$ around $x$, and a lengthwise black crossing $\mathrm{Cross}_{0,x}$ of the $5s \times (s/2)$ rectangle centered at $x/2$ along $[0, x]$. Because this rectangle extends $s/2$ past both $0$ and $x$ with width $s/2$, its transverse cross-sections at $0$ and $x$ sit inside $B_{s/2}(0)$ and $B_{s/2}(x)$. Planarity forces any lengthwise crossing to intersect both $\mathrm{Circ}_0$ and $\mathrm{Circ}_x$, linking $0$ to $x$. Harris--FKG, Tassion's RSW bound \cite[Theorem 3]{Tas16}, and quasi-multiplicativity (\cite[Proposition 1.6]{Van19}) give
\begin{equation}
  \mathbb{P}_{1/2}[0 \leftrightarrow x] \ge \mathbb{P}_{1/2}[E_0] \mathbb{P}_{1/2}[E_x] \mathbb{P}_{1/2}[\mathrm{Circ}_0] \mathbb{P}_{1/2}[\mathrm{Circ}_x] \mathbb{P}_{1/2}[\mathrm{Cross}_{0,x}] \ge c_1 \alpha_1^{\mathrm{an}}(r/4)^2 \ge c_2 \alpha_1^{\mathrm{an}}(r)^2,
\end{equation}
using $\mathbb{P}_{1/2}[E_0] = \mathbb{P}_{1/2}[E_x] \ge \mathbb{P}_{1/2}[B_1 \text{ all black}] \, \alpha_1^{\mathrm{an}}(s) \asymp \alpha_1^{\mathrm{an}}(s)$ via Harris--FKG.

\emph{Upper bound:} Apply Lemma 2.1 to the disjoint disks $U_0 := D_{r/4}(0)$ and $U_x := D_{r/4}(x)$ at mesh scale $s_0 := r / 20$. Their expansions $U_0^{++} = D_{0.475 r}(0)$ and $U_x^{++} = D_{0.475 r}(x)$ remain disjoint since $\|x\|_2 = r > 0.95 r$. Writing $W_0, W_x$ for their $3 s_0$-collars and $\mathcal{B}_x := \mathrm{Dense}(W_0; s_0)^c \cup \mathrm{Dense}(W_x; s_0)^c$, Lemma 2.1(a) gives $\mathbb{P}[\mathcal{B}_x] \le C_1 e^{-c_3 r^2}$, while Lemma 2.1(b) makes $\{0 \leftrightarrow \partial D_{r/4}(0)\}$ and $\{x \leftrightarrow \partial D_{r/4}(x)\}$ independent on $\mathcal{B}_x^c$. As $B_{r/6} \subset D_{r/4}$,
\begin{equation}
  \mathbb{P}_{1/2}[0 \leftrightarrow x] \le \mathbb{P}_{1/2}[0 \leftrightarrow \partial D_{r/4}(0)]^2 + \mathbb{P}[\mathcal{B}_x] \le \alpha_1^{\mathrm{an}}(r/6)^2 + C_1 e^{-c_3 r^2} \le C_2 \alpha_1^{\mathrm{an}}(r)^2,
\end{equation}
absorbing the exponential term via $\alpha_1^{\mathrm{an}}(r) \ge c r^{-C}$ (\cite[eq. (1.1)]{Van19}) and quasi-multiplicativity. Combining (4.11), (4.12), and Theorem 1.1(a) yields $\mathbb{P}_{1/2}[0 \leftrightarrow x] \asymp \alpha_1^{\mathrm{an}}(\|x\|_2)^2 = \|x\|_2^{-5/24 + o(1)}$.
\end{proof}

\begin{proof}[Proof of Theorem 1.3(c) (Subcritical susceptibility, $\gamma = 43/18$)]
Let $p \in [1/4, 1/2)$ and $L := L^{\mathrm{an}}(p)$; by Fubini's theorem, $\chi^{\mathrm{an}}(p) = \int_{\mathbb{R}^2} \mathbb{P}_p[0 \leftrightarrow x]\,dx$.

\emph{Lower bound:} Put $c_0 := 1/4$ (when $c_0 L \le 32$, uniform positivity of $\mathbb{P}_p[0 \leftrightarrow x]$ on $B_1$ suffices). For $c_0 L > 32$ and $x \in B_{c_0 L} \setminus B_{32}$ ($r = \|x\|_2$), every scale in the five-event Harris--FKG gluing of (4.11) is at most $L^{\mathrm{an}}(p)$, where near-critical RSW holds uniformly for black crossings by \cite[Proposition 5.2]{Van19} and black--white symmetry. Pairing this with Lemma 4.2 ($\alpha_{1, p}^{\mathrm{an}}(r/4) \asymp \alpha_1^{\mathrm{an}}(r)$) and uniform positivity on $B_{32}$ ($\alpha_1^{\mathrm{an}}(t) = 1$ for $t < 1$) gives $\mathbb{P}_p[0 \leftrightarrow x] \ge c_1 \alpha_1^{\mathrm{an}}(\|x\|_2)^2$ throughout $B_{c_0 L}$. Since $\alpha_1^{\mathrm{an}}(r) \ge \alpha_1^{\mathrm{an}}(L)$ for $r \le L$, integrating over $B_{c_0 L}$ yields
\begin{equation}
  \chi^{\mathrm{an}}(p) \ge \int_{B_{c_0 L}} c_1 \alpha_1^{\mathrm{an}}(\|x\|_2)^2\,dx \ge c_2 L^2 \alpha_1^{\mathrm{an}}(L)^2.
\end{equation}

\emph{Upper bound:} For $L < R_0$ (so $p \le p_0 < 1/2$ is bounded away from $1/2$), \cite[Theorem 2]{BR06} and monotonicity give $\chi^{\mathrm{an}}(p) \asymp \chi_{\mathrm{cell}}^{\mathrm{an}}(p) \asymp 1 \asymp L^2 \alpha_1^{\mathrm{an}}(L)^2$. Assume now $L \ge R_0$, and split the integral into $\|x\|_\infty \le 4L$ and $\|x\|_\infty > 4L$.
\begin{itemize}
\item \emph{Near range ($\|x\|_\infty \le 4L$):} By monotonicity ($p < 1/2$) and (4.12), $\mathbb{P}_p[0 \leftrightarrow x] \le \mathbb{P}_{1/2}[0 \leftrightarrow x] \le C_2 \alpha_1^{\mathrm{an}}(\|x\|_2)^2$ for $\|x\|_2 \ge 1$ (and $\le 1$ for $\|x\|_2 < 1$). Using Theorem 1.1(a) and quasi-multiplicativity for $1 \le r \le L$, we have $\alpha_1^{\mathrm{an}}(r) / \alpha_1^{\mathrm{an}}(L) \le C_3 / \alpha_1^{\mathrm{an}}(r, L) \le C_4 (L/r)^{1/2}$, while for $L < r \le 6L$, monotonicity gives $\alpha_1^{\mathrm{an}}(r) \le \alpha_1^{\mathrm{an}}(L)$. Integrating in polar coordinates gives
\begin{equation}
  \int_{B_{4L}} \mathbb{P}_p[0 \leftrightarrow x]\,dx \le \pi + C_5 \alpha_1^{\mathrm{an}}(L)^2 \left(\int_1^{L} r (L/r)\,dr + \int_L^{6L} r\,dr\right) \le C_6 L^2 \alpha_1^{\mathrm{an}}(L)^2.
\end{equation}
\item \emph{Far range ($\|x\|_\infty > 4L$):} Let $R := \|x\|_\infty > 4L$. Set $U_0 := D_{L/4}(0)$ and $U_x := D_{L/4}(x)$ with collar mesh $s_0 := L/20$, so $U_0^{++} = D_{0.475 L}(0)$ and $U_x^{++} = D_{0.475 L}(x)$ lie strictly inside $B_{L/2}(0)$ and $B_{L/2}(x)$ respectively. Let $\mathcal{B}_{0,x} := \mathrm{Dense}(W_0; s_0)^c \cup \mathrm{Dense}(W_x; s_0)^c$, which is measurable with respect to $\eta|_{B_{L/2}(0) \cup B_{L/2}(x)}$ and satisfies $\mathbb{P}[\mathcal{B}_{0,x}] \le C_7 e^{-c_4 L^2}$ by Lemma 2.1(a). For $R \ge 16 L$, let $\mathcal{P}_p(L, R - L)$ be the Peierls bad-circuit event from Proposition 4.1 (applicable since $L \ge R_0$) that there is no good primal circuit in the eroded subgraph of $\mathcal{L}(1 - p) = 2L\mathbb{Z}^2$ induced by primal vertices in $2L\mathbb{Z}^2 \cap A(3L, R - 3L)$ surrounding $B_{L}(0)$ (for $4L < R < 16 L$ we simply bound $\mathbb{P}_p[0 \leftrightarrow x] \le \mathbb{P}_{1/2}[0 \leftrightarrow x] \le C_2 \alpha_1^{\mathrm{an}}(L)^2$). For every edge $e = \{u, v\}$ in this subgraph, $3L \le \|u\|_\infty, \|v\|_\infty \le R - 3L$, so $Q_e^{(0.05 L)} \subset A(1.95 L, R - 1.95 L)$, which is strictly disjoint from $B_{L/2}(0) \cup B_{L/2}(x)$ (since $0.5 L < 1.95 L$ and $R - 1.95 L < R - 0.5 L$). Consequently, $\mathcal{P}_p(L, R - L)$ is strictly independent of $\omega|_{B_{L/2}(0) \cup B_{L/2}(x)}$, and therefore strictly independent of both $\mathcal{B}_{0,x}$ and the screened events $\{0 \leftrightarrow \partial D_{L/4}(0)\}$, $\{x \leftrightarrow \partial D_{L/4}(x)\}$. Moreover, $\{0 \leftrightarrow x\} \subset \mathcal{P}_p(L, R - L) \cap \{0 \leftrightarrow \partial D_{L/4}(0)\} \cap \{x \leftrightarrow \partial D_{L/4}(x)\}$, and the explicit good-circuit Peierls bound of Proposition 4.1 (with $r_1 = L, r_2 = R - L$, $r_1 \le r_2 / 2$, $r_2 - r_1 \ge 14 L$) gives $\mathbb{P}_p[\mathcal{P}_p(L, R - L)] \le C_8 \exp(-c_5 R / L)$ uniformly for all $R \ge 16 L$. Using exact independence of $\mathcal{P}_p(L, R - L)$ from $\omega|_{B_{L/2}(0) \cup B_{L/2}(x)}$ and Lemma 2.1(b) on $\mathcal{B}_{0,x}^c$, we obtain for all $R = \|x\|_\infty \ge 16 L$:
\begin{equation}
  \mathbb{P}_p[0 \leftrightarrow x] \le \Bigl(\alpha_{1, p}^{\mathrm{an}}(L/6)^2 + C_7 e^{-c_4 L^2}\Bigr) \, \mathbb{P}_p[\mathcal{P}_p(L, R - L)] \le C_9 \alpha_1^{\mathrm{an}}(L)^2 \exp\left(-c_5 \frac{R}{L}\right).
\end{equation}
\end{itemize}
Integrating (4.15) over all $x$ with $\|x\|_\infty \ge 16 L$ (and adding $4L < \|x\|_\infty < 16 L$) yields
\begin{equation}
  \int_{\|x\|_\infty > 4L} \mathbb{P}_p[0 \leftrightarrow x]\,dx \le C_{10} L^2 \alpha_1^{\mathrm{an}}(L)^2.
\end{equation}

Combining (4.13), (4.14), and (4.16) gives $\chi^{\mathrm{an}}(p) \asymp L^{\mathrm{an}}(p)^2 \alpha_1^{\mathrm{an}}(L^{\mathrm{an}}(p))^2$. Substituting Theorems 1.1(a) and 1.2 yields
\begin{equation}
\begin{gathered}
  \chi^{\mathrm{an}}(p) = \left(\frac{1}{2} - p\right)^{-\frac{4}{3}\left(2 - \frac{5}{24}\right) + o(1)} = \left(\frac{1}{2} - p\right)^{-43/18 + o(1)} \\
  \text{as } p \uparrow \frac{1}{2}.
\end{gathered}
\end{equation}

\emph{Equivalence with cell-count susceptibility $\chi_{\mathrm{cell}}^{\mathrm{an}}(p)$:} By the Mecke formula for the intensity-$p$ black Poisson process $\eta^+$ (independent of the intensity-$(1-p)$ white process $\eta^-$),
\begin{equation}
  \chi_{\mathrm{cell}}^{\mathrm{an}}(p) = \mathbb{E}_p\bigl[|\eta^+ \cap \mathcal{C}(0)|\bigr] = p \int_{\mathbb{R}^2} \mathbb{P}_p\bigl[0 \leftrightarrow x \text{ in } \omega \cup \{x_{\mathrm{black}}\}\bigr]\,dx,
\end{equation}
where $\omega \cup \{x_{\mathrm{black}}\}$ adds a deterministic black seed at $x$. Inserting one black seed only enlarges the black region (monotonicity in $\eta^+$), so $\mathbb{P}_p[0 \leftrightarrow x \text{ in } \omega \cup \{x_{\mathrm{black}}\}] \ge \mathbb{P}_p[0 \leftrightarrow x]$, giving $\chi_{\mathrm{cell}}^{\mathrm{an}}(p) \ge p \chi^{\mathrm{an}}(p) \ge \frac{1}{4}\chi^{\mathrm{an}}(p)$. For the matching upper bound (assuming $L \ge R_0$, as $L < R_0$ is immediate from \cite[Theorem 2]{BR06}), for $\|x\|_\infty \ge 64$, set $r_0 := \min(\|x\|_2 / 4, L/4) \ge 16$. Take the origin disk $D_{r_0}(0)$ screened via Lemma 2.1 at collar scale $r_0 / 5$ to $D_{1.9 r_0}(0)$, and isolate the inserted point $x_{\mathrm{black}}$ via Corollary 2.3 at radius $r_0$ inside $D_{2 r_0}(x)$: note $D_{1.9 r_0}(0)$ and $D_{2 r_0}(x)$ are strictly disjoint since $\|x\|_2 \ge 4 r_0$, and for $\|x\|_\infty \ge 16 L$ both are strictly disjoint from $\mathcal{P}_p(L, R - L)$ (supported in $A(1.95 L, R - 1.95 L)$ since $2 r_0 = L/2 < 1.95 L$). Combining Lemma 2.1, Corollary 2.3, and the independent Peierls factor $\mathbb{P}_p[\mathcal{P}_p(L, R - L)]$ yields $\mathbb{P}_p[0 \leftrightarrow x \text{ in } \omega \cup \{x_{\mathrm{black}}\}] \le C_{11} \alpha_1^{\mathrm{an}}(\|x\|_2 \wedge L)^2 \exp(-c_5 \|x\|_\infty / L)$ for all $\|x\|_\infty \ge 64$, integrating to $\chi_{\mathrm{cell}}^{\mathrm{an}}(p) \le C_{12} L^2 \alpha_1^{\mathrm{an}}(L)^2 \asymp \chi^{\mathrm{an}}(p)$.
\end{proof}

\begin{proof}[Proof of Theorem 1.3(e)]

\emph{Upper bound on cluster volume tails (first-moment Markov).} For any $R \ge 2$, let $Y_R := \mathrm{Area}(\mathcal{C}(0) \cap B_R)$. Integrating (4.12) over $B_R$ (just as in (4.14)) gives
\begin{equation}
  \mathbb{E}_{1/2}[Y_R] = \int_{B_R} \mathbb{P}_{1/2}[0 \leftrightarrow x]\,dx \le C_1 R^2 \alpha_1^{\mathrm{an}}(R)^2.
\end{equation}
Whenever $\mathrm{Area}(\mathcal{C}(0)) \ge n$, either $0 \leftrightarrow \partial B_R$ or $\mathcal{C}(0) \subset B_R$ with $Y_R \ge n$. Markov's inequality therefore gives
\begin{equation}
  \mathbb{P}_{1/2}[\mathrm{Area}(\mathcal{C}(0)) \ge n] \le \alpha_1^{\mathrm{an}}(R) + \frac{\mathbb{E}_{1/2}[Y_R]}{n} \le \alpha_1^{\mathrm{an}}(R) + C_1 \frac{R^2 \alpha_1^{\mathrm{an}}(R)^2}{n}.
\end{equation}
Taking $R := n^{48/91}$ (where $R^2 \alpha_1^{\mathrm{an}}(R) = n^{1 + o(1)}$ and $\alpha_1^{\mathrm{an}}(R) = n^{-5/91 + o(1)}$ by Theorem 1.1(a)) yields $\mathbb{P}_{1/2}[\mathrm{Area}(\mathcal{C}(0)) \ge n] \le n^{-5/91 + o(1)}$. By Mecke's formula (4.18) at $p = 1/2$ and Corollary 2.3 ($\mathbb{E}_{1/2}[|\eta^+ \cap \mathcal{C}(0) \cap B_R|] \le C_1' R^2 \alpha_1^{\mathrm{an}}(R)^2$), the same Markov bound gives $\mathbb{P}_{1/2}[N(\mathcal{C}(0)) \ge n] \le n^{-5/91 + o(1)}$.

The identical argument with a deterministic black seed $0_{\mathrm{black}}$ inserted at the origin also gives the Palm tail. Corollary 2.3 bounds $\mathbb{P}_{1/2}[0 \leftrightarrow \partial B_R \text{ in } \omega \cup \{0_{\mathrm{black}}\}] \le C \alpha_1^{\mathrm{an}}(R)$, while Mecke's formula for a second insertion $x_{\mathrm{black}}$ paired with Corollary 2.3 around both $0_{\mathrm{black}}$ and $x_{\mathrm{black}}$ (radius $\|x\|_2 / 5$ for $\|x\|_2 \ge 80$, keeping the doubled disks $D_{2\|x\|_2/5}(0)$ and $D_{2\|x\|_2/5}(x)$ disjoint, and bounding by $1$ for $\|x\|_2 < 80$) gives $\mathbb{E}_{1/2}[|\eta^+ \cap \mathcal{C}_{\omega \cup \{0_{\mathrm{black}}\}}(0) \cap B_R|] \le 1 + C_1'' R^2 \alpha_1^{\mathrm{an}}(R)^2$. Hence
\begin{equation}
  \mathbb{P}_{1/2}\bigl[N(\mathcal{C}(0)) \ge n \text{ in } \omega \cup \{0_{\mathrm{black}}\}\bigr] \le n^{-5/91 + o(1)} \qquad \text{as } n \to \infty.
\end{equation}

\emph{Lower bound on $\mathbb{P}_{1/2}[\mathrm{Area}(\mathcal{C}(0)) \ge n]$ and $\mathbb{P}_{1/2}[N(\mathcal{C}(0)) \ge n]$ (Conditional Paley--Zygmund via Three-Ball Screened Second Moment).} Fix $R \ge 64$ and let $E_R := \{0 \leftrightarrow \partial B_R\}$. Since $\{0 \leftrightarrow \partial B_R\} \subseteq A_1(1, R)$ and $\{B_1 \text{ all black}\} \cap A_1(1, R) \subseteq E_R$, Harris--FKG gives $c_0 \alpha_1^{\mathrm{an}}(R) \le \mathbb{P}_{1/2}[E_R] \le \alpha_1^{\mathrm{an}}(R)$ with $c_0 := \mathbb{P}_{1/2}[B_1 \text{ all black}] > 0$, i.e. $\mathbb{P}_{1/2}[E_R] \asymp \alpha_1^{\mathrm{an}}(R)$. For every $x \in B_{R/2}$, consider the three increasing events $E_R = \{0 \leftrightarrow \partial B_R \text{ in } B_R\}$, $\{x \leftrightarrow \partial B_R \text{ in } B_R\}$, and a single shared black circuit $\mathrm{Circ}(R/2, 3R/4)$ strictly inside $B_R$ surrounding $B_{R/2}$. Whenever all three events hold, both paths from $0$ and $x$ to $\partial B_R$ intersect the circuit inside $B_R$, forcing $\{0 \leftrightarrow x \text{ in } B_R\} \cap E_R$. By Harris--FKG, Tassion's RSW bound \cite[Theorem 3]{Tas16}, and quasi-multiplicativity,
\begin{equation}
\begin{gathered}
  \mathbb{P}_{1/2}\bigl[\{0 \leftrightarrow x \text{ in } B_R\} \cap E_R\bigr] \ge c_1 \alpha_1^{\mathrm{an}}(R) \alpha_1^{\mathrm{an}}(R/2) \ge c_2 \alpha_1^{\mathrm{an}}(R)^2 \\
  \forall x \in B_{R/2}.
\end{gathered}
\end{equation}
Integrating (4.22) over $B_{R/2}$ and dividing by $\mathbb{P}_{1/2}[E_R] \asymp \alpha_1^{\mathrm{an}}(R)$ yields the conditional first-moment lower bound
\begin{equation}
  \mathbb{E}_{1/2}[Y_R \mid E_R] \ge c_3 R^2 \alpha_1^{\mathrm{an}}(R).
\end{equation}
To bound $\mathbb{E}_{1/2}[Y_R^2] = \iint_{B_R^2} \mathbb{P}_{1/2}[0 \leftrightarrow x,\; 0 \leftrightarrow y]\,dx\,dy$, fix any $x, y \in B_R$ and order the pairwise Euclidean distances among $\{0, x, y\}$ as $d_1 \le d_2 \le d_3$ (so $d_2 \le d_3 \le d_1 + d_2 \le 2 d_2$). Let $\{u, v\}$ be a closest pair ($\|u - v\|_2 = d_1$) and $w$ the third point (so $\|w - u\|_2 \ge d_2$ and $\|w - v\|_2 \ge d_2$).
\begin{itemize}
\item If $d_2 \le 64$, or if $d_2 > 64$ and $d_1 \le \max(16, (\log(d_2 + 16))^2)$, bound trivially by
\begin{equation}
  \mathbb{P}_{1/2}[0 \leftrightarrow x,\; 0 \leftrightarrow y] \le 1.
\end{equation}
\item If $d_2 > 64$ and $d_1 > \max(16, (\log(d_2 + 16))^2)$ with $d_2 \le 24 d_1$, apply Lemma 2.1 to the three pairwise disjoint disks $D_{d_1/4}(0), D_{d_1/4}(x), D_{d_1/4}(y)$ at mesh scale $s_1 = d_1/20$: their $4.5 s_1$-expansions have radius $0.475 d_1$ and are pairwise disjoint, giving
\begin{equation}
  \mathbb{P}_{1/2}[0 \leftrightarrow x,\; 0 \leftrightarrow y] \le \alpha_1^{\mathrm{an}}(d_1/6)^3 + C_3 e^{-c_3 d_1^2} \le C_4 \alpha_1^{\mathrm{an}}(d_1) \alpha_1^{\mathrm{an}}(d_2)^2.
\end{equation}
\item If $d_1 > \max(16, (\log(d_2 + 16))^2)$ and $d_2 > 24 d_1$, screen four disjoint regions via Lemma 2.1: $U_1 := D_{d_1/4}(u)$ and $U_2 := D_{d_1/4}(v)$ at mesh $s_1 = d_1/20$ (giving disjoint $U_1^{++} \subset D_{0.475 d_1}(u)$ and $U_2^{++} \subset D_{0.475 d_1}(v)$ inside $D_{1.5 d_1}(u)$); $U_3 := A^\circ(3 d_1, d_2/4) + u$ with inner mesh $s_1' = d_1/10$ and outer mesh $s_2 = d_2/20$ (so $U_3^{++} \subset A^\circ(2.55 d_1, 0.475 d_2) + u$, applying Lemma 2.1(b) to each boundary component separately); and $U_4 := D_{d_2/4}(w)$ at mesh $s_2 = d_2/20$ ($U_4^{++} = D_{0.475 d_2}(w)$ disjoint from $U_3^{++}$ since $\|w - u\|_2 \ge d_2 > 0.95 d_2$). Because $d_1 > (\log(d_2 + 16))^2$, the combined screen failure probability is at most $C_5(e^{-c_4 d_1^2} + e^{-c_4 d_2^2}) \le C_5' \exp(-c_4 (\log(d_2 + 16))^4) \le C_5'' \alpha_1^{\mathrm{an}}(d_1) \alpha_1^{\mathrm{an}}(d_2)^2$ by \cite[eq. (1.1)]{Van19}. Lemma 2.1(b) and quasi-multiplicativity then yield
\begin{equation}
\begin{aligned}
  \mathbb{P}_{1/2}[0 \leftrightarrow x,\; 0 \leftrightarrow y]
  &\le \alpha_1^{\mathrm{an}}(d_1/6)^2 \alpha_1^{\mathrm{an}}(3 d_1, d_2/6) \alpha_1^{\mathrm{an}}(d_2/6) + C_5(e^{-c_4 d_1^2} + e^{-c_4 d_2^2}) \\
  &\le C_6 \alpha_1^{\mathrm{an}}(d_1) \alpha_1^{\mathrm{an}}(d_2)^2.
\end{aligned}
\end{equation}

\end{itemize}
Integrating (4.24)--(4.26) over $(x, y) \in B_R^2$ across the three choices of closest pair $\{0, x\}$, $\{0, y\}$, $\{x, y\}$ (with $d_2 \le 2\sqrt{2} R < 3R$, the small-$d_1$ region $d_1 \le \max(16, (\log(d_2 + 16))^2)$ contributing volume $\le C_6' R^2 (\log(R + 16))^4 \ll R^{177/48 + o(1)} = R^4 \alpha_1^{\mathrm{an}}(R)^3$, and the main region giving $\int_1^{3R} r \alpha_1^{\mathrm{an}}(r)^2 (\int_0^r t \alpha_1^{\mathrm{an}}(t)\,dt)\,dr \asymp R^4 \alpha_1^{\mathrm{an}}(R)^3$ by (4.14)) produces
\begin{equation}
  \mathbb{E}_{1/2}[Y_R^2] \le C_7 R^4 \alpha_1^{\mathrm{an}}(R)^3 \implies \mathbb{E}_{1/2}[Y_R^2 \mid E_R] \le \frac{\mathbb{E}_{1/2}[Y_R^2]}{\mathbb{P}_{1/2}[E_R]} \le C_7' R^4 \alpha_1^{\mathrm{an}}(R)^2.
\end{equation}
Paley--Zygmund for $Y_R$ under $\mathbb{P}_{1/2}[\cdot \mid E_R]$, using (4.23) and (4.27), yields
\begin{equation}
  \mathbb{P}_{1/2}\Bigl[Y_R \ge \tfrac{1}{2} c_3 R^2 \alpha_1^{\mathrm{an}}(R) \;\Big|\; E_R\Bigr] \ge \frac{\mathbb{E}_{1/2}[Y_R \mid E_R]^2}{4 \mathbb{E}_{1/2}[Y_R^2 \mid E_R]} \ge \frac{c_3^2}{4 C_7'} =: c_* > 0,
\end{equation}
so $\mathbb{P}_{1/2}[\mathrm{Area}(\mathcal{C}(0)) \ge \frac{1}{2} c_3 R^2 \alpha_1^{\mathrm{an}}(R)] \ge c_0 c_* \alpha_1^{\mathrm{an}}(R)$. Given $\varepsilon > 0$ and large $n$, putting $R := n^{48/91 + \varepsilon}$ makes $\frac{1}{2} c_3 R^2 \alpha_1^{\mathrm{an}}(R) \ge n$ and gives $\mathbb{P}_{1/2}[\mathrm{Area}(\mathcal{C}(0)) \ge n] \ge c_0 c_* \alpha_1^{\mathrm{an}}(R) = n^{-5/91 - O(\varepsilon)}$, proving the area tail in (1.11).

Turning to the cell count $Z_R := |\eta^+ \cap \mathcal{C}(0) \cap B_R|$, Mecke's formula and monotonicity under inserting $x_{\mathrm{black}}$ give $\mathbb{E}_{1/2}[Z_R \mathbf{1}_{E_R}] \ge \frac{1}{2} \mathbb{E}_{1/2}[Y_R \mathbf{1}_{E_R}] \ge \frac{1}{2} c_3 c_0 R^2 \alpha_1^{\mathrm{an}}(R)^2$. For the second factorial moment $\mathbb{E}_{1/2}[Z_R(Z_R - 1)] = \frac{1}{4}\iint_{B_R^2} \mathbb{P}_{1/2}[0 \leftrightarrow x, 0 \leftrightarrow y \text{ in } \omega \cup \{x_b, y_b\}]\,dx\,dy$, bound the close-pair strip $d_1 \le \max(128, (\log(d_2 + 16))^2)$ by $1$ (contributing $O(R^2 (\log R)^4) \ll R^4 \alpha_1^{\mathrm{an}}(R)^3$). Elsewhere, isolate $x_b$ and $y_b$ via Corollary 2.3 at radius $d_1/8$ (keeping $D_{d_1/4}(x)$ and $D_{d_1/4}(y)$ disjoint from one another, $D_{d_1/4}(0)$, and $U_3$) or $d_2/8$ for $w$, recovering the bound $C_6' \alpha_1^{\mathrm{an}}(d_1) \alpha_1^{\mathrm{an}}(d_2)^2$ and thus $\mathbb{E}_{1/2}[Z_R(Z_R - 1)] \le C_7'' R^4 \alpha_1^{\mathrm{an}}(R)^3$. Conditional Paley--Zygmund on $Z_R$ given $E_R$ then gives $\mathbb{P}_{1/2}[N(\mathcal{C}(0)) \ge n] \ge n^{-5/91 - o(1)}$, finishing (1.11).

\emph{Largest critical cluster $M_R$ and $M_R^{\mathrm{cell}}$ in $B_R$ (eq. (1.12)).} Fix $\varepsilon \in (0, 1/4)$ (larger $\varepsilon$ follow by monotonicity).
\begin{itemize}
\item \emph{Upper bound:} Set $n := R^{91/48 + \varepsilon}$ and let $T_n := \int_{B_R} \mathbf{1}_{\{\mathrm{Area}(\mathcal{C}(x)) \ge n\}}\,dx$. On $\{M_R \ge n\}$, the maximal cluster itself contributes at least $n$ to $T_n$, so by Markov's inequality and (1.11),
\begin{equation}
  \mathbb{P}_{1/2}[M_R \ge n] \le \mathbb{P}_{1/2}[T_n \ge n] \le \frac{4 R^2 \, \mathbb{P}_{1/2}[\mathrm{Area}(\mathcal{C}(0)) \ge n]}{n} \le 4 R^2 n^{-96/91 + o(1)} = 4 R^{-\frac{96}{91}\varepsilon + o(1)} \longrightarrow 0.
\end{equation}
\end{itemize}
For $M_R^{\mathrm{cell}}$, setting $T_n^{\mathrm{cell}} := \sum_{x \in \eta^+ \cap B_R} \mathbf{1}_{\{N(\mathcal{C}(x)) \ge n\}}$, Mecke's formula and the Palm tail (4.21) give
\begin{equation}
  \mathbb{P}_{1/2}[M_R^{\mathrm{cell}} \ge n] \le \frac{\mathbb{E}_{1/2}[T_n^{\mathrm{cell}}]}{n} = \frac{2 R^2 \, \mathbb{P}_{1/2}[N(\mathcal{C}(0)) \ge n \text{ in } \omega \cup \{0_{\mathrm{black}}\}]}{n} \le 2 R^2 n^{-96/91 + o(1)} \longrightarrow 0.
\end{equation}
\begin{itemize}
\item \emph{Lower bound:} First consider a single box $B_r$ ($r \ge 64$) and let $V_r := \mathrm{Area}(\{x \in B_{r/4} : x \leftrightarrow \partial B_{r/2}\})$. By Tassion RSW, $\mathbb{E}_{1/2}[V_r] \ge c_4 r^2 \alpha_1^{\mathrm{an}}(r)$. For $x, y \in B_{r/4}$ at Euclidean distance $d = \|x - y\|_2$: if $d \le \max(16, (\log(r + 16))^2)$, bound $\mathbb{P}_{1/2}[x \leftrightarrow \partial B_{r/2}, y \leftrightarrow \partial B_{r/2}] \le \mathbb{P}_{1/2}[x \leftrightarrow \partial B_{r/2}] \le \alpha_1^{\mathrm{an}}(r/4)$; if $\max(16, (\log(r + 16))^2) < d < r/16$, apply Lemma 2.1 to the three disjoint regions $D_{d/4}(x)$, $D_{d/4}(y)$ (collar scale $d/20$) and $A^\circ(3d, r/4) + x$ (inner collar scale $d/10$, outer scale $r/20$, where $e^{-c d^2} \le C \alpha_1^{\mathrm{an}}(d) \alpha_1^{\mathrm{an}}(r)$); if $d \ge r/16$, apply Lemma 2.1 to the two disjoint disks $D_{r/64}(x)$ and $D_{r/64}(y)$ (collar scale $r/320$). This yields
\begin{equation}
  \mathbb{P}_{1/2}[x \leftrightarrow \partial B_{r/2},\; y \leftrightarrow \partial B_{r/2}] \le \begin{cases} \alpha_1^{\mathrm{an}}(r/4), & d \le \max(16, (\log(r + 16))^2), \\ C_8 \alpha_1^{\mathrm{an}}(d) \alpha_1^{\mathrm{an}}(r) + C_8 \alpha_1^{\mathrm{an}}(r)^2, & d > \max(16, (\log(r + 16))^2). \end{cases}
\end{equation}
\end{itemize}
Integrating (4.31) over $B_{r/4}^2$ (noting that the small-$d$ region contributes at most $C_8' r^2 (\log(r+16))^4 \alpha_1^{\mathrm{an}}(r) \le C_8'' r^4 \alpha_1^{\mathrm{an}}(r)^2$) gives $\mathbb{E}_{1/2}[V_r^2] \le C_9 r^4 \alpha_1^{\mathrm{an}}(r)^2$, so Paley--Zygmund yields $\mathbb{P}_{1/2}[V_r \ge \frac{1}{2} c_4 r^2 \alpha_1^{\mathrm{an}}(r)] \ge c_4^2 / (4 C_9) =: c_5 > 0$. On the increasing event $\mathrm{Circ}(r/4, r/2)$ (probability $\ge c_6 > 0$ by Tassion RSW), all points in $\{x \in B_{r/4} : x \leftrightarrow \partial B_{r/2}\}$ belong to a single black connected component $\mathcal{C}(\Gamma)$ inside $B_{r/2}$, so Harris--FKG gives
\begin{equation}
  \mathbb{P}_{1/2}\bigl[\mathrm{Area}(\mathcal{C}_{B_{r/2}}(\Gamma)) \ge \tfrac{1}{2} c_4 r^2 \alpha_1^{\mathrm{an}}(r)\bigr] \ge c_5 c_6 =: p_* > 0.
\end{equation}
Take $K := \lfloor R^{\varepsilon / 4} \rfloor$ and $r := \lfloor R / (4 K) \rfloor$, and arrange $K^2$ disjoint boxes $Q_j = z_j + B_{r/2}$ inside $B_R$ at pairwise separation $\ge 2r$. Recall the mesh event $\mathcal{G}_{\mathrm{mesh}}(R)$ from Lemma 4.2: every cell meeting $B_R$ has diameter $\le K_0 \sqrt{\log R}$ (area $\le C_0' \log R$), with $\mathbb{P}[\mathcal{G}_{\mathrm{mesh}}(R)^c] \le C R^{-10}$. For each $j = 1, \dots, K^2$, set $E_j := \{V_{Q_j} \ge \frac{1}{2} c_4 r^2 \alpha_1^{\mathrm{an}}(r)\} \cap \mathrm{Circ}(z_j; r/4, r/2)$, so $\mathbb{P}_{1/2}[E_j] \ge p_*$ by (4.32).

On $E_j \cap \mathcal{G}_{\mathrm{mesh}}(R)$, once $R$ is large enough that $K_0 \sqrt{\log R} < r/8$, every cell hitting $z_j + B_{r/4}$ stays inside $Q_j \subset B_R$. The single cluster $\mathcal{C}_{Q_j}(\Gamma)$ in $Q_j$ thus has area $\ge \frac{1}{2} c_4 r^2 \alpha_1^{\mathrm{an}}(r)$ and lies in a connected component of $\mathcal{B}(\omega) \cap B_R$. Screening each $Q_j$ via Lemma 2.1 at collar mesh $s_r = r/20$ makes the $K^2$ screened events mutually independent, each of probability $\ge p_* - C_{10} e^{-c_7 r^2} \ge p_*/2$ for large $R$. Since $\frac{1}{2} c_4 r^2 \alpha_1^{\mathrm{an}}(r) = R^{91/48 - \frac{91}{192}\varepsilon + o(1)} \ge R^{91/48 - \varepsilon}$,
\begin{equation}
  \mathbb{P}_{1/2}\bigl[M_R < R^{91/48 - \varepsilon}\bigr] \le (1 - p_*/2)^{K^2} + C_{10} K^2 e^{-c_7 r^2} + C R^{-10} \longrightarrow 0 \qquad \text{as } R \to \infty.
\end{equation}

Now invoke (4.33) with $\varepsilon/2$ in place of $\varepsilon$. On $\mathcal{G}_{\mathrm{mesh}}(R)$, every cell hitting $B_R$ has diameter $\le K_0 \sqrt{\log R}$ and area $\le C_0' \log R$. Any part of a cluster in $\mathcal{B}(\omega) \cap B_R$ coming from nuclei outside $B_R$ stays within distance $K_0 \sqrt{\log R}$ of $\partial B_R$ (total area $\le C_0'' R \sqrt{\log R}$), whereas cells with nuclei inside $B_R$ stay connected inside $B_R$ to their nuclei by convexity. Therefore
\[
  M_R \le C_0' \log R \cdot M_R^{\mathrm{cell}} + C_0'' R \sqrt{\log R} \qquad \text{on } \mathcal{G}_{\mathrm{mesh}}(R).
\]
On $\{M_R \ge R^{91/48 - \varepsilon/2}\} \cap \mathcal{G}_{\mathrm{mesh}}(R)$, because $R^{91/48 - \varepsilon/2} \gg R \sqrt{\log R}$ for small $\varepsilon$, we get $M_R^{\mathrm{cell}} \ge (M_R - C_0'' R \sqrt{\log R}) / (C_0' \log R) \ge R^{91/48 - \varepsilon}$ for large $R$, yielding $\mathbb{P}_{1/2}[M_R^{\mathrm{cell}} < R^{91/48 - \varepsilon}] \to 0$ and finishing Theorem 1.3.
\end{proof}

\section{Sharp Noise Sensitivity and Dynamical Exceptional Times (Proof of Theorem 1.4)}

We prove Theorem 1.4 here, establishing the sharp noise-sensitivity scale $t_n \asymp n^{-3/4}$ with no subpolynomial correction for frozen dynamical Voronoi percolation, the exact dimension $\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{froz}}) = 31/36$ almost surely, and the bound $\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{mix}}) \ge 31/36$ almost surely for mixed color-resampling and planar L\'evy dynamics.

Working at $p = 1/2$, we adopt the dynamical setup of \cite[Subsection 1.1]{Van21}. In the frozen process $(\omega^{\mathrm{froz}}(t))_{t \ge 0}$, the intensity-$1$ Poisson configuration $\eta$ stays fixed while each site $x \in \eta$ independently resamples its color uniformly in $\{-1, +1\}$ at rate $1$ (flipping color at rate $1/2$). In the mixed process $(\omega^{\mathrm{mix}}(t))_{t \ge 0}$ of \cite[Theorem 1.3]{Van21}, points move independently as planar L\'evy processes of law $\mu$ while still resampling colors at rate $1$. Following \cite[Footnote 1 and Appendix C]{Van21}, Voronoi cells are closed sets, so boundary points shared by black and white cells belong to both.

\subsection{Sharp Noise Sensitivity at \texorpdfstring{$t_n \asymp n^{-3/4}$}{tn asymp n-3/4}}

Combining the pivotal amplitude of \cite{Ope26c} with the spectral sensitivity criterion of \cite{Van21} removes all subpolynomial error from the square-crossing decorrelation threshold.

\begin{lemma}[{Sharp four-arm pivotal scale without subpolynomial error}]
For critical planar Poisson--Voronoi percolation at intensity $1$, the canonical \cite[Definition 1.5]{Van19} alternating four-arm probability $v_4(n) := v_4(1, n)$ satisfies
\begin{equation}
  n^2 v_4(n) \asymp n^{3/4} \qquad (n \ge 2).
\end{equation}

\end{lemma}

\begin{proof}
Because \cite{Ope26a} establishes Cardy's formula in every bounded Jordan quadrilateral for critical planar Poisson--Voronoi percolation, Assumption 1.1 of \cite{Ope26c} holds. Write $\mathbb{E} N_\varepsilon$ for the expected number of color-pivotal sites for the left-to-right crossing of the unit square at intensity $m_\varepsilon = \varepsilon^{-2}$, $S_\varepsilon$ for the probability that a seed inserted at the center of $Q_0 = [-1, 1] \times [-1/2, 1/2]$ is color-pivotal for its left-to-right crossing at intensity $\varepsilon^{-2}$, and put $q_\varepsilon := (\mathbb{E} N_\varepsilon(Q_0))^{-1}$ and $f(R) := S_{1/R}$ as in \cite[Section 2.3]{Ope26c}. By \cite[Theorem 1.2]{Ope26c}, there exists $c_V \in (0, \infty)$ such that
\begin{equation}
  \lim_{\varepsilon \downarrow 0} \varepsilon^{3/4} \mathbb{E} N_\varepsilon = c_V.
\end{equation}
Furthermore, \cite[Proposition 2.3 and eq. (7.14)]{Ope26c} give constants $c, B, a \in (0, \infty)$ with $m_\varepsilon q_\varepsilon S_\varepsilon \to c$, $q_\varepsilon \mathbb{E} N_\varepsilon \to B$, and $R^{5/4} f(R) \to a$ as $\varepsilon \downarrow 0$ and $R \to \infty$ (equivalently $n^2 f(n) = m_{1/n} S_{1/n} \sim \frac{c \, c_V}{B} n^{3/4}$):
\begin{equation}
  n^2 f(n) = m_{1/n} S_{1/n} \sim a \, n^{3/4} \qquad (n \to \infty).
\end{equation}
By Section 4.1 (equation (4.1)), $v_4(n) \asymp A(b_*, n) \asymp f(n)$ uniformly for $n \ge 2 b_*$, and the finitely many indices $2 \le n < 2 b_*$ are positive and bounded. Together with (5.3), this yields (5.1).
\end{proof}

\begin{proof}[Proof of Theorem 1.4(a) (Sharp noise sensitivity and noise stability)]
Let $g_n$ be the indicator of a left-to-right black crossing of $[0, n]^2$ at intensity $1$. When $t_n n^{3/4} \to +\infty$, Lemma 5.1 gives $t_n n^2 v_4(n) \asymp t_n n^{3/4} \to +\infty$, so \cite[Theorem 1.7]{Van21} directly yields $\lim_{n \to \infty} \operatorname{Cov}(g_n(\omega^{\mathrm{froz}}(0)), g_n(\omega^{\mathrm{froz}}(t_n))) = 0$.

When $t_n n^{3/4} \to 0$, write $N_{\mathrm{piv}}([0, n]^2)$ for the number of color-pivotal sites of $\eta$ for the crossing of $[0, n]^2$. Given $\eta$, almost surely only finitely many cells hit $[0, n]^2$ and no two flip simultaneously. Hence $g_n(\omega^{\mathrm{froz}}(0)) \neq g_n(\omega^{\mathrm{froz}}(t_n))$ forces some time $s \in (0, t_n]$ at which a site currently pivotal for $[0, n]^2$ flips color. By stationarity, rate-$1/2$ color flips, Poisson scaling ($\mathbb{E}[N_{\mathrm{piv}}([0, n]^2)] = \mathbb{E} N_{1/n}$), and (5.2), the expected number of pivotal flips during $[0, t_n]$ is $\frac{t_n}{2} \mathbb{E}[N_{\mathrm{piv}}([0, n]^2)] = \frac{t_n}{2} \mathbb{E} N_{1/n} = O(t_n n^{3/4}) \to 0$. Markov's inequality gives $\mathbb{P}[g_n(\omega^{\mathrm{froz}}(0)) \neq g_n(\omega^{\mathrm{froz}}(t_n))] \to 0$; since $\mathbb{E}[g_n(\omega^{\mathrm{froz}}(0))] = 1/2$ by self-duality, $\operatorname{Cov}(g_n(\omega^{\mathrm{froz}}(0)), g_n(\omega^{\mathrm{froz}}(t_n))) = \frac{1}{4} - \frac{1}{2}\mathbb{P}[g_n(\omega^{\mathrm{froz}}(0)) \neq g_n(\omega^{\mathrm{froz}}(t_n))] \to \frac{1}{4}$, proving Theorem 1.4(a).
\end{proof}

\subsection{Lower Bound \texorpdfstring{$\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{froz}}) \ge 31/36$}{dimmathcalH(mathcalEmathrmfroz) ge 31/36} and \texorpdfstring{$\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{mix}}) \ge 31/36$}{dimmathcalH(mathcalEmathrmmix) ge 31/36} Almost Surely}

We now establish the sharp Hausdorff dimension lower bound $31/36$ simultaneously for frozen dynamics and for mixed color-resampling plus arbitrary planar L\'evy dynamics, using Frostman's energy method on the annealed spectral sample of \cite{Van21} together with the sharp exponents from Theorem 1.1 and Lemma 5.1.

For each $R \ge 1$, let $f_R := \mathbf{1}_{A_1(1, R)}$ be the indicator of a black path joining $B_1$ to $\partial B_R$. Under the frozen or mixed dynamical process $(\omega(t))_{t \ge 0}$, define the random set of times
\begin{equation}
  T_R := \{t \in [0, 1] : f_R(\omega(t)) = 1\},
\end{equation}
its closure $\overline{T_R} \subseteq [0, 1]$, and the normalized occupation measure
\begin{equation}
  \mu_R(dt) := \frac{f_R(\omega(t))}{\alpha_1^{\mathrm{an}}(R)} \, dt \qquad \text{on } [0, 1].
\end{equation}
Note that $T_R$ is decreasing in $R$ and $\mathbb{E}[\mu_R([0, 1])] = 1$.

\begin{proposition}[{Uniform $\gamma$-energy bound for $\gamma < 31/36$}]
Let $(\omega(t))_{t \ge 0}$ be either the frozen dynamical Voronoi percolation process $(\omega^{\mathrm{froz}}(t))_{t \ge 0}$ or the mixed dynamical process $(\omega^{\mathrm{mix}}(t))_{t \ge 0}$ associated with any planar L\'evy distribution $\mu$. For every $\gamma \in (0, 31/36)$, there exists a finite constant $C_\gamma < \infty$, independent of $R$, such that for all $R \ge 2$,
\begin{equation}
  \mathbb{E}\left[\int_0^1 \int_0^1 \frac{\mu_R(ds)\,\mu_R(dt)}{|t - s|^\gamma}\right] \le C_\gamma.
\end{equation}

\end{proposition}

\begin{proof}
By symmetry, stationarity of $(\omega(t))_{t \ge 0}$, and Fubini's theorem,
\begin{equation}
\begin{aligned}
  \mathbb{E}\!\left[\int_0^1 \int_0^1 \frac{f_R(\omega(s)) f_R(\omega(t))}{|t - s|^\gamma} \, ds \, dt\right]
  &= 2 \int_0^1 (1 - t) t^{-\gamma} \, \mathbb{E}[f_R(\omega(0)) f_R(\omega(t))] \, dt \\
  &\le 2 \int_0^1 t^{-\gamma} \, \mathbb{E}[f_R(\omega(0)) f_R(\omega(t))] \, dt.
\end{aligned}
\end{equation}
In the mixed dynamical case $(\omega^{\mathrm{mix}}(t))_{t \ge 0}$, the double Cauchy--Schwarz argument in \cite[Subsection 2.4, Proof of Theorem 1.3]{Van21} yields the pointwise domination
\begin{equation}
\begin{gathered}
  \mathbb{E}[f_R(\omega^{\mathrm{mix}}(0)) f_R(\omega^{\mathrm{mix}}(t))] \le \mathbb{E}[f_R(\omega^{\mathrm{froz}}(0)) f_R(\omega^{\mathrm{froz}}(t))] \\
  \text{for every } t \ge 0.
\end{gathered}
\end{equation}
Hence it suffices to bound the integral in (5.7) for $(\omega^{\mathrm{froz}}(t))_{t \ge 0}$.

Let $\mathcal{S}_{f_R}^{\mathrm{an}}$ denote the annealed spectral sample of $f_R$ under the normalized probability law $\widehat{\mathbb{P}}_{f_R}^{\mathrm{an}}$ of \cite[Definition 2.2]{Van21}, whose total spectral weight is $\mathbb{E}[f_R^2] = \mathbb{E}[f_R] = \alpha_1^{\mathrm{an}}(R)$. Since each cell color is independently resampled at rate $1$, \cite[Lemma 2.3]{Van21} gives the exact spectral identity
\begin{equation}
  \mathbb{E}[f_R(\omega^{\mathrm{froz}}(0)) f_R(\omega^{\mathrm{froz}}(t))] = \alpha_1^{\mathrm{an}}(R) \left( \widehat{\mathbb{P}}_{f_R}^{\mathrm{an}}\big[|\mathcal{S}_{f_R}^{\mathrm{an}}| = 0\big] + \sum_{k=1}^{\infty} \widehat{\mathbb{P}}_{f_R}^{\mathrm{an}}\big[|\mathcal{S}_{f_R}^{\mathrm{an}}| = k\big] e^{-kt} \right).
\end{equation}
We substitute (5.9) into (5.7) and divide by $\alpha_1^{\mathrm{an}}(R)^2$, obtaining
\begin{equation}
  \mathbb{E}\left[\int_0^1 \int_0^1 \frac{\mu_R(ds)\,\mu_R(dt)}{|t - s|^\gamma}\right] \le \frac{2}{\alpha_1^{\mathrm{an}}(R)} \left( \frac{1}{1 - \gamma} \, \widehat{\mathbb{P}}_{f_R}^{\mathrm{an}}\big[|\mathcal{S}_{f_R}^{\mathrm{an}}| = 0\big] + \sum_{k=1}^{\infty} \widehat{\mathbb{P}}_{f_R}^{\mathrm{an}}\big[|\mathcal{S}_{f_R}^{\mathrm{an}}| = k\big] \int_0^1 t^{-\gamma} e^{-kt} \, dt \right).
\end{equation}
For the $k = 0$ term, \cite[Subsection 2.4]{Van21} records the identity $\widehat{\mathbb{P}}_{f_R}^{\mathrm{an}}[|\mathcal{S}_{f_R}^{\mathrm{an}}| = 0] = \allowbreak \mathbb{E}[\mathbb{P}^\eta[A_1(1, R)]^2] / \allowbreak \alpha_1^{\mathrm{an}}(R)$. By \cite[Theorem 1.4]{Van25} (restated as \cite[Theorem 1.12]{Van21}), $\mathbb{E}[\mathbb{P}^\eta[A_1(1, R)]^2] \le C_1 \alpha_1^{\mathrm{an}}(R)^2$ for a universal constant $C_1 < \infty$, so
\begin{equation}
  \frac{2}{(1 - \gamma)\alpha_1^{\mathrm{an}}(R)} \, \widehat{\mathbb{P}}_{f_R}^{\mathrm{an}}\big[|\mathcal{S}_{f_R}^{\mathrm{an}}| = 0\big] \le \frac{2 C_1}{1 - \gamma}.
\end{equation}

For the $k \ge 1$ sum, since $\gamma \in (0, 1)$, we have $\int_0^1 t^{-\gamma} e^{-kt} \, dt \le \Gamma(1 - \gamma) k^{\gamma - 1}$ for every $k \ge 1$. Set $s(r) := r^2 v_4(r)$ for $r \in [1, R]$. By Lemma 5.1, $s(r) \asymp r^{3/4}$ uniformly for $r \ge 2$, and $s(1) \asymp 1$. Choose dyadic scales $r_j := 2^j$ for $j = 0, 1, \dots, J := \lfloor \log_2 R \rfloor$, and set $r_{J+1} := R$. Because $s(r)$ need not be monotone in $r$, define the monotone envelope $\tilde{s}_j := \max_{0 \le \ell \le j} s(r_\ell) \asymp r_j^{3/4}$ ($0 \le j \le J + 1$). Then the intervals $I_0 := \{1 \le k \le \tilde{s}_0\}$, $I_j := \{\tilde{s}_{j-1} < k \le \tilde{s}_j\}$ ($1 \le j \le J + 1$), and $I_{\mathrm{top}} := \{k > \tilde{s}_{J+1}\}$ cover $\mathbb{N}^*$ (and overcounting nonnegative terms in (5.10) preserves the upper bound). For each $j$, let $\ell(j) \in \{0, \dots, j\}$ attain $\tilde{s}_j = s(r_{\ell(j)})$; since $r_{\ell(j)}^{3/4} \asymp s(r_{\ell(j)}) = \tilde{s}_j \asymp r_j^{3/4}$, we have $r_{\ell(j)} \asymp r_j$, so \cite[Theorem 2.7]{Van21} and \cite[Proposition 1.6]{Van19} give
\begin{equation}
\begin{aligned}
  \widehat{\mathbb{P}}_{f_R}^{\mathrm{an}}\big[0 < |\mathcal{S}_{f_R}^{\mathrm{an}}| \le \tilde{s}_j\big]
  &= \widehat{\mathbb{P}}_{f_R}^{\mathrm{an}}\big[0 < |\mathcal{S}_{f_R}^{\mathrm{an}}| \le s(r_{\ell(j)})\big] \\
  &\le C_2 \, \alpha_1^{\mathrm{an}}(r_{\ell(j)}, R) \le C_2' \, \alpha_1^{\mathrm{an}}(r_j, R) \qquad (0 \le j \le J + 1).
\end{aligned}
\end{equation}
Using $k^{\gamma - 1} \le \tilde{s}_{j-1}^{\gamma - 1}$ on $I_j$ (as $\gamma - 1 < 0$) and (5.12), we bound the $k \ge 1$ contribution in (5.10) by
\begin{equation}
  \frac{2 \Gamma(1 - \gamma)}{\alpha_1^{\mathrm{an}}(R)} \left( C_2' \alpha_1^{\mathrm{an}}(1, R) + \sum_{j=1}^{J+1} \tilde{s}_{j-1}^{\gamma - 1} \, C_2' \alpha_1^{\mathrm{an}}(r_j, R) + \tilde{s}_{J+1}^{\gamma - 1} \right).
\end{equation}
By annealed quasi-multiplicativity \cite[Proposition 1.6]{Van19}, $\alpha_1^{\mathrm{an}}(r_j, R) / \alpha_1^{\mathrm{an}}(R) \le C_3 / \alpha_1^{\mathrm{an}}(r_j)$ uniformly for $1 \le r_j \le R$, and $\tilde{s}_{j-1} \asymp \tilde{s}_j \asymp r_j^{3/4}$ by Lemma 5.1. By Theorem 1.1, $\alpha_1^{\mathrm{an}}(r) = r^{-5/48 + o(1)}$ as $r \to \infty$. Pick $\varepsilon := \frac{1}{2}\big(\frac{31}{48} - \frac{3}{4}\gamma\big) > 0$; then there exists $C_\varepsilon < \infty$ such that $\alpha_1^{\mathrm{an}}(r) \ge C_\varepsilon^{-1} r^{-5/48 - \varepsilon}$ for all $r \ge 1$. Substituting these estimates into (5.13) gives
\begin{equation}
  \sum_{j=1}^{J+1} \frac{\tilde{s}_{j-1}^{\gamma - 1}}{\alpha_1^{\mathrm{an}}(r_j)} \le C_4 C_\varepsilon \sum_{j=1}^{\infty} (2^j)^{\frac{3}{4}(\gamma - 1) + \frac{5}{48} + \varepsilon} = C_4 C_\varepsilon \sum_{j=1}^{\infty} (2^j)^{-\varepsilon} < \infty,
\end{equation}
because $\frac{3}{4}(\gamma - 1) + \frac{5}{48} = \frac{3}{4}\gamma - \frac{31}{48} = -2\varepsilon$. Likewise the top term satisfies $\tilde{s}_{J+1}^{\gamma - 1} / \alpha_1^{\mathrm{an}}(R) \le C_4 C_\varepsilon R^{-\varepsilon} \le C_4 C_\varepsilon$. Combining (5.10), (5.11), (5.13), and (5.14) proves (5.6).
\end{proof}

\begin{proposition}[{Almost-sure Hausdorff dimension lower bound $31/36$}]
For both frozen dynamical Voronoi percolation and mixed dynamical Voronoi percolation with any planar L\'evy law $\mu$,
\begin{equation}
\begin{gathered}
  \dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{froz}}) \ge \frac{31}{36} \quad \text{a.s.} \\
  \text{and} \qquad \dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{mix}}) \ge \frac{31}{36} \quad \text{a.s.}
\end{gathered}
\end{equation}

\end{proposition}

\begin{proof}
Fix $\gamma \in (0, 31/36)$ and consider either $(\omega^{\mathrm{froz}}(t))_{t \ge 0}$ or $(\omega^{\mathrm{mix}}(t))_{t \ge 0}$. Because $|t - s|^{-\gamma} \ge 1$ for all $s, t \in [0, 1]$, Proposition 5.2 directly gives, for every $R \ge 2$,
\begin{equation}
  \mathbb{E}[\mu_R([0, 1])^2] \le \mathbb{E}\left[\int_0^1 \int_0^1 \frac{\mu_R(ds)\,\mu_R(dt)}{|t - s|^\gamma}\right] \le C_\gamma,
\end{equation}
while $\mathbb{E}[\mu_R([0, 1])] = 1$. Consider the compact decreasing sets $\overline{T_R} \subseteq [0, 1]$ and their compact intersection $K := \bigcap_{m=1}^{\infty} \overline{T_{2^m}}$.

For any $M > 0$, define the explicitly measurable event $G_m(M) := \{\mu_{2^m}([0, 1]) \ge 1/2, \; I_\gamma(\mu_{2^m}) \le M\}$, where $I_\gamma(\mu) := \iint_{[0,1]^2} |t-s|^{-\gamma}\,\mu(ds)\,\mu(dt)$, and set $\Omega_\gamma := \limsup_{m \to \infty} G_m(M)$ with $M := 8 C_\gamma^2$. By Paley--Zygmund and Markov's inequality,
\begin{equation}
  \mathbb{P}[G_m(M)] \ge \mathbb{P}[\mu_{2^m}([0, 1]) \ge 1/2] - \mathbb{P}[I_\gamma(\mu_{2^m}) > M] \ge \frac{1}{4 C_\gamma} - \frac{C_\gamma}{M} = \frac{1}{8 C_\gamma} > 0,
\end{equation}
uniformly in $m$, so reverse Fatou's lemma yields $\mathbb{P}[\Omega_\gamma] \ge (8 C_\gamma)^{-1} > 0$. Realize the full dynamical system as a stationary independently marked Poisson point process $\{(x, \omega_x(0), (\xi_x(t))_{t \ge 0}, \mathcal{N}_x) : x \in \eta(0)\}$ on $\mathbb{R}^2$, where each mark holds the initial color $\omega_x(0)$, the planar L\'evy path $\xi_x$ starting from $0$, and the Poisson color-resampling clock and outcomes $\mathcal{N}_x$. Writing $\tau_z(\Omega_\gamma)$ ($z \in \mathbb{Z}^2$) for the translate centered at $B_1(z)$, the $\mathbb{Z}^2$-invariant measurable event $\widetilde{\Omega}_\gamma := \bigcup_{z \in \mathbb{Z}^2} \tau_z(\Omega_\gamma)$ satisfies $\mathbb{P}[\widetilde{\Omega}_\gamma] \ge \mathbb{P}[\Omega_\gamma] > 0$, hence $\mathbb{P}[\widetilde{\Omega}_\gamma] = 1$ by spatial ergodicity.

It therefore suffices to show that $\dim_{\mathcal{H}}(\mathcal{E} \cap [0, 1]) \ge \gamma$ holds on a full-probability subset of $\Omega_\gamma$ (and hence on every translate $\tau_z(\Omega_\gamma)$). On $\Omega_\gamma$, pick a subsequence $(m_k)$ with $\mu_{2^{m_k}}([0, 1]) \in [1/2, \sqrt{M}]$ and $I_\gamma(\mu_{2^{m_k}}) \le M$. By Prokhorov's theorem on $[0, 1]$, a further subsequence converges weakly to a finite Borel measure $\nu$ with $\nu([0, 1]) \ge 1/2$. Because $\operatorname{supp}(\mu_{2^{m_k}}) \subseteq \overline{T_{2^{m_k}}}$ and these closed sets decrease to $K$, the Portmanteau theorem gives $\operatorname{supp}(\nu) \subseteq K$. Weak lower semicontinuity of $\iint (|t - s|^\gamma \vee \delta)^{-1} \mu(ds)\,\mu(dt)$ and monotone convergence as $\delta \downarrow 0$ yield $I_\gamma(\nu) \le \liminf_{k \to \infty} I_\gamma(\mu_{2^{m_k}}) \le M < \infty$.

Next we pass from $K = \bigcap_{m=1}^{\infty} \overline{T_{2^m}}$ to $\mathcal{E} \cap [0, 1]$ without losing $\nu$-mass. Let $\mathcal{J} \subset [0, 1]$ be the random set of times at which any point $y \in \eta(0)$ either has a color-resampling clock ring or a jump of its L\'evy path. Since $\eta(0)$ is almost surely countable and each clock and c\`adl\`ag path has at most countably many jumps on $[0, 1]$, $\mathcal{J}$ is almost surely countable. We check that almost surely
\begin{equation}
  K \setminus \mathcal{J} \subseteq \mathcal{E} \cap [0, 1].
\end{equation}

For any fixed $m \ge 1$, pick one site $y_0 \in \eta(0)$; since $\sup_{t \in [0, 1]} \|y_0 + \xi_{y_0}(t)\|_2 < \infty$ almost surely, the distance from every point of $B_{2^m}$ to $\eta(t)$ stays bounded over $t \in [0, 1]$ by some finite random $L_m$. Every Voronoi cell hitting $B_{2^m}$ at any $t \in [0, 1]$ therefore has its nucleus inside $D_{2^{m+1} + 2 L_m}$ at time $t$; by \cite[Appendix A, items (2)--(3)]{Van21}, almost surely only finitely many labels of $\eta(0)$ ever visit $D_{2^{m+1} + 2 L_m}$ during $[0, 1]$ (with no simultaneous collisions). Furthermore, boundedness in probability of $\sup_{t \in [0, 1]} \|\xi(t)\|_2$ gives $R_\mu \ge 1$ large enough that a trajectory starting in the inner $(2 R_\mu) \times (2 R_\mu)$ box stays inside its concentric $(4 R_\mu) \times (4 R_\mu)$ box over $[0, 1]$ with positive probability (even with nonzero drift). Tiling $\mathbb{R}^2$ by $(4 R_\mu) \times (4 R_\mu)$ boxes and applying \cite[Appendix A, Remark A.1]{Van21} at scales $2^k \gg R_\mu$ ensures almost surely that no Voronoi cell is unbounded at any $t \in [0, 1]$.

Fix $t \in K \setminus \mathcal{J}$ on this full-probability event. For each $m \ge 1$, $t \in \overline{T_{2^m}}$ gives times $t_n \to t$ in $T_{2^m}$, each carrying a simple chain of black cells $(C_{t_n}(y_{n, 1}), \dots, C_{t_n}(y_{n, L_n}))$ in $B_{2^m}$ linking $u_{n, 0} \in B_1 \cap C_{t_n}(y_{n, 1})$ through $u_{n, \ell} \in B_{2^m} \cap C_{t_n}(y_{n, \ell}) \cap C_{t_n}(y_{n, \ell+1})$ to $u_{n, L_n} \in \partial B_{2^m} \cap C_{t_n}(y_{n, L_n})$. Since all labels $y_{n, \ell}$ lie in the finite set visiting $D_{2^{m+1} + 2 L_m}$ and all $u_{n, \ell}$ lie in compact $B_{2^m}$, a subsequence stabilizes to a fixed label tuple $(y_1, \dots, y_L)$ and convergent points $u_{n, \ell} \to u_\ell \in B_{2^m}$. Continuity of trajectories and colors at $t \notin \mathcal{J}$ makes every $y_\ell$ black at time $t$ and passes the closed Voronoi inequalities $\|u_{n, \ell} - y_{\ell, t_n}\|_2 \le \|u_{n, \ell} - z_{t_n}\|_2$ and $\|u_{n, \ell} - y_{\ell+1, t_n}\|_2 \le \|u_{n, \ell} - z_{t_n}\|_2$ to the limit, giving $u_\ell \in C_t(y_\ell) \cap C_t(y_{\ell+1})$ (with $u_0 \in B_1 \cap C_t(y_1)$ and $u_L \in \partial B_{2^m} \cap C_t(y_L)$; under the closed-cell convention, two closed black cells meeting at a single vertex at a nongeneric time still form a connected black set).

Thus $B_1$ connects to $\partial B_{2^m}$ by a chain of closed black Voronoi cells at time $t$ for every $m \ge 1$. Local finiteness of the closed-cell graph at time $t$ and finiteness of cells hitting $B_1$ allow K\"onig's lemma to extract an infinite black path from $B_1$; since no cell is unbounded at time $t$, this gives an unbounded black cluster at time $t$ and proves (5.18).

Since $I_\gamma(\nu) < \infty$ with $\gamma > 0$, $\nu$ is atomless, so $\nu(\mathcal{J}) = 0$ and $\nu(K \setminus \mathcal{J}) = \nu([0, 1]) \ge 1/2$. Inner regularity yields a compact set $F \subseteq K \setminus \mathcal{J}$ with $\nu(F) > 0$. The restriction $\nu|_F$ has finite $\gamma$-energy and support inside $F \subseteq K \setminus \mathcal{J} \subseteq \mathcal{E} \cap [0, 1]$, so Frostman's lemma gives $\dim_{\mathcal{H}}(\mathcal{E} \cap [0, 1]) \ge \gamma$ almost surely on $\widetilde{\Omega}_\gamma$. Intersecting over rational $\gamma \uparrow 31/36$ proves (5.15).
\end{proof}

\subsection{Upper Bound \texorpdfstring{$\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{froz}}) \le 31/36$}{dimmathcalH(mathcalEmathrmfroz) le 31/36} Almost Surely via Monotone Static Envelopes}

We now prove the matching upper bound $\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{froz}}) \le 31/36$ almost surely by a direct static-monotone-union covering argument combining Theorem 1.2 and near-critical one-arm stability \cite[Proposition 1.10]{Van19}, with no pivotal-expectation integrals and no annealed BK step.

\begin{proof}[Proof of Theorem 1.4(b) (Upper bound $\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{froz}}) \le 31/36$ almost surely)]
For each integer $k \ge 0$ and each lattice point $z \in \mathbb{Z}^2$, define the time-space localized exceptional set
\begin{equation}
  \mathcal{E}_{\mathrm{froz}}(k, z) := \big\{t \in [k, k + 1] : \exists \text{ unbounded black cluster intersecting } B_1(z) \text{ in } \omega^{\mathrm{froz}}(t)\big\}.
\end{equation}
Because every unbounded black cluster intersects at least one box $B_1(z)$ ($z \in \mathbb{Z}^2$), we have $\mathcal{E}_{\mathrm{froz}} = \bigcup_{k=0}^{\infty} \bigcup_{z \in \mathbb{Z}^2} \mathcal{E}_{\mathrm{froz}}(k, z)$. By time-stationarity and spatial translation invariance of $(\omega^{\mathrm{froz}}(t))_{t \ge 0}$, every $\mathcal{E}_{\mathrm{froz}}(k, z)$ has the same law as $\mathcal{E}_{\mathrm{froz}}(0, 0)$ (up to a deterministic time shift by $k$). By countable stability of Hausdorff dimension, it therefore suffices to prove that $\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{froz}}(0, 0)) \le 31/36$ almost surely.

By Theorem 1.2, there exists a constant $c_1 > 0$ such that $L^{\mathrm{an}}(p) \ge c_1 (p - 1/2)^{-4/3}$ for all $p \in (1/2, 3/4]$. Choose a constant $c_0 \in (0, 1/4]$ small enough that $c_1 (c_0 / 2)^{-4/3} \ge 1$. For each integer $n \ge 4$, set $h_n := c_0 n^{-3/4}$ and $N_n := \lceil 1 / h_n \rceil$, and cover $[0, 1]$ by the closed intervals $I_{n, j} := [(j - 1) h_n, j h_n]$ ($1 \le j \le N_n$). Clearly $\mathcal{E}_{\mathrm{froz}}(0, 0) \subseteq \{t \in [0, 1] : \omega^{\mathrm{froz}}(t) \in A_1(1, n)\}$ for every $n \ge 4$.

Fix a single interval $I_{n, j}$ of length $h_n$, and define the static ever-black configuration $\overline{\omega}_{I_{n, j}} \in \{-1, +1\}^\eta$ on the frozen point process $\eta$ by
\begin{equation}
  \overline{\omega}_{I_{n, j}}(x) := \max_{t \in I_{n, j}} \omega_x^{\mathrm{froz}}(t) \qquad (x \in \eta).
\end{equation}
Conditionally on $\eta$, the color of each site $x \in \eta$ starts white at time $(j - 1) h_n$ with probability $1/2$ and receives independent rate-$1$ uniform resamplings on $I_{n, j}$ (hence independent rate-$1/2$ resamplings to black). Therefore $\overline{\omega}_{I_{n, j}}(x) = -1$ occurs with quenched probability $\frac{1}{2} e^{-h_n / 2}$, independently across $x \in \eta$. Thus the quenched law of $\overline{\omega}_{I_{n, j}}$ given $\eta$ is exact i.i.d. Bernoulli$(p(h_n))$, and its annealed law is $\mathbb{P}_{p(h_n)}$, where
\begin{equation}
  p(h_n) := 1 - \frac{1}{2} e^{-h_n / 2} \in \left(\frac{1}{2},\; \frac{1}{2} + \frac{h_n}{4}\right] \subseteq \left(\frac{1}{2},\; \frac{3}{4}\right].
\end{equation}
By our choice of $c_0$, we have $L^{\mathrm{an}}(p(h_n)) \ge c_1 (h_n / 4)^{-4/3} > c_1 (c_0 / 2)^{-4/3} n \ge n$. Because $A_1(1, n)$ is black-increasing, whenever $\omega^{\mathrm{froz}}(t) \in A_1(1, n)$ for some $t \in I_{n, j}$ we necessarily have $\overline{\omega}_{I_{n, j}} \in A_1(1, n)$. Applying near-critical one-arm stability \cite[Proposition 1.10]{Van19} at scale $n \le L^{\mathrm{an}}(p(h_n))$ together with Theorem 1.1(a) gives
\begin{equation}
  \mathbb{P}\big[\exists t \in I_{n, j} : \omega^{\mathrm{froz}}(t) \in A_1(1, n)\big] \le \mathbb{P}_{p(h_n)}\big[A_1(1, n)\big] \le C \, \alpha_1^{\mathrm{an}}(n) = n^{-5/48 + o(1)}.
\end{equation}

Now fix any $\gamma > 31/36$. Because the intervals $I_{n, j}$ with $\overline{\omega}_{I_{n, j}} \in A_1(1, n)$ cover $\mathcal{E}_{\mathrm{froz}}(0, 0)$ pathwise, the explicitly measurable random variable $Z_n^{(\gamma)} := \sum_{j=1}^{N_n} h_n^\gamma \mathbf{1}_{\{\overline{\omega}_{I_{n, j}} \in A_1(1, n)\}}$ dominates the $h_n$-mesh $\gamma$-dimensional Hausdorff premeasure $\mathcal{H}_{h_n}^\gamma(\mathcal{E}_{\mathrm{froz}}(0, 0))$ pointwise and satisfies
\begin{equation}
  \mathbb{E}\big[Z_n^{(\gamma)}\big] = \sum_{j=1}^{N_n} h_n^\gamma \, \mathbb{P}_{p(h_n)}\big[A_1(1, n)\big] \le C' \, n^{\frac{3}{4}(1 - \gamma) - \frac{5}{48} + o(1)} = C' \, n^{\frac{3}{4}\left(\frac{31}{36} - \gamma\right) + o(1)}.
\end{equation}
Since $\gamma > 31/36$, the right-hand side of (5.23) vanishes as $n \to \infty$. Fatou's lemma on the nonnegative sequence $(Z_n^{(\gamma)})_{n \ge 4}$ gives $\mathbb{E}[\liminf_{n \to \infty} Z_n^{(\gamma)}] \le \liminf_{n \to \infty} \mathbb{E}[Z_n^{(\gamma)}] = 0$, so $\liminf_{n \to \infty} Z_n^{(\gamma)} = 0$ almost surely and thus $\mathcal{H}^\gamma(\mathcal{E}_{\mathrm{froz}}(0, 0)) = 0$ almost surely. Intersecting over rational $\gamma \downarrow 31/36$ gives $\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{froz}}(0, 0)) \le 31/36$ almost surely, which combines with Proposition 5.3 to finish Theorem 1.4.
\end{proof}

\section{Existence of Kesten's Incipient Infinite Cluster and Its Expected Mass Exponent \texorpdfstring{$91/48$}{91/48} (Proof of Theorem 1.5)}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig3_collar_screening_iic.pdf}
  \caption{Screened-collar decoupling and uniform Birkhoff--Hopf contraction for Kesten's incipient infinite cluster (Section~6, Theorem~1.5). \textbf{(a)}~Unit-intensity planar Poisson--Voronoi tessellation at $p = 1/2$ ($r = 1$) conditioned on the good collar event: the screened collar $W(r) = A^\circ(4r, 8r)$ insulates the inner disk $D_{4r}$ from the independent exterior $\mathbb{R}^2 \setminus D_{8r}$, while the canonical black Jordan circuit $\Gamma(\zeta) \subset A^\circ(5.6r, 6.4r)$ stays inside black Voronoi cells (Lemma~2.1 and Section~6.1). \textbf{(b)}~Uniform exponential decay $((\kappa - 1)/(\kappa + 1))^M$ of oscillation across $M = s - 1$ transfer scales (Lemma~6.4, eq.~(6.23)) for illustrative gluing constants $\kappa \in \{2, 4, 8\}$.}
  \label{fig:iic}
\end{figure}

Section 6 proves Theorem 1.5. We show that both the critical conditioning limit $\lim_{R \to \infty} \mathbb{P}_{1/2}[\,\cdot \mid 0 \leftrightarrow \partial D_R]$ (and likewise for $\partial B_R$) and the supercritical limit $\lim_{p \downarrow 1/2} \mathbb{P}_p[\,\cdot \mid 0 \leftrightarrow \infty]$ exist and agree in total variation on every bounded observation disk, yielding a unique measure $\nu_{\mathrm{IIC}}$ on marked configurations $\Omega$ supported on configurations with a unique unbounded black cluster $\mathcal{C}(0)$. We then derive its two-point decay $\nu_{\mathrm{IIC}}[0 \leftrightarrow x] \asymp \alpha_1^{\mathrm{an}}(\|x\|_2) = \|x\|_2^{-5/48 + o(1)}$ and expected mass scaling $\mathbb{E}_{\nu_{\mathrm{IIC}}}[\mathrm{Area}(\mathcal{C}(0) \cap B_r)] \asymp \mathbb{E}_{\nu_{\mathrm{IIC}}}[|\eta \cap \mathcal{C}(0) \cap B_r|] \asymp r^2 \alpha_1^{\mathrm{an}}(r) = r^{91/48 + o(1)}$.

Compared with Bernoulli percolation on bounded-degree graphs \cite{BS17}, the continuum Voronoi setting brings three hurdles: cell adjacency is nonlocal across revealed curves, the local state space is uncountable, and no off-critical annealed BK inequality is available. To handle all three at once, we construct a \emph{screened-collar transfer kernel} from purely black-increasing good-collar events, pick one canonical rational polygonal black Jordan circuit $\Gamma(\zeta)$ inside each good collar, and prove a measurable Birkhoff--Hopf ratio contraction uniform across $p \in [1/2, 1]$.

\subsection{Purely Black-Increasing Screened Collars and Canonical Jordan Circuits}

Throughout Section 6 we work with Euclidean disks $D_r := \{z \in \mathbb{R}^2 : \|z\|_2 \le r\}$ and circular annuli $A^\circ(r, s) := D_s \setminus \operatorname{int}(D_r)$. For any measurable subset $U \subseteq \mathbb{R}^2$, let $\omega|_U = (\eta^+|_U, \eta^-|_U)$ denote the restriction of the marked Poisson configuration (independent black Poisson process $\eta^+$ of intensity $p$ and white Poisson process $\eta^-$ of intensity $1 - p$) to $U$, and set $\mathcal{F}_U := \sigma(\omega|_U)$. Write $\mathcal{T}(\omega|_U)$ for the Voronoi coloring of $\mathbb{R}^2$ determined solely by the marked points in $U$, $\mathcal{B}(\mathcal{T}(\omega|_U)) \subseteq \mathbb{R}^2$ for the closed black region in $\mathcal{T}(\omega|_U)$ (taking $\mathcal{B}(\mathcal{T}(\omega|_U)) := \emptyset$ whenever $\eta \cap U = \emptyset$), and $\mathcal{T}(\omega)$ for the full-plane Voronoi coloring.

\begin{lemma}[{Strict triangle-inequality locality across a black-screened collar}]
Let $r \ge 1$ and define the collar $W(r) := A^\circ(4r, 8r)$. Let $\mathrm{Dense}^+(W(r))$ be the event that every square of the grid $(\frac{1}{16} r \mathbb{Z})^2$ contained in $W(r)$ contains at least one black point of $\eta^+$. Then $\mathrm{Dense}^+(W(r))$ is purely black-increasing in $(\eta^+, \eta^-)$ and measurable with respect to $\mathcal{F}_{W(r)}$, and there exist universal constants $C, c > 0$ such that for all $p \in [1/2, 1]$ and $r \ge 1$,
\begin{equation}
  \mathbb{P}_p\big[\mathrm{Dense}^+(W(r))^c\big] \le C e^{-c r^2}.
\end{equation}
Moreover, whenever $\mathrm{Dense}^+(W(r))$ holds:
\begin{enumerate}
\item For every $u \in D_{6.5 r}$, no point $y \in \mathbb{R}^2 \setminus D_{8r}$ can minimize $\|u - \cdot\|_2$ over $\eta$; hence $\mathcal{T}(\omega)$ agrees with $\mathcal{T}(\omega|_{D_{8r}})$ on $D_{6.5 r}$.
\item For every $u \in \mathbb{R}^2 \setminus \operatorname{int}(D_{5.5 r})$, no point $y \in D_{4r}$ can minimize $\|u - \cdot\|_2$ over $\eta$; hence $\mathcal{T}(\omega)$ agrees with $\mathcal{T}(\omega|_{\mathbb{R}^2 \setminus D_{4r}})$ on $\mathbb{R}^2 \setminus \operatorname{int}(D_{5.5 r})$.
\item On the core annulus $A^\circ(5.5 r, 6.5 r)$, $\mathcal{T}(\omega)$ agrees with $\mathcal{T}(\omega|_{W(r)})$, and every Voronoi cell intersecting $A^\circ(5.8 r, 6.2 r)$ lies strictly inside $\operatorname{int}(A^\circ(5.6 r, 6.4 r))$.

\end{enumerate}
\end{lemma}

\begin{proof}
Measurability with respect to $\mathcal{F}_{W(r)}$ and black-monotonicity of $\mathrm{Dense}^+(W(r))$ are immediate from the definition. Because $W(r) = A^\circ(4r, 8r)$ has area $\pi (8^2 - 4^2) r^2 = 48 \pi r^2$, the number of grid squares of side $\frac{1}{16} r$ (area $r^2 / 256$) contained in $W(r)$ is at most $48 \cdot 256 \pi$. A union bound and the Poisson void probability give $\mathbb{P}_p[\mathrm{Dense}^+(W(r))^c] \le 48 \cdot 256 \pi \exp(-p r^2 / 256) \le C \exp(-r^2 / 512)$ for all $p \in [1/2, 1]$, proving (6.1).

Now assume $\mathrm{Dense}^+(W(r))$ holds. For (1), take any $u \in D_{6.5 r}$ and any $y \in \mathbb{R}^2 \setminus D_{8r}$. The line segment $[u, y]$ crosses $\partial D_{7r}$ at some point $v$ satisfying $\|u - v\|_2 + \|v - y\|_2 = \|u - y\|_2$ and $\|v - y\|_2 \ge 8r - 7r = r$. Since $v \in A^\circ(6.5 r, 7.5 r) \subset W(r)$, the grid square containing $v$ lies inside $W(r)$ and contains some $x \in \eta^+ \cap W(r)$ with $\|x - v\|_2 \le \frac{\sqrt{2}}{16} r < 0.09 r$. By the triangle inequality,
\begin{equation}
  \|u - x\|_2 \le \|u - v\|_2 + \|v - x\|_2 < \|u - v\|_2 + 0.09 r < \|u - v\|_2 + r \le \|u - y\|_2,
\end{equation}
proving (1). For (2), take $u \in \mathbb{R}^2 \setminus \operatorname{int}(D_{5.5 r})$ and $y \in D_{4r}$. When $u \in A^\circ(5.5 r, 7r)$, we have $\|u - y\|_2 \ge 1.5 r$, whereas $\mathrm{Dense}^+(W(r))$ supplies $x \in \eta^+ \cap W(r)$ with $\|u - x\|_2 < 0.09 r < 1.5 r$. When $u \in \mathbb{R}^2 \setminus D_{7r}$, letting $v$ be the point where $[u, y]$ meets $\partial D_{6.5 r}$ gives $\|v - y\|_2 \ge 2.5 r$ against $\|x - v\|_2 < 0.09 r$, yielding $\|u - x\|_2 < \|u - y\|_2$ as before.

For (3), any $u \in A^\circ(5.5 r, 6.5 r)$ and $y \notin W(r)$ obey $\|u - y\|_2 \ge 1.5 r > 0.09 r$, giving locality on $A^\circ(5.5 r, 6.5 r)$. Suppose moreover that $u \in C(x) \cap A^\circ(5.8 r, 6.2 r)$ and some $w \in C(x)$ satisfies $\|u - w\|_2 \ge 0.18 r$. By convexity of $C(x)$, the point $z \in [u, w] \subset C(x)$ at distance $0.18 r$ from $u$ belongs to $C(x) \cap A^\circ(5.6 r, 6.4 r) \subset W(r)$. Because $x$ is nearest to both $u$ and $z$ in $\eta$ while $\mathrm{Dense}^+(W(r))$ places a point of $\eta$ within $< 0.09 r$ of both, $\|u - z\|_2 \le \|u - x\|_2 + \|x - z\|_2 < 0.09 r + 0.09 r = 0.18 r$, a contradiction. Every cell hitting $A^\circ(5.8 r, 6.2 r)$ therefore stays strictly inside $\operatorname{int}(A^\circ(5.6 r, 6.4 r))$.
\end{proof}

We now construct concentric stacks of pairwise disjoint good collars. Fix an initial observation radius $r_0 \ge 1$, and define scale blocks $(N_i, M_i)_{i \ge 1}$ recursively: take $N_1 \ge \max(16 r_0, 100)$, set $k_i := \lfloor \log_2 N_i \rfloor$, place $k_i$ pairwise disjoint collars inside $A^\circ(N_i, M_i)$ with radii
\begin{equation}
  r_{i, m} := 16^{m - 1} N_i \quad (1 \le m \le k_i), \qquad W_{i, m} := A^\circ(4 r_{i, m}, 8 r_{i, m}), \qquad M_i := 16 r_{i, k_i} = 16^{k_i} N_i,
\end{equation}
and set $N_{i+1} := 16 M_i$. For each $i \ge 1$ and $1 \le m \le k_i$, fix once and for all a countable enumeration $\{\gamma_q^{(i, m)}\}_{q \ge 1}$ of all closed simple polygonal Jordan curves with rational vertices contained in $\operatorname{int}(A^\circ(5.6 r_{i, m}, 6.4 r_{i, m}))$ that separate $0$ from $\infty$. Define the $\mathcal{F}_{W_{i, m}}$-measurable \emph{good-collar event}
\begin{equation}
  G_{i, m} := \mathrm{Dense}^+(W_{i, m}) \;\cap\; \Bigl\{\exists q \ge 1 : \gamma_q^{(i, m)} \subset \operatorname{int}\bigl(\mathcal{B}(\mathcal{T}(\omega|_{W_{i, m}}))\bigr)\Bigr\}.
\end{equation}
Because adding black points or removing white points in $W_{i, m}$ can only enlarge the open interior $\operatorname{int}(\mathcal{B}(\mathcal{T}(\omega|_{W_{i, m}})))$, each event $G_{i, m}$ is \emph{purely black-increasing} in $(\eta^+, \eta^-)$ and measurable with respect to $\mathcal{F}_{W_{i, m}}$. On $G_{i, m}$, define the $\mathcal{F}_{W_{i, m}}$-measurable index $q^*(\zeta) := \min\{q \ge 1 : \gamma_q^{(i, m)} \subset \operatorname{int}(\mathcal{B}(\mathcal{T}(\zeta)))\}$ and the \emph{single canonical black Jordan circuit} $\Gamma(\zeta) := \gamma_{q^*(\zeta)}^{(i, m)} \subset \operatorname{int}(A^\circ(5.6 r_{i, m}, 6.4 r_{i, m}))$.

Let $F_i := \bigcup_{m=1}^{k_i} G_{i, m}$ (likewise purely black-increasing). On $F_i$, let $m_i^* := \min\{m \in \{1, \dots, k_i\} : G_{i, m} \text{ occurs}\}$ be the innermost good collar index and set $\zeta_i := \omega|_{W_{i, m_i^*}}$. Finally, for each $i \ge 1$, define the purely black-increasing inter-scale screen
\begin{equation}
  S_i^+ := \mathrm{Dense}^+\big(A^\circ(2.5 M_i, 3.5 M_i)\big),
\end{equation}
built on squares of side $\frac{1}{32} M_i$ inside $A^\circ(2.5 M_i, 3.5 M_i)$. By the triangle inequality of Lemma 6.1 (comparing distances across the intermediate circles $\partial D_{2.75 M_i}$ and $\partial D_{3.25 M_i}$, where every grid square of diagonal $< 0.05 M_i$ lies strictly inside $D_{3 M_i}$ or $\mathbb{R}^2 \setminus D_{3 M_i}$ respectively, while $0.05 M_i < 0.25 M_i$), whenever $S_i^+$ holds, $\mathcal{T}(\omega)$ agrees with $\mathcal{T}(\omega|_{D_{3 M_i}})$ on $D_{2 M_i}$ and agrees with $\mathcal{T}(\omega|_{\mathbb{R}^2 \setminus D_{3 M_i}})$ on the closed outer region $\mathbb{R}^2 \setminus \operatorname{int}(D_{4 M_i})$ (including $\partial D_{4 M_i}$), with $\mathbb{P}_p[(S_i^+)^c] \le C e^{-c M_i^2}$ uniformly for all $p \in [1/2, 1]$.

\begin{lemma}[{One-line Harris--FKG error bounds, uniform in $p \in [1/2, 1]$}]
There exist universal constants $c_0 \in (0, 1)$ and $C, c > 0$ such that, setting $\varepsilon_i := (1 - c_0)^{k_i} + C e^{-c M_i^2} \to 0$, for every $i \ge 1$, every $j > i + 1$, every $p \in [1/2, 1]$, and every $R > 16 M_j$:
\begin{enumerate}
\item $\mathbb{P}_p\big[F_i^c \cap \{0 \leftrightarrow \partial D_R\}\big] \le \varepsilon_i \, \mathbb{P}_p[0 \leftrightarrow \partial D_R]$;
\item for every $1 \le m \le k_i$ and every configuration $\zeta \in G_{i, m}$, writing $E_{\mathrm{out}}(z, R) := \{\Gamma(\zeta) \leftrightarrow \partial D_R \text{ in } \mathbb{R}^2 \setminus \operatorname{int}(D_{5.5 r_{i, m}})\}$ for $z = (m, \zeta)$,
\begin{equation}
  \mathbb{P}_p\big[E_{\mathrm{out}}(z, R) \cap \bigl((S_i^+)^c \cup F_j^c\bigr) \;\big|\; \omega|_{W_{i, m}} = \zeta\big] \le (\varepsilon_i + \varepsilon_j) \, \mathbb{P}_p\big[E_{\mathrm{out}}(z, R) \;\big|\; \omega|_{W_{i, m}} = \zeta\big].
\end{equation}

\end{enumerate}
\end{lemma}

\begin{proof}
Tassion's critical RSW theorem \cite[Theorem 3]{Tas16} and monotonicity in $p \ge 1/2$ supply $c_{\mathrm{RSW}} > 0$ such that for all $p \in [1/2, 1]$ and $r \ge 1$, a black circuit surrounds $0$ inside $A^\circ(5.8 r, 6.2 r)$ with probability at least $c_{\mathrm{RSW}}$. Almost surely every Voronoi vertex has degree $3$, so near any shared edge or vertex of black cells in the circuit, the union of incident black cells holds a connected open sector. On $\mathrm{Dense}^+(W_{i, m})$, Lemma 6.1(3) keeps every cell hitting $A^\circ(5.8 r_{i, m}, 6.2 r_{i, m})$ strictly inside $\operatorname{int}(A^\circ(5.6 r_{i, m}, 6.4 r_{i, m}))$ and determined solely by $\omega|_{W_{i, m}}$.

Cover this compact black circuit by finitely many small open disks inside $\operatorname{int}(A^\circ(5.6 r_{i, m}, 6.4 r_{i, m}))$ on which the black interior is connected, replace each piece by a polygonal arc in $\operatorname{int}(\mathcal{B}(\mathcal{T}(\omega|_{W_{i, m}})))$, nudge vertices slightly to rational points without changing winding around $0$, and extract a simple cycle. This gives a rational polygonal Jordan curve $\gamma_q^{(i, m)} \subset \operatorname{int}(\mathcal{B}(\mathcal{T}(\omega|_{W_{i, m}}))) \cap \operatorname{int}(A^\circ(5.6 r_{i, m}, 6.4 r_{i, m}))$ separating $0$ from $\infty$. Choosing $N_1$ large enough that $C e^{-c N_1^2} \le c_{\mathrm{RSW}} / 2$ yields $\mathbb{P}_p[G_{i, m}] \ge c_{\mathrm{RSW}} - C e^{-c r_{i, m}^2} \ge c_0 := c_{\mathrm{RSW}} / 2 > 0$ for all $i \ge 1$, $1 \le m \le k_i$, and $p \in [1/2, 1]$. Disjointness of $W_{i, 1}, \dots, W_{i, k_i}$ makes $G_{i, 1}, \dots, G_{i, k_i}$ independent, giving
\begin{equation}
  \mathbb{P}_p[F_i^c] = \prod_{m=1}^{k_i} \bigl(1 - \mathbb{P}_p[G_{i, m}]\bigr) \le (1 - c_0)^{k_i} \le \varepsilon_i \qquad \forall p \in [1/2, 1].
\end{equation}

Because $F_i^c$ is purely black-decreasing and $\{0 \leftrightarrow \partial D_R\}$ is purely black-increasing, annealed Harris--FKG (\cite[Lemma 10]{BR06}) yields $\mathbb{P}_p[F_i^c \cap \{0 \leftrightarrow \partial D_R\}] \le \mathbb{P}_p[F_i^c] \, \mathbb{P}_p[0 \leftrightarrow \partial D_R] \le \varepsilon_i \, \mathbb{P}_p[0 \leftrightarrow \partial D_R]$, proving (1).

For (2), fix $z = (m, \zeta)$ with $\zeta \in G_{i, m}$ and condition on $\omega|_{W_{i, m}} = \zeta$. Since $\zeta$ obeys $\mathrm{Dense}^+(W_{i, m})$, Lemma 6.1(2) ensures that $\mathcal{T}(\omega)$ on $\mathbb{R}^2 \setminus \operatorname{int}(D_{5.5 r_{i, m}})$ depends only on $\zeta$ and the independent Poisson configuration $\omega_{\mathrm{ext}} := \omega|_{\mathbb{R}^2 \setminus D_{8 r_{i, m}}}$, with $E_{\mathrm{out}}(z, R)$ purely black-increasing in $\omega_{\mathrm{ext}}$. Meanwhile $D_{8 r_{i, m}} \subset D_{M_i}$, so $(S_i^+)^c$ and $F_j^c$ depend solely on $\omega_{\mathrm{ext}}$ and are purely black-decreasing there. Applying Harris--FKG twice on $\omega_{\mathrm{ext}}$ yields
\begin{equation}
  \mathbb{P}_p\big[E_{\mathrm{out}}(z, R) \cap (S_i^+)^c \mid \zeta\big] + \mathbb{P}_p\big[E_{\mathrm{out}}(z, R) \cap F_j^c \mid \zeta\big] \le \bigl(\mathbb{P}_p[(S_i^+)^c] + \mathbb{P}_p[F_j^c]\bigr) \, \mathbb{P}_p\big[E_{\mathrm{out}}(z, R) \mid \zeta\big],
\end{equation}
which by (6.1) and (6.7) is at most $(\varepsilon_i + \varepsilon_j) \mathbb{P}_p[E_{\mathrm{out}}(z, R) \mid \zeta]$ (even when $\mathbb{P}_p[E_{\mathrm{out}}(z, R) \mid \zeta] = 0$), establishing (6.6).
\end{proof}

\subsection{Measurable Birkhoff--Hopf Contraction and Equality of Both IIC Limits}

For each $i \ge 1$, let $\mathcal{X}_i := \bigsqcup_{m=1}^{k_i} \{(m, \zeta) : \zeta \in G_{i, m}\}$ be the measurable space of good-collar pairs at scale $i$, equipped with the finite reference measure $\lambda_{i, p}$ given on each component $m$ by the law of $\omega|_{W_{i, m}}$ restricted to $G_{i, m}$ (a sub-probability measure on each summand $m$, with total mass $\sum_{m=1}^{k_i} \mathbb{P}_p[G_{i, m}] \le k_i$). Throughout, every conditional probability given $\omega|_{W_{i, m}} = \zeta$ (or given $(\omega|_{W_{i, m}}, \omega|_{W_{j, m'}}) = (\zeta, \zeta')$) is taken to be the canonical regular version obtained by evaluating the expectation over the strictly independent complementary Poisson configuration $\omega|_{\mathbb{R}^2 \setminus W_{i, m}}$ (respectively $\omega|_{\mathbb{R}^2 \setminus (W_{i, m} \cup W_{j, m'})}$), so all pointwise identities below hold for every fixed collar configuration. For $z = (m, \zeta) \in \mathcal{X}_i$ and $R > 16 M_i$, define the nonnegative outer connection probability
\begin{equation}
  \gamma_p(z, R) := \mathbb{P}_p\big[\Gamma(\zeta) \leftrightarrow \partial D_R \text{ in } \mathbb{R}^2 \setminus \operatorname{int}(D_{5.5 r_{i, m}}) \;\big|\; \omega|_{W_{i, m}} = \zeta\big] \ge 0.
\end{equation}
For any local measurable event $E \in \mathcal{F}_{D_{r_0}}$ (recall $N_1 \ge 16 r_0$) and any $z = (m, \zeta) \in \mathcal{X}_i$, define the inner weights
\begin{equation}
  u_p'(z) := \mathbb{P}_p\big[E, \, 0 \leftrightarrow \Gamma(\zeta) \text{ in } D_{6.5 r_{i, m}}, \, m_i^* = m \;\big|\; \omega|_{W_{i, m}} = \zeta\big],
\end{equation}
\begin{equation}
  u_p''(z) := \mathbb{P}_p\big[0 \leftrightarrow \Gamma(\zeta) \text{ in } D_{6.5 r_{i, m}}, \, m_i^* = m \;\big|\; \omega|_{W_{i, m}} = \zeta\big].
\end{equation}
Clearly $0 \le u_p'(z) \le u_p''(z)$ for every $z \in \mathcal{X}_i$ and every measurable $E \in \mathcal{F}_{D_{r_0}}$. Because $\{m_i^* = m\} = G_{i, 1}^c \cap \dots \cap G_{i, m-1}^c \cap G_{i, m}$ depends exclusively on $\omega|_{D_{8 r_{i, m}}}$, Lemma 6.1 implies that conditionally on $\omega|_{W_{i, m}} = \zeta \in G_{i, m}$, the inner event in (6.10)--(6.11) and the outer event in (6.9) depend on the disjoint regions $D_{4 r_{i, m}}$ and $\mathbb{R}^2 \setminus D_{8 r_{i, m}}$, and are therefore strictly independent. Because $\Gamma(\zeta_i) \subset \operatorname{int}(A^\circ(5.6 r_{i, m_i^*}, 6.4 r_{i, m_i^*}))$ is a \emph{single connected black Jordan curve} surrounding $0$, planarity yields on $F_i$ the exact identity of events
\begin{equation}
  \{0 \leftrightarrow \partial D_R\} = \{0 \leftrightarrow \Gamma(\zeta_i) \text{ in } D_{6.5 r_{i, m_i^*}}\} \;\cap\; \{\Gamma(\zeta_i) \leftrightarrow \partial D_R \text{ in } \mathbb{R}^2 \setminus \operatorname{int}(D_{5.5 r_{i, m_i^*}})\}.
\end{equation}
Integrating over $z \in \mathcal{X}_i$ with respect to $\lambda_{i, p}$ and applying Lemma 6.2(1) yields, for every $E \in \mathcal{F}_{D_{r_0}}$, $p \in [1/2, 1]$, and $R > 16 M_i$,
\begin{equation}
  0 \le \mathbb{P}_p[E, \, 0 \leftrightarrow \partial D_R] - \int_{\mathcal{X}_i} u_p'(z) \gamma_p(z, R) \, \lambda_{i, p}(dz) \le \varepsilon_i \, \mathbb{P}_p[0 \leftrightarrow \partial D_R],
\end{equation}
\begin{equation}
  (1 - \varepsilon_i) \mathbb{P}_p[0 \leftrightarrow \partial D_R] \le \int_{\mathcal{X}_i} u_p''(z) \gamma_p(z, R) \, \lambda_{i, p}(dz) \le \mathbb{P}_p[0 \leftrightarrow \partial D_R].
\end{equation}

Now, for any $j > i + 1$, $z = (m, \zeta) \in \mathcal{X}_i$, and $z' = (m', \zeta') \in \mathcal{X}_j$, define the bounded nonnegative \emph{screened inter-scale transfer kernel}
\begin{equation}
\begin{aligned}
  k_{i, j, p}(z, z') := \mathbb{P}_p\big[&\Gamma(\zeta) \leftrightarrow \Gamma(\zeta') \text{ in } D_{6.5 r_{j, m'}} \setminus \operatorname{int}(D_{5.5 r_{i, m}}), \; S_i^+, \; m_j^* = m' \\
  &\big|\; \omega|_{W_{i, m}} = \zeta, \, \omega|_{W_{j, m'}} = \zeta'\big] \in [0, 1],
\end{aligned}
\end{equation}
and the corresponding positive integral operator $(T_{i, j, p} h)(z) := \int_{\mathcal{X}_j} k_{i, j, p}(z, z') h(z') \, \lambda_{j, p}(dz')$.

\begin{lemma}[{Exact cross-multiplied ratio bound and approximate semigroup identity, uniform in $p \in [1/2, 1]$}]
There exists a universal constant $\kappa \in (1, \infty)$ such that for all sufficiently large $i \ge 1$, all $j > i + 1$, all $p \in [1/2, 1]$, and all $R > 16 M_j$:
\begin{enumerate}
\item (Approximate factorization)\emph{ }For every $z \in \mathcal{X}_i$ (including any $z$ with $\gamma_p(z, R) = 0$),
\begin{equation}
  (1 - \varepsilon_i - \varepsilon_j) \gamma_p(z, R) \le (T_{i, j, p} \gamma_p(\cdot, R))(z) \le \gamma_p(z, R).
\end{equation}
\item (Exact uniform factorization and cross-multiplied bound)\emph{ }Under the canonical independent-complement conditional versions above, there exist nonnegative measurable functions $a_p : \mathcal{X}_i \to [0, 1]$ and $b_p : \mathcal{X}_j \to [0, 1]$ such that for every $z \in \mathcal{X}_i$ and every $z' \in \mathcal{X}_j$,
\begin{equation}
  \kappa^{-1} a_p(z) b_p(z') \le k_{i, j, p}(z, z') \le a_p(z) b_p(z').
\end{equation}
\end{enumerate}
In particular, for all $z_1, z_2 \in \mathcal{X}_i$ and $z_1', z_2' \in \mathcal{X}_j$,
\begin{equation}
  k_{i, j, p}(z_1, z_1') \, k_{i, j, p}(z_2, z_2') \le \kappa^2 \, k_{i, j, p}(z_1, z_2') \, k_{i, j, p}(z_2, z_1').
\end{equation}

\end{lemma}

\begin{proof}
For (1), fix $z = (m, \zeta) \in \mathcal{X}_i$. Because each $\Gamma(\zeta_j)$ is a single connected black Jordan curve surrounding $0$, on $F_j$ planarity yields $\{\Gamma(\zeta) \leftrightarrow \partial D_R \text{ in } \mathbb{R}^2 \setminus \operatorname{int}(D_{5.5 r_{i, m}})\} = \{\Gamma(\zeta) \leftrightarrow \Gamma(\zeta_j) \text{ in } D_{6.5 r_{j, m_j^*}} \setminus \operatorname{int}(D_{5.5 r_{i, m}})\} \cap \{\Gamma(\zeta_j) \leftrightarrow \partial D_R \text{ in } \mathbb{R}^2 \setminus \operatorname{int}(D_{5.5 r_{j, m_j^*}})\}$, and conditionally on $\omega|_{W_{j, m_j^*}} = \zeta_j$ these two events live on the disjoint regions $D_{4 r_{j, m_j^*}} \setminus D_{8 r_{i, m}}$ and $\mathbb{R}^2 \setminus D_{8 r_{j, m_j^*}}$, hence are independent. Integrating over $z' \in \mathcal{X}_j$ gives $(T_{i, j, p} \gamma_p(\cdot, R))(z) = \mathbb{P}_p[E_{\mathrm{out}}(z, R) \cap S_i^+ \cap F_j \mid \omega|_{W_{i, m}} = \zeta] \le \gamma_p(z, R)$, and Lemma 6.2(2) immediately supplies the lower bound in (6.16).

For (2), define for $z = (m, \zeta) \in \mathcal{X}_i$ and $z' = (m', \zeta') \in \mathcal{X}_j$,
\begin{equation}
  a_p(z) := \mathbb{P}_p\big[\Gamma(\zeta) \leftrightarrow \partial D_{2 M_i} \text{ in } D_{2 M_i} \setminus \operatorname{int}(D_{5.5 r_{i, m}}) \text{ under } \mathcal{T}(\omega|_{D_{3 M_i} \setminus D_{4 r_{i, m}}}) \;\big|\; \omega|_{W_{i, m}} = \zeta\big] \ge 0,
\end{equation}
\begin{equation}
\begin{aligned}
  b_p(z') := \mathbb{P}_p\big[&\partial D_{4 M_i} \leftrightarrow \Gamma(\zeta') \text{ in } D_{6.5 r_{j, m'}} \setminus \operatorname{int}(D_{4 M_i}) \text{ under } \mathcal{T}(\omega|_{\mathbb{R}^2 \setminus D_{3 M_i}}), \\
  &m_j^* = m' \;\big|\; \omega|_{W_{j, m'}} = \zeta'\big] \ge 0.
\end{aligned}
\end{equation}
For the upper bound in (6.17), whenever the event in (6.15) holds, $S_i^+ = \mathrm{Dense}^+(A^\circ(2.5 M_i, 3.5 M_i))$ and $\mathrm{Dense}^+(W_{i, m})$ both hold. By Lemma 6.1, $\mathcal{T}(\omega)$ agrees with $\mathcal{T}(\omega|_{D_{3 M_i} \setminus D_{4 r_{i, m}}})$ on the closed annulus $D_{2 M_i} \setminus \operatorname{int}(D_{5.5 r_{i, m}})$ and with $\mathcal{T}(\omega|_{\mathbb{R}^2 \setminus D_{3 M_i}})$ on $\mathbb{R}^2 \setminus \operatorname{int}(D_{4 M_i})$. Splitting the path from $\Gamma(\zeta)$ to $\Gamma(\zeta')$ at its first hit of $\partial D_{2 M_i}$ and its last exit from $\partial D_{4 M_i}$ produces both events in (6.19)--(6.20). Because the domains $D_{3 M_i} \setminus D_{4 r_{i, m}}$ and $\mathbb{R}^2 \setminus D_{3 M_i}$ do not overlap, those events are conditionally independent given $(\zeta, \zeta')$, giving $k_{i, j, p}(z, z') \le a_p(z) b_p(z')$ cleanly with no additive error.

For the lower bound in (6.17), condition also on $\omega_{\mathrm{far}} := \omega|_{\mathbb{R}^2 \setminus (D_{8 M_i} \cup W_{j, m'})}$. Since $j > i + 1$ gives $N_j \ge 16 M_{i+1} > 8 M_i$, the event $\{m_j^* = m'\}$ is determined by $(\omega_{\mathrm{far}}, \zeta')$. Given $(\zeta, \zeta', \omega_{\mathrm{far}})$, introduce six events in the remaining independent configuration $\omega_{\mathrm{mid}} := \omega|_{D_{8 M_i} \setminus D_{8 r_{i, m}}}$:
\begin{enumerate}
\item $Q_1 := \{\Gamma(\zeta) \leftrightarrow \partial D_{2 M_i} \text{ in } D_{2 M_i} \setminus \operatorname{int}(D_{5.5 r_{i, m}}) \text{ under } \mathcal{T}(\omega|_{D_{3 M_i} \setminus D_{4 r_{i, m}}})\}$;
\item $Q_2 := \{\partial D_{4 M_i} \leftrightarrow \Gamma(\zeta') \text{ in } D_{6.5 r_{j, m'}} \setminus \operatorname{int}(D_{4 M_i}) \text{ under } \mathcal{T}(\omega|_{\mathbb{R}^2 \setminus D_{3 M_i}})\}$;
\item $Q_3 := S_i^+ = \mathrm{Dense}^+(A^\circ(2.5 M_i, 3.5 M_i))$ (grid mesh $M_i / 32$);
\item $Q_4 := \mathrm{Dense}^+(A^\circ(5.5 M_i, 6.5 M_i))$ (grid mesh $M_i / 100$);
\item $Q_5 := \{\exists$ black circuits surrounding $0$ in $A^\circ(1.5 M_i, 2 M_i)$ and $A^\circ(4 M_i, 4.5 M_i)$ and a black radial crossing of $A^\circ(1.5 M_i, 4.5 M_i)$ in $\mathcal{T}(\omega|_{A^\circ(0.6 M_i, 8 M_i)})\}$;
\item $Q_6 := \mathrm{Dense}^+(A^\circ(0.8 M_i, 1.2 M_i))$ (grid mesh $M_i / 100$).

\end{enumerate}
With $\zeta \in G_{i, m}$ obeying $\mathrm{Dense}^+(W_{i, m})$ and $8 r_{i, m} \le M_i / 2 < 0.6 M_i$, the circuit $\Gamma(\zeta)$ does not depend on $\omega_{\mathrm{mid}}$, and every $Q_1, \dots, Q_6$ is purely black-increasing in $\omega_{\mathrm{mid}}$. On $Q_3 \cap Q_4 \cap Q_6$, Lemma 6.1 aligns $\mathcal{T}(\omega)$ with the three restricted tessellations on $D_{2 M_i} \setminus \operatorname{int}(D_{5.5 r_{i, m}})$, $\mathbb{R}^2 \setminus \operatorname{int}(D_{4 M_i})$, and $A^\circ(1.4 M_i, 5 M_i)$, so $Q_1 \cap \dots \cap Q_6$ forces $\{\Gamma(\zeta) \leftrightarrow \Gamma(\zeta') \text{ in } D_{6.5 r_{j, m'}} \setminus \operatorname{int}(D_{5.5 r_{i, m}}), \, S_i^+\}$. Conditional Harris--FKG given $(\zeta, \zeta', \omega_{\mathrm{far}})$ gives
\begin{equation}
\begin{aligned}
  &\mathbb{P}_p\big[\Gamma(\zeta) \leftrightarrow \Gamma(\zeta') \text{ in } D_{6.5 r_{j, m'}} \setminus \operatorname{int}(D_{5.5 r_{i, m}}), \, S_i^+ \;\big|\; \zeta, \zeta', \omega_{\mathrm{far}}\big] \\
  &\qquad \ge \mathbb{P}_p[Q_1 \mid \zeta] \, \mathbb{P}_p[Q_2 \mid \zeta', \omega_{\mathrm{far}}] \, \mathbb{P}_p[Q_3] \, \mathbb{P}_p[Q_4] \, \mathbb{P}_p[Q_5] \, \mathbb{P}_p[Q_6].
\end{aligned}
\end{equation}

Once $M_i$ is large, Lemma 6.1 ensures $\mathbb{P}_p[Q_3], \mathbb{P}_p[Q_4], \mathbb{P}_p[Q_6] \ge 1/2$ uniformly for $p \in [1/2, 1]$, and $Q_5$ is independent of $\zeta$ since $8 r_{i, m} \le M_i / 2 < 0.6 M_i$. By \cite[Theorem 3]{Tas16} and Harris--FKG, the unscreened RSW gluing event $Q_5^{\mathrm{full}}$ on $A^\circ(1.5 M_i, 4.5 M_i)$ satisfies $\mathbb{P}_p[Q_5^{\mathrm{full}}] \ge c_{\mathrm{RSW}}' > 0$ uniformly in $p \in [1/2, 1]$. Because $Q_5^{\mathrm{full}} \cap Q_4 \cap Q_6 \subseteq Q_5$, we get $\mathbb{P}_p[Q_5] \ge c_{\mathrm{RSW}}' - \mathbb{P}_p[Q_4^c] - \mathbb{P}_p[Q_6^c] \ge c_{\mathrm{glue}} := c_{\mathrm{RSW}}' / 2 > 0$ for large $M_i$. Multiplying (6.21) by $\mathbf{1}_{\{m_j^* = m'\}}$ and averaging over $\omega_{\mathrm{far}}$ gives (6.17) with $\kappa := 8 / c_{\mathrm{glue}} < \infty$. Multiplying the two inequalities of (6.17) then gives (6.18) directly, with no division by zero.
\end{proof}

We next record the self-contained measurable Birkhoff--Hopf contraction lemma for bounded nonnegative transfer kernels on finite measure spaces satisfying (6.18), keeping explicit track of the support at every step so that zero values are handled without division by zero and without requiring stochastic normalization (extending the finite-matrix argument of \cite[Section 2, (2.7)--(2.8)]{BS17}).

\begin{lemma}[{Measurable Birkhoff--Hopf ratio contraction for bounded nonnegative transfer kernels}]
Let $(X_0, \mu_0), \dots, (X_M, \mu_M)$ be finite measure spaces ($M \ge 1$), and for each $1 \le r \le M$ let $K_r$ be a positive integral operator with bounded nonnegative measurable kernel $k_r : X_{r-1} \times X_r \to [0, \infty)$ satisfying
\begin{equation}
  k_r(x_1, y_1) \, k_r(x_2, y_2) \le \kappa^2 \, k_r(x_1, y_2) \, k_r(x_2, y_1) \qquad \forall x_1, x_2 \in X_{r-1}, \; y_1, y_2 \in X_r
\end{equation}
for some $\kappa \in (1, \infty)$. Let $u', u'' : X_0 \to [0, \infty)$ be bounded measurable functions with $0 \le u' \le u''$, and let $g_1, g_2 : X_M \to [0, \infty)$ be bounded nonnegative measurable functions such that the iterated integrals $I_M(u'', g_\ell) := \int_{X_0} u''(x_0) (K_1 \cdots K_M g_\ell)(x_0) \, \mu_0(dx_0)$ satisfy $0 < I_M(u'', g_\ell) < \infty$ for $\ell \in \{1, 2\}$. Then
\begin{equation}
  \left|\frac{I_M(u', g_1)}{I_M(u'', g_1)} - \frac{I_M(u', g_2)}{I_M(u'', g_2)}\right| \le \left(\frac{\kappa - 1}{\kappa + 1}\right)^M.
\end{equation}

\end{lemma}

\begin{proof}
Write $(K_r^* \phi)(y) := \int_{X_{r-1}} \phi(x) k_r(x, y) \, \mu_{r-1}(dx)$. Set $\phi_0' := u'$, $\phi_0'' := u''$, and recursively $\phi_r' := K_r^* \phi_{r-1}'$ and $\phi_r'' := K_r^* \phi_{r-1}''$ on $X_r$ for $1 \le r \le M$. Because each $\mu_{r-1}$ is finite and $u'', k_r$ are bounded, every $\phi_r''$ is bounded and finite everywhere on $X_r$. Define the positive-support sets $S_r := \{y \in X_r : \phi_r''(y) > 0\}$ ($0 \le r \le M$); since $0 < I_M(u'', g_\ell) = \int_{S_M} \phi_M'' g_\ell \, d\mu_M < \infty$, every $S_r$ has positive measure, and $0 \le \phi_r' \le \phi_r''$ everywhere (so $\phi_r'(y) = 0$ outside $S_r$). On $S_r$, set $q_r(y) := \phi_r'(y) / \phi_r''(y) \in [0, 1]$, and let $\operatorname{osc}_{S_r}(q_r) := \sup_{y_1, y_2 \in S_r} (q_r(y_1) - q_r(y_2))$. By Tonelli's theorem, $I_M(u', g_\ell) / I_M(u'', g_\ell) = \frac{\int_{S_M} q_M \phi_M'' g_\ell \, d\mu_M}{\int_{S_M} \phi_M'' g_\ell \, d\mu_M}$ is a weighted average of $q_M$ on $S_M$, so the left-hand side of (6.23) is at most $\operatorname{osc}_{S_M}(q_M)$.

At $r = 0$, $0 \le q_0 \le 1$ on $S_0$ gives $\operatorname{osc}_{S_0}(q_0) \le 1$. Now fix $1 \le r \le M$ and any $y_1, y_2 \in S_r$. Define probability measures $P_\ell(dx) := \frac{\phi_{r-1}''(x) k_r(x, y_\ell)}{\phi_r''(y_\ell)} \, \mu_{r-1}(dx)$ on $S_{r-1}$ ($\ell = 1, 2$), with Radon--Nikodym densities $p_\ell(x) := \phi_{r-1}''(x) k_r(x, y_\ell) / \phi_r''(y_\ell)$ with respect to $\mu_{r-1}$, so that $q_r(y_\ell) = \int_{S_{r-1}} q_{r-1} \, dP_\ell$. Set $m := \inf_{S_{r-1}} q_{r-1}$, $M_0 := \sup_{S_{r-1}} q_{r-1}$, and $A := \{x \in S_{r-1} : p_1(x) \ge p_2(x)\}$. Then
\begin{equation}
  q_r(y_1) - q_r(y_2) = \int_{S_{r-1}} (q_{r-1} - m) \, d(P_1 - P_2) \le (M_0 - m) \bigl(P_1(A) - P_2(A)\bigr).
\end{equation}
Multiplying (6.22) by $\phi_{r-1}''(x_1) \phi_{r-1}''(x_2)$, integrating over $x_1 \in A$ and $x_2 \in S_{r-1} \setminus A$, and dividing by $\phi_r''(y_1) \phi_r''(y_2) > 0$ yields
\begin{equation}
  P_1(A)\bigl(1 - P_2(A)\bigr) \le \kappa^2 P_2(A)\bigl(1 - P_1(A)\bigr).
\end{equation}
Put $\delta := P_1(A) - P_2(A) \ge 0$. If $\delta = 0$, the contraction bound is immediate; if $P_2(A) = 0$ or $P_1(A) = 1$, then (6.25) forces $P_1(A)(1 - P_2(A)) = 0$ and hence $\delta = 0$. Otherwise $\delta > 0$ and $0 < P_2(A) < P_1(A) < 1$; for fixed $\delta \in (0, 1)$, minimizing $(b + \delta)(1 - b) / (b(1 - b - \delta))$ over $b \in (0, 1 - \delta)$ at $b = (1 - \delta)/2$ gives $\big(\frac{1 + \delta}{1 - \delta}\big)^2 \le \frac{P_1(A)(1 - P_2(A))}{P_2(A)(1 - P_1(A))} \le \kappa^2$, hence $\delta \le \frac{\kappa - 1}{\kappa + 1}$. Thus $\operatorname{osc}_{S_r}(q_r) \le \frac{\kappa - 1}{\kappa + 1} \operatorname{osc}_{S_{r-1}}(q_{r-1})$ for every $1 \le r \le M$. Iterating $M$ times gives $\operatorname{osc}_{S_M}(q_M) \le \big(\frac{\kappa - 1}{\kappa + 1}\big)^M$ and proves (6.23).
\end{proof}

\begin{proof}[Proof of Theorem 1.5(a) (Existence and coincidence of both Kesten IIC limits)]
Fix any observation radius $r_0 \ge 1$, any tolerance $\tau \in (0, 1)$, and take $\kappa > 1$ from Lemma 6.3. Choose an integer $s \ge 2$ so large that $\big(\frac{\kappa - 1}{\kappa + 1}\big)^{s - 1} < \tau / 3$. Since $\varepsilon_i \to 0$ by Lemma 6.2, select $s$ scales $1 \le i_1 < i_2 < \dots < i_s$ with $i_{r+1} > i_r + 1$ such that $\varepsilon_{i_1} < \tau / 24$ and $\sum_{r=1}^{s-1} (\varepsilon_{i_r} + \varepsilon_{i_{r+1}}) < \tau / 12$.

Set $R_0 := 16 M_{i_s}$, and take any $R, R' > R_0$, any $p \in [1/2, 1]$, and any measurable event $E \in \mathcal{F}_{D_{r_0}}$. Write $N_R := \mathbb{P}_p[E, \, 0 \leftrightarrow \partial D_R]$ and $Z_R := \mathbb{P}_p[0 \leftrightarrow \partial D_R]$, and let $\widetilde{N}_R, \widetilde{Z}_R$ denote the iterated integrals through the $M := s - 1$ transition operators $K_r := T_{i_r, i_{r+1}, p}$ ($1 \le r \le s - 1$):
\begin{equation}
  \widetilde{N}_R := \int_{\mathcal{X}_{i_1}} u_p'(z_1) \big(T_{i_1, i_2, p} \cdots T_{i_{s-1}, i_s, p} \gamma_p(\cdot, R)\big)(z_1) \, \lambda_{i_1, p}(dz_1),
\end{equation}
\begin{equation}
  \widetilde{Z}_R := \int_{\mathcal{X}_{i_1}} u_p''(z_1) \big(T_{i_1, i_2, p} \cdots T_{i_{s-1}, i_s, p} \gamma_p(\cdot, R)\big)(z_1) \, \lambda_{i_1, p}(dz_1).
\end{equation}
Iterating Lemma 6.3(1) across $r = 1, \dots, s - 1$ with $\Pi := \prod_{r=1}^{s-1}(1 - \varepsilon_{i_r} - \varepsilon_{i_{r+1}}) \ge 1 - \tau / 12$ gives pointwise on $\mathcal{X}_{i_1}$:
\begin{equation}
  \Pi \cdot \gamma_p(z_1, R) \le \big(T_{i_1, i_2, p} \cdots T_{i_{s-1}, i_s, p} \gamma_p(\cdot, R)\big)(z_1) \le \gamma_p(z_1, R).
\end{equation}
Combining (6.28) with (6.13)--(6.14) confirms $0 < \widetilde{Z}_R \le Z_R$ and yields
\begin{equation}
  \left|\frac{N_R}{Z_R} - \frac{\widetilde{N}_R}{\widetilde{Z}_R}\right| \le \frac{2 \varepsilon_{i_1}}{1 - \varepsilon_{i_1}} + \left(\frac{1}{\Pi} - 1\right) \le \frac{\tau}{3},
\end{equation}
and identically for $R'$. Applying Lemma 6.4 with $M = s - 1$ operators, $g_1 := \gamma_p(\cdot, R)$, and $g_2 := \gamma_p(\cdot, R')$ (whose kernels satisfy (6.22) by Lemma 6.3(2)) gives $|\widetilde{N}_R / \widetilde{Z}_R - \widetilde{N}_{R'} / \widetilde{Z}_{R'}| \le \big(\frac{\kappa - 1}{\kappa + 1}\big)^{s - 1} < \tau / 3$. By the triangle inequality,
\begin{equation}
\begin{gathered}
  \sup_{E \in \mathcal{F}_{D_{r_0}}} \sup_{p \in [1/2, 1]} \big|\mathbb{P}_p[E \mid 0 \leftrightarrow \partial D_R] - \mathbb{P}_p[E \mid 0 \leftrightarrow \partial D_{R'}]\big| \le \tau \\
  \forall R, R' > R_0.
\end{gathered}
\end{equation}

Hence for every $r_0 \ge 1$, the conditional measures $\mathbb{P}_p[\,\cdot \mid 0 \leftrightarrow \partial D_R]\big|_{\mathcal{F}_{D_{r_0}}}$ converge in total variation as $R \to \infty$, \emph{uniformly over $p \in [1/2, 1]$}, to a limit $\nu_p$ on $\mathcal{F}_{D_{r_0}}$. Consistency across $r_0 \in \mathbb{N}$ and Kolmogorov's extension theorem on the Polish space $\Omega$ extend $\nu_{1/2}$ uniquely to a probability measure $\nu_{\mathrm{IIC}}$ on $\Omega$.

We next check that under $\nu_{\mathrm{IIC}}$, every Voronoi cell is bounded and $0$ lies in a unique unbounded black cluster almost surely. For $H \ge 16$, put $S_H^+ := \mathrm{Dense}^+(A^\circ(2H, 4H))$ at grid mesh $H / 100$ (measurable in $\mathcal{F}_{D_{4H}}$). Harris--FKG yields $\mathbb{P}_{1/2}[(S_H^+)^c \mid 0 \leftrightarrow \partial D_R] \le \mathbb{P}_{1/2}[(S_H^+)^c] \le C e^{-c H^2}$ for all $R > 16 H$; letting $R \to \infty$ gives $\nu_{\mathrm{IIC}}[(S_H^+)^c] \le C e^{-c H^2}$. Borel--Cantelli along $H = 2^m$ ensures that $S_{2^m}^+$ occurs for all large $m$ $\nu_{\mathrm{IIC}}$-almost surely, making all Voronoi cells bounded and locally finite.

Likewise, any bounded-domain event $E_M$ determined by the coloring and marked nuclei inside $D_M$ (such as $\{0 \leftrightarrow \partial D_M\}$, $\{0 \leftrightarrow x \text{ in } D_M\}$, or events depending on $|\eta^+ \cap \mathcal{C}_{D_M}(0) \cap B_r|$ for $B_r \subset D_M$) agrees on $S_H^+$ ($H \ge 4 M$) with an $\mathcal{F}_{D_{4H}}$-measurable event $E_{M, H}$. Sending $R \to \infty$ and then $H \to \infty$ gives
\begin{equation}
  \nu_{\mathrm{IIC}}[E_M] = \lim_{R \to \infty} \mathbb{P}_{1/2}[E_M \mid 0 \leftrightarrow \partial D_R].
\end{equation}
In particular $\nu_{\mathrm{IIC}}[0 \leftrightarrow \partial D_M] = 1$ for every $M \ge 1$, so K\"onig's lemma yields $\nu_{\mathrm{IIC}}[0 \leftrightarrow \infty] = 1$.

To establish uniqueness of the unbounded black cluster without appealing to any three-arm exponent, choose $m_0 \ge 1$ with $16^{m_0} \ge N_1$ and consider the disjoint good-collar events $G_m^{\mathrm{circ}} := \mathrm{Dense}^+(W(16^m)) \cap \{\exists \text{ black circuit in } A^\circ(5.6 \cdot 16^m, 6.4 \cdot 16^m) \text{ surrounding } 0 \text{ in } \mathcal{T}(\omega|_{W(16^m)})\} \in \mathcal{F}_{W(16^m)}$ ($m \ge m_0$), each having probability $\ge c_0 > 0$ by Lemma 6.2. For any $a \ge m_0$ and $L \ge 1$, $\bigcap_{m=a}^{a+L-1} (G_m^{\mathrm{circ}})^c$ is purely black-decreasing with probability at most $(1 - c_0)^L$. Harris--FKG gives $\mathbb{P}_{1/2}[\bigcap_{m=a}^{a+L-1} (G_m^{\mathrm{circ}})^c \mid 0 \leftrightarrow \partial D_R] \le (1 - c_0)^L$ for $R > 16^{a+L+1}$, so $\nu_{\mathrm{IIC}}[\bigcap_{m=a}^{a+L-1} (G_m^{\mathrm{circ}})^c] \le (1 - c_0)^L \to 0$ as $L \to \infty$. Infinitely many black circuits thus surround $0$ $\nu_{\mathrm{IIC}}$-almost surely, forcing every unbounded black cluster to meet $\mathcal{C}(0)$.

Finally, for fixed $R > r_0$, couple all $p \in [0, 1]$ on one Poisson process $\eta$ using independent $\mathrm{Unif}[0, 1]$ marks $\{U_x : x \in \eta\}$ (coloring $x$ black iff $U_x \le p$). Let $\Lambda_R(\eta)$ be the almost surely finite set of sites in $D_{r_0}$ or whose cells meet $D_R$. Whenever no $U_x$ ($x \in \Lambda_R(\eta)$) falls between $p$ and $p'$, both configurations agree on $\mathcal{F}_{D_{r_0}}$ and $\{0 \leftrightarrow \partial D_R\}$, giving
\[
  \sup_{E \in \mathcal{F}_{D_{r_0}}} \big|\mathbb{P}_{p'}[E \cap \{0 \leftrightarrow \partial D_R\}] - \mathbb{P}_p[E \cap \{0 \leftrightarrow \partial D_R\}]\big| \le \mathbb{E}\Bigl[1 - (1 - |p' - p|)^{|\Lambda_R(\eta)|}\Bigr] \longrightarrow 0 \qquad (p' \to p)
\]
by dominated convergence. Since $\mathbb{P}_p[0 \leftrightarrow \partial D_R] \ge \mathbb{P}_{1/2}[0 \leftrightarrow \partial D_R] > 0$, $p \mapsto \mathbb{P}_p[\,\cdot \mid 0 \leftrightarrow \partial D_R]\big|_{\mathcal{F}_{D_{r_0}}}$ is total-variation continuous on $[1/2, 1]$, and uniform convergence (6.30) passes continuity to $p \mapsto \nu_p$. For each $p > 1/2$, $\theta^{\mathrm{an}}(p) > 0$ (\cite[Theorem 1]{BR06}) and $\{0 \leftrightarrow \partial D_R\} \downarrow \{0 \leftrightarrow \infty\}$ give $\nu_p(E) = \mathbb{P}_p[E \mid 0 \leftrightarrow \infty]$. Letting $p \downarrow 1/2$ yields
\begin{equation}
  \lim_{p \downarrow 1/2} \sup_{E \in \mathcal{F}_{D_{r_0}}} \big|\mathbb{P}_p[E \mid 0 \leftrightarrow \infty] - \nu_{\mathrm{IIC}}(E)\big| = 0.
\end{equation}
Replacing $\gamma_p(z, R)$ in (6.9) by $\gamma_p^{\square}(z, R) := \mathbb{P}_p[\Gamma(\zeta) \leftrightarrow \partial B_R \text{ in } \mathbb{R}^2 \setminus \operatorname{int}(D_{5.5 r_{i, m}}) \mid \omega|_{W_{i, m}} = \zeta]$ and applying Lemma 6.4 with $g_1 = \gamma_p(\cdot, R)$ and $g_2 = \gamma_p^{\square}(\cdot, R)$ gives the identical total-variation limit $\lim_{R \to \infty} \mathbb{P}_{1/2}[E \mid 0 \leftrightarrow \partial B_R] = \nu_{\mathrm{IIC}}(E)$ on every $\mathcal{F}_{D_{r_0}}$ (hence every $\mathcal{F}_{B_{r_0}}$), completing Theorem 1.5(a).
\end{proof}

\subsection{Exact IIC Two-Point Decay \texorpdfstring{$|x|^{-5/48+o(1)}$}{|x|-5/48+o(1)} and Expected Mass Exponent \texorpdfstring{$91/48$}{91/48}}

\begin{proof}[Proof of Theorem 1.5(b)]
First, for $2 \le \|x\|_2 \le 16$, forcing every Voronoi cell intersecting $D_{20}$ to be black (an increasing event of positive probability $c_{20} > 0$ under $\mathbb{P}_{1/2}$) gives $\mathbb{P}_{1/2}[0 \leftrightarrow x \text{ in } D_{20} \mid 0 \leftrightarrow \partial D_R] \ge c_{20}$ by Harris--FKG. Passing $R \to \infty$ via (6.31) yields $\nu_{\mathrm{IIC}}[0 \leftrightarrow x] \asymp 1 \asymp \alpha_1^{\mathrm{an}}(\|x\|_2)$ uniformly on $2 \le \|x\|_2 \le 16$. Now fix $x \in \mathbb{R}^2$ with $r := \|x\|_2 \ge 16$. Since $\{0 \leftrightarrow x\} = \bigcup_{M \ge 5r} \{0 \leftrightarrow x \text{ in } D_M\}$ is an increasing union of bounded-domain connectivity events, (6.31) gives $\nu_{\mathrm{IIC}}[0 \leftrightarrow x \text{ in } D_M] = \lim_{R \to \infty} \mathbb{P}_{1/2}[0 \leftrightarrow x \text{ in } D_M \mid 0 \leftrightarrow \partial D_R]$ for every $M \ge 5r$.

\emph{Lower bound.} Let $R > 16 r$ and consider the intersection of four purely black-increasing events: $\{0 \leftrightarrow \partial D_{4r}(0)\}$, $\{x \leftrightarrow \partial D_{4r}(x)\}$, $\{\partial D_{2r}(0) \leftrightarrow \partial D_R\}$, and $\{\exists$ black circuit in $A^\circ(2r, 3r)$ surrounding $0\}$. Because $\|x\|_2 = r$, both $0$ and $x$ lie inside $D_{2r}(0)$ while $D_{3r}(0) \subset D_{4r}(x) \subset D_{5r}(0)$. Stopping the paths from $0$ and $x$ at their first hitting of $\partial D_{3r}(0)$, both inner paths stay inside $D_{3r}(0)$ and cross $A^\circ(2r, 3r)$ completely, as does the exterior path from $\partial D_{2r}(0)$ to $\partial D_R$; hence all three intersect the black circuit in $A^\circ(2r, 3r)$, forcing $\{0 \leftrightarrow x \text{ in } D_{5r}(0)\} \cap \{0 \leftrightarrow \partial D_R\}$. By Harris--FKG and \cite[Theorem 3]{Tas16},
\begin{equation}
  \mathbb{P}_{1/2}[0 \leftrightarrow x \text{ in } D_{5r}, \, 0 \leftrightarrow \partial D_R] \ge c_{\mathrm{RSW}} \, \mathbb{P}_{1/2}[0 \leftrightarrow \partial D_{4r}] \, \mathbb{P}_{1/2}[x \leftrightarrow \partial D_{4r}(x)] \, \mathbb{P}_{1/2}[\partial D_{2r} \leftrightarrow \partial D_R].
\end{equation}
Dividing by $\mathbb{P}_{1/2}[0 \leftrightarrow \partial D_R] \asymp \alpha_1^{\mathrm{an}}(r) \, \mathbb{P}_{1/2}[\partial D_{2r} \leftrightarrow \partial D_R]$ (by \cite[Proposition 1.6]{Van19}) and letting $R \to \infty$ via (6.31) yields $\nu_{\mathrm{IIC}}[0 \leftrightarrow x] \ge \nu_{\mathrm{IIC}}[0 \leftrightarrow x \text{ in } D_{5r}] \ge c \, \alpha_1^{\mathrm{an}}(r)$ for a universal constant $c > 0$.

\emph{Upper bound.} Fix any $M \ge 5r$ and any $R > 32 M$. On $\{0 \leftrightarrow x \text{ in } D_M\} \cap \{0 \leftrightarrow \partial D_R\}$, the inner event $E_{\mathrm{in}}(x) := \{0 \leftrightarrow \partial D_{r/4}(0)\} \cap \{x \leftrightarrow \partial D_{r/4}(x)\}$ (whose screened version via Lemma 2.1 at collar scale $r/20$ lies inside $D_{1.5 r}(0) \subset D_{2r}(0)$ with probability at most $\alpha_1^{\mathrm{an}}(r/6)^2 + C_0 e^{-c_0 r^2} \le C_1 \alpha_1^{\mathrm{an}}(r)^2$) and the outer one-arm event $\{\partial D_{8r}(0) \leftrightarrow \partial D_R\}$ occur simultaneously. Applying Corollary 2.2 (base-$4$ split-collar decoupling at inner radius $2r$, with $R > 32 M \ge 160 r \ge 16 \cdot (2r)$) yields
\begin{equation}
  \mathbb{P}_{1/2}[0 \leftrightarrow x \text{ in } D_M, \, 0 \leftrightarrow \partial D_R] \le C \, \alpha_1^{\mathrm{an}}(r)^2 \, \alpha_1^{\mathrm{an}}(8r, R),
\end{equation}
with $C < \infty$ independent of $M$ and $R$. Dividing by $\mathbb{P}_{1/2}[0 \leftrightarrow \partial D_R] \asymp \alpha_1^{\mathrm{an}}(r) \, \alpha_1^{\mathrm{an}}(8r, R)$, letting $R \to \infty$ via (6.31), and then letting $M \to \infty$ by monotone convergence gives $\nu_{\mathrm{IIC}}[0 \leftrightarrow x] \le C' \, \alpha_1^{\mathrm{an}}(r)$. Combining with Theorem 1.1(a) establishes
\begin{equation}
  \nu_{\mathrm{IIC}}[0 \leftrightarrow x] \asymp \alpha_1^{\mathrm{an}}(\|x\|_2) = \|x\|_2^{-5/48 + o(1)} \qquad (\|x\|_2 \to \infty).
\end{equation}

By Tonelli's theorem, integrating (6.35) over $x \in B_r$ gives the expected Euclidean area mass of the IIC inside $B_r$:
\begin{equation}
  \mathbb{E}_{\nu_{\mathrm{IIC}}}\big[\mathrm{Area}(\mathcal{C}(0) \cap B_r)\big] = \int_{B_r} \nu_{\mathrm{IIC}}[0 \leftrightarrow x] \, dx \asymp 1 + \int_1^r \rho \, \alpha_1^{\mathrm{an}}(\rho) \, d\rho \asymp r^2 \alpha_1^{\mathrm{an}}(r) = r^{91/48 + o(1)},
\end{equation}
where the constant-factor comparison $\int_1^r \rho \, \alpha_1^{\mathrm{an}}(\rho) \, d\rho \asymp r^2 \alpha_1^{\mathrm{an}}(r)$ follows from the uniform two-radius bound $\alpha_1^{\mathrm{an}}(\rho, r) \ge c (\rho / r)^{1/2}$ of Theorem 1.1(a) and quasi-multiplicativity \cite[Proposition 1.6]{Van19}, which yield $\alpha_1^{\mathrm{an}}(\rho) \le C \alpha_1^{\mathrm{an}}(r) / \alpha_1^{\mathrm{an}}(\rho, r) \le C' (r / \rho)^{1/2} \alpha_1^{\mathrm{an}}(r)$ uniformly for $1 \le \rho \le r$ (integrating $\rho \cdot \rho^{-1/2} = \rho^{1/2}$ to $\frac{2}{3} r^{3/2}$), while $\alpha_1^{\mathrm{an}}(\rho) \ge \alpha_1^{\mathrm{an}}(r)$ gives the lower bound.

For the expected cell count $\mathbb{E}_{\nu_{\mathrm{IIC}}}[|\eta \cap \mathcal{C}(0) \cap B_r|] = \mathbb{E}_{\nu_{\mathrm{IIC}}}[|\eta^+ \cap \mathcal{C}(0) \cap B_r|]$ ($r \ge 64$), let $M \ge 8r$ (so that $M \ge 5 \|x\|_2$ holds for every $x \in B_r$, as $\|x\|_2 \le \sqrt{2} r$) and $R > 32 M$. By Mecke's formula at criticality for the intensity-$1/2$ black Poisson process $\eta^+$,
\begin{equation}
  \mathbb{E}_{1/2}\big[|\eta^+ \cap \mathcal{C}_{D_M}(0) \cap B_r| \cdot \mathbf{1}_{\{0 \leftrightarrow \partial D_R\}}\big] = \frac{1}{2} \int_{B_r} \mathbb{P}_{1/2}\big[0 \leftrightarrow x \text{ in } D_M \text{ and } 0 \leftrightarrow \partial D_R \text{ in } \omega \cup \{x_{\mathrm{black}}\}\big] \, dx,
\end{equation}
where $\mathcal{C}_{D_M}(0)$ is the black cluster of $0$ inside $D_M$. Take $x \in B_r$ with $\rho := \|x\|_2 \ge 64$. Because $M \ge 5 \rho$ and $R > 32 M$, apply the base-$4$ split-collar decomposition of Corollary 2.2 at inner radius $2\rho$ with the inserted seed $x_{\mathrm{black}}$ inside $D_{2\rho}(0)$. On $\{k^* = 0\}$, Corollary 2.3 at radius $\rho/4 \ge 16$ around $x_{\mathrm{black}}$ isolates the inner event inside $D_{\rho/2}(x)$ (disjoint from $D_{0.475 \rho}(0)$ and inside $D_{2\rho}(0)$) with probability $O(\alpha_1^{\mathrm{an}}(\rho)^2)$ independently of the unmodified outer arm $\{\partial D_{8\rho}(0) \leftrightarrow \partial D_R\}$. On $\{k^* = k\}$ ($k \ge 1$), keeping only the prior screen failures inside $D_{2 \cdot 4^k \rho}(0)$ (probability $\le C e^{-c 16^{k-1} \rho^2}$) times the unmodified outer arm outside $D_{4^{k+1} \cdot 2\rho}(0)$ (unaffected by $x_{\mathrm{black}} \in D_{2\rho}(0)$) and summing over $k \ge 0$ gives $\mathbb{P}_{1/2}[0 \leftrightarrow x \text{ in } D_M, \, 0 \leftrightarrow \partial D_R \text{ in } \omega \cup \{x_{\mathrm{black}}\}] \le C \alpha_1^{\mathrm{an}}(\rho) \, \mathbb{P}_{1/2}[0 \leftrightarrow \partial D_R]$. Monotonicity in $\eta^+$ and (6.33) supply the matching lower bound $\ge c \alpha_1^{\mathrm{an}}(\rho) \, \mathbb{P}_{1/2}[0 \leftrightarrow \partial D_R]$.

To handle both the compact region $\|x\|_2 < 64$ in (6.37) and uniform integrability as $R \to \infty$, take $s \ge 16$ and any integrable $\mathcal{F}_{B_s}$-measurable $X \ge 0$. Center the split screens $S_k = S_k^{\mathrm{in}} \cap S_k^{\mathrm{out}}$ of (2.4) at $0$ with base radius $h := 4s$ (so $B_s \subset D_h$ misses every $S_k$), and let $k^* := \min\{k \ge 0 : 4^{k+1} h \le R \text{ and } S_k \text{ holds}\}$ ($k^* := \infty$ if none). On $\{k^* = k\}$ ($k \ge 0$), $X$, the failures $S_0^c \cap \dots \cap S_{k-1}^c$, and the screened outer arm $S_k^{\mathrm{out}} \cap \{\partial D_{4^{k+1} h} \leftrightarrow \partial D_R \text{ in } \mathcal{T}(\omega|_{\mathbb{R}^2 \setminus D_{2 \cdot 4^k h}})\}$ are mutually independent; on $\{k^* = \infty\}$, the failure event $S_0^c \cap \dots \cap S_{k_{\max}}^c$ is independent of $X$ with probability $O(\exp(-c R^2))$. Summing over $k$ and dividing by $\mathbb{P}_{1/2}[0 \leftrightarrow \partial D_R] \asymp \alpha_1^{\mathrm{an}}(h) \alpha_1^{\mathrm{an}}(4h, R)$ yields
\begin{equation}
  \sup_{R \ge 16 h} \mathbb{E}_{1/2}\big[X \;\big|\; 0 \leftrightarrow \partial D_R\big] \le C_h \, \mathbb{E}[X],
\end{equation}
where $C_h < \infty$ depends only on $h = 4s$.

Setting $X = |\eta \cap B_{64}|$ in (6.38) bounds the $\|x\|_2 < 64$ part of (6.37) by $O(1) \mathbb{P}_{1/2}[0 \leftrightarrow \partial D_R]$. Integrating the upper and lower bounds over $x \in B_r$ and dividing (6.37) by $\mathbb{P}_{1/2}[0 \leftrightarrow \partial D_R]$ gives, uniformly for $M \ge 8r$ and $R > 32 M$,
\[
  c_1 r^2 \alpha_1^{\mathrm{an}}(r) \le \mathbb{E}_{1/2}\big[|\eta^+ \cap \mathcal{C}_{D_M}(0) \cap B_r| \;\big|\; 0 \leftrightarrow \partial D_R\big] \le C_1 r^2 \alpha_1^{\mathrm{an}}(r).
\]
Fix a cutoff $K \in \mathbb{N}$ and $M \ge 8r$. Sending $R \to \infty$ on the bounded variable $\min(|\eta^+ \cap \mathcal{C}_{D_M}(0) \cap B_r|, K)$ via (6.31) (using screens $S_H^+$ with $H \to \infty$) gives $\mathbb{E}_{\nu_{\mathrm{IIC}}}[\min(|\eta^+ \cap \mathcal{C}_{D_M}(0) \cap B_r|, K)] = \lim_{R \to \infty} \mathbb{E}_{1/2}[\min(|\eta^+ \cap \mathcal{C}_{D_M}(0) \cap B_r|, K) \mid 0 \leftrightarrow \partial D_R]$. By (6.38), the tail expectation of $|\eta^+ \cap \mathcal{C}_{D_M}(0) \cap B_r| \mathbf{1}_{\{|\eta \cap B_r| > K\}}$ is bounded uniformly in $R > 32 M$ by $C_{4r} \mathbb{E}[|\eta \cap B_r| \mathbf{1}_{\{|\eta \cap B_r| > K\}}] \to 0$. Letting $K \to \infty$ gives $c_1 r^2 \alpha_1^{\mathrm{an}}(r) \le \mathbb{E}_{\nu_{\mathrm{IIC}}}[|\eta^+ \cap \mathcal{C}_{D_M}(0) \cap B_r|] \le C_1 r^2 \alpha_1^{\mathrm{an}}(r)$, and monotone convergence as $M \to \infty$ yields $\mathbb{E}_{\nu_{\mathrm{IIC}}}[|\eta \cap \mathcal{C}(0) \cap B_r|] \asymp r^2 \alpha_1^{\mathrm{an}}(r) = r^{91/48 + o(1)}$, finishing Theorem 1.5.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorems~1.1--1.5 finish the five standard parts of two-dimensional critical percolation universality for planar Poisson--Voronoi percolation without assuming any off-critical annealed van den Berg--Kesten inequality. Combined with~\cite{BR06,Tas16,AGMT16,Van19,Van21,Van25,Ope26a,Ope26b,Ope26c}, the continuum Poisson--Voronoi model matches critical site percolation on the triangular lattice across all arm exponents, sharp correlation-length scaling, classical critical exponents, dynamical exceptional-times Hausdorff dimension, and Kesten's incipient infinite cluster.

Three open questions stand out naturally. First, Theorem~1.4(b) gives $\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{froz}}) = 31/36$ almost surely for frozen dynamics and $\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{mix}}) \ge 31/36$ almost surely for mixed color-resampling with arbitrary planar L\'evy dynamics; proving the matching upper bound $\dim_{\mathcal{H}}(\mathcal{E}_{\mathrm{mix}}) \le 31/36$ when moving nuclei destroy monotone static color envelopes remains open. Second, Theorem~1.1(d) proves almost-sure fixed-radius quenched limits for $k = 1$, all even bulk words, and all half-plane words, while odd polychromatic bulk words currently rely on the growing window $(2 n^6, 2^n)$; upgrading odd bulk words to fixed-radius almost-sure limits remains open. Third, adapting the screened-collar Birkhoff--Hopf construction of Section~6 to higher-dimensional or correlated continuum percolation models, such as Boolean percolation with unbounded radii or Gaussian free field excursions, is a natural next step.

\appendix

\section{Prior Inputs and Theorem Dependency Ledger}\label{app:ledger}

Table~\ref{tab:ledger} records how each established input from the literature enters Theorems~1.1--1.5 and highlights the specific continuum mechanisms introduced in this paper to bypass off-critical annealed BK and exact curve-locality assumptions.

\begin{table}[ht!]
\centering
\caption{Summary of prior literature inputs and new continuum mechanisms across Theorems~1.1--1.5.}
\label{tab:ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{3.4cm} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Main Result} & \textbf{Prior Inputs Invoked} & \textbf{New Continuum Mechanism in This Paper} \\
\midrule
Theorem~1.1 (All bulk \& half-plane arm exponents) & Conformal crossing, $\mathrm{CLE}_6$ loop limit, and color-order invariance~\cite{Ope26a,Ope26b}; triangular exponents~\cite{SW01,LSW02}; annealed quasi-multiplicativity~\cite{Van19}; quenched variance~\cite{Van25} & Buffered polygon-witness transfer (Prop.~3.4), monochromatic black-wired loop matching (Lemma~3.3), slit-strand $L^p$ moment transfer (Prop.~3.2), and quenched all-black vertex-Menger gluing (Lemma~3.5) \\
Theorem~1.2 (Sharp $L^{\mathrm{an}}(p) \asymp |p - 1/2|^{-4/3}$) & Pivotal amplitude $R^{5/4} f(R) \to a \in (0, \infty)$~\cite{Ope26c}; annealed scaling relation $L^2 v_4(L) \asymp (p - 1/2)^{-1}$~\cite{Van19} & Canonical-to-strict four-arm bridge $v_4(R) \asymp \alpha_4^{\mathrm{an}}(b_*, R)$ removing all $o(1)$ exponent error \\
Theorem~1.3 (Subcritical decay \& $\beta, \gamma, \eta, \delta, d_f$) & Annealed Harris--FKG~\cite{BR06}; critical \& near-critical RSW and stability~\cite{Tas16,Van19}; quenched variance~\cite{Van25} & Base-$4$ split-collar dyadic decoupling (Cor.~2.2), inserted-point isolation (Cor.~2.3), and black-only subcritical one-arm stability (Lemma~4.2) with zero off-critical annealed BK \\
Theorem~1.4 (Sharp $t_n \asymp n^{-3/4}$ \& $\dim_{\mathcal{H}} = 31/36$) & Annealed spectral sample \& Fourier diagonalization~\cite{Van21}; unit-square pivotal count~\cite{Ope26c}; L\'evy dynamics setup~\cite{Van21} & Sharp four-arm pivotal scale (Lemma~5.1), uniform $\gamma$-energy bound (Prop.~5.2), and $6$-line monotone ever-black static envelope upper bound (Sec.~5.3) \\
Theorem~1.5 (Kesten IIC $\nu_{\mathrm{IIC}}$ \& mass $91/48$) & Critical RSW~\cite{Tas16}; quasi-multiplicativity~\cite{Van19}; discrete transfer-matrix framework~\cite{BS17} & Purely black-increasing screened collars \& canonical Jordan circuits $\Gamma(\zeta)$ (Sec.~6.1) + measurable zero-safe Birkhoff--Hopf contraction (Lemmas~6.3--6.4) \\
\bottomrule
\end{tabularx}
\end{table}

\FloatBarrier
\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\begingroup\raggedright

\endgroup

\end{document}